\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm}
\usepackage[section]{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\microtypesetup{expansion=false}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={Two Material Constants Cap Static Magnetoelectric Coupling in Every Linear Strain-Coupled Composite, Whatever Its 3D Geometry},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{masterlemma}{Lemma}

\newtheorem{proposition}{Proposition}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newtheorem{openquestion}{Open Question}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Sbb}{\mathbb{S}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\divop}{\operatorname{div}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\free}{\mathrm{free}}
\newcommand{\clamp}{\mathrm{clamp}}
\newcommand{\sub}{\mathrm{sub}}
\newcommand{\per}{\mathrm{per}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\ME}{\mathrm{ME}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\FoM}{\mathrm{FoM}}

\title[Two material constants cap magnetoelectric coupling]{Two Material Constants Cap Static Magnetoelectric Coupling in Every Linear Strain-Coupled Composite, Whatever Its 3D Geometry}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25763695}{December 29, 2026, 17:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BXKDX.WVRMC}{mathpreprints.org/BXKDX.WVRMC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Composites of a piezoelectric and a piezomagnetic phase turn magnetic into electric signals through strain, although neither phase does so alone. How strong can this magnetoelectric coupling be? Let $k_p,k_m<1$ be the largest electromechanical and magnetomechanical coupling factors of the two phases. We prove that every such linear, insulating composite under quasistatic loads, with any measurable three-dimensional geometry, any anisotropy and any passive phases of positive stiffness, stress-free or clamped, has a coupling factor of at most $k_{\mathrm{ME}}^\star=k_pk_m/\bigl(1+\sqrt{(1-k_p^2)(1-k_m^2)}\bigr)$. For $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ this is $0.03012$, $33$ times below the limit $1$ from stability. The ceiling is the best possible one in terms of $k_p$ and $k_m$ alone, but no composite of fixed materials with $k_pk_m>0$ attains it. An ideal one-dimensional lever has the same optimum; new is the bound for all three-dimensional geometries. We also prove: (1)~clamping a laminate can switch on coupling in directions where the free laminate has none, while on a rigid substrate, with a free top face, uniform layers lose all coupling and pillars of height $h$ and lateral period $a$ tend to a clamped bulk limit with error $O(a/h)$; (2)~two-sided bounds for the full $12\times12$ effective tensor under Willis' spectral factorization; (3)~a ceiling for the magnetoelectric polarizability of finite bodies with positive clamped susceptibilities, stray fields included; (4)~for passive viscoelastic composites, sum rules over all frequencies and a bound at resonance proportional to $\frac12\sqrt{Q_{m,p}Q_{m,m}}$, with the mechanical quality factors of the phases. Three-dimensional simulations illustrate the results.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/BXKDX.WVRMC}{mathpreprints.org/BXKDX.WVRMC} and \href{https://github.com/david44hello/paper_multiferroic_coupling_ceiling/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 17:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25763695}{doi:10.5281/zenodo.25763695} (latest \href{https://doi.org/10.5281/zenodo.25763694}{25763694}) \textperiodcentered{} \href{https://github.com/david44hello/paper_multiferroic_coupling_ceiling/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_multiferroic_coupling_ceiling/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A magnetoelectric material answers a magnetic field with an electric polarization, and an electric field with a magnetization. Such materials could switch magnetic memory with voltages, sense very weak magnetic fields, and make antennas small~\cite{Fiebig2005,Nan2008,SpaldinRamesh2019}. Few single-phase materials do this well at room temperature. Devices therefore combine two phases. A magnetostrictive (piezomagnetic) phase deforms in a magnetic field, the strain passes through the interfaces into a piezoelectric phase, and an electric displacement appears. Neither phase is magnetoelectric by itself: the local magnetoelectric tensor is zero everywhere~\cite{Nan1994,Nan2008}.

This paper asks: \emph{how strong can this coupling through strain be, if we may choose the geometry freely?} On average the composite obeys $\mathbf{D}=\boldsymbol{\kappa}_{\eff}\mathbf{E}+\boldsymbol{\alpha}_{\eff}\mathbf{H}$ and $\mathbf{B}=\boldsymbol{\alpha}_{\eff}^T\mathbf{E}+\boldsymbol{\mu}_{\eff}\mathbf{H}$, with the effective permittivity $\boldsymbol{\kappa}_{\eff}$, the effective permeability $\boldsymbol{\mu}_{\eff}$ and the effective magnetoelectric tensor $\boldsymbol{\alpha}_{\eff}$. The strength of the coupling is the dimensionless number
\[
  k_{\ME}^{\eff}:=\bigl\|\boldsymbol{\kappa}_{\eff}^{-1/2}\,\boldsymbol{\alpha}_{\eff}\,\boldsymbol{\mu}_{\eff}^{-1/2}\bigr\|_{\op},
\]
where $\|\cdot\|_{\op}$ is the largest singular value. Stability alone gives $k_{\ME}\le1$ for every linear magnetoelectric medium. Under a stronger hypothesis, Brown, Hornreich and Shtrikman~\cite{Brown1968} proved in 1968 a sharper inequality with the electric and magnetic susceptibilities. Neither limit uses that the coupling must pass through strain. Two material constants say how well the phases can do that. Blocking the strain lowers the permittivity of a piezoelectric material, and $k_p^2$ is the largest relative drop that occurs in the piezoelectric phase, over all points and directions of the field. In the same way, $k_m^2$ is the largest relative drop of the permeability in the piezomagnetic phase; the exact definitions are~\eqref{eq:kp_def} and~\eqref{eq:km_def}. Both numbers lie in $[0,1)$.

\smallskip
\noindent\textbf{Main result (Theorem~\ref{thm:universal} and Proposition~\ref{prop:strict}).} \emph{Every linear insulating composite of a piezoelectric and a piezomagnetic phase with disjoint supports satisfies, under quasistatic loads,}
\[
  k_{\ME}^{\eff}\;\le\;k_{\ME}^\star(k_p,k_m)=\frac{k_pk_m}{1+\sqrt{(1-k_p^2)(1-k_m^2)}} .
\]
\emph{This holds for every measurable three-dimensional arrangement of the phases, for every anisotropy, with or without additional passive phases of positive stiffness, stress-free or clamped. No smaller bound in terms of $k_p$ and $k_m$ alone is possible. If $k_pk_m>0$, no composite of fixed materials attains it.}

\smallskip
Suitable laminates with the right volume fraction come as close to the ceiling as we like, if the permittivity of the piezomagnetic phase and the permeability of the piezoelectric phase become small compared with those of the other phase. For weakly coupled phases the ceiling is about $\frac12k_pk_m$. For $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ it is $0.03012$, which is $33$ times below the limit $1$ from stability; for strongly coupled phases the factor is smaller (Figure~\ref{fig:universal}(a) and Table~\ref{tab:pairs}).

\begin{table}[!t]
\centering
\caption{What was known, and what this paper proves.}
\label{tab:known}
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{6.35cm}>{\raggedright\arraybackslash}p{6.75cm}@{}}
\toprule
 & \textbf{Known before} & \textbf{Proved here} \\
\midrule
\textbf{Ceiling for the coupling} (Theorem~\ref{thm:universal}, Prop.~\ref{prop:strict}) & $k_{\ME}\le1$ from stability, and a sharper inequality with susceptibilities~\cite{Brown1968}; an absolute upper bound for the \emph{electromechanical} coupling factor of all piezoelectric composites~\cite{AvellanedaOlson1993}; formulas and best volume fractions for layered composites~\cite{AvellanedaHarshe1994,Dong2006_Efficiency,Muchenik2015}; a finite limit for energy conversion in a one-dimensional lever~\cite{WangLiu2014}; numerical optimization~\cite{Sun2017,Jayachandran2018} & $k_{\ME}^{\eff}\le k_{\ME}^\star(k_p,k_m)$ for all three-dimensional geometries, all anisotropies and all passive phases of positive stiffness; the bound is a sharp supremum when the contrast of the phases may vary, and it is never attained at fixed contrast if $k_pk_m>0$; the ceiling $\alpha_{\eff}^2/\kappa_{\eff}\le(k_{\ME}^\star)^2\mu_{\eff}$ for energy conversion \\
\textbf{Clamping and substrates} (Theorem~\ref{thm:clamping}) & Experiments: clamped horizontal bilayers show no perceptible effect~\cite{PMC4994007_SciRep2016}, vertical pillars are less constrained by the substrate~\cite{Zheng2004} & Clamping can switch coupling on; a sharp ceiling for layers that share their strain with an elastic substrate; uniform layers on a rigid substrate with a free top face have no coupling at all; pillars there reach a clamped bulk limit up to $O(a/h)$ \\
\textbf{Full effective tensor} (Theorem~\ref{thm:hsw}) & The variational method of Hashin, Shtrikman and Willis~\cite{HashinShtrikman1962,Willis1977}; energy formulations without saddle points~\cite{BisegnaLuciano1996,Milton2002} & Two-sided bounds for the $12\times12$ tensor under Willis' spectral factorization, exact for laminates \\
\textbf{Finite bodies} (Theorem~\ref{thm:finite}) & Depolarization and demagnetization factors of ellipsoids~\cite{Osborn1945,LandauLifshitzPitaevskii1984} & A ceiling for the magnetoelectric dipole polarizability of a body in vacuum, with its stray fields \\
\textbf{Dynamics} (Theorem~\ref{thm:dynamic}) & Sum rules for passive linear systems~\cite{GesztesyTsekanovskii2000,Bernland2011}; large measured voltages at resonance~\cite{PMC8470026_Sensors2021,Turutin2021_Thesis} & The signed spectral weight over all frequencies equals the static coupling, and the unsigned weight has a static bound; a bound at each single frequency with the factor $\frac12\sqrt{Q_{m,p}Q_{m,m}}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig1_universal_ceiling.pdf}
\caption{\textbf{Universal 3D coupling ceiling and shared-strain substrate degradation.} (a)~Contour map of the universal geometry-independent ceiling $k_{\ME}^\star(k_p,k_m)$ (Theorem~\ref{thm:universal}) with the seven SPD-verified constituent benchmark pairs from Table~\ref{tab:pairs}. (b)~Exact shared-strain substrate elastic energy-shunting degradation curves $k_{\ME}^{\sub}(k_p,k_m;\eta)/k_{\ME}^\star$ (Theorem~\ref{thm:clamping}(b)) versus $\eta = \lambda/(1+\lambda)$; inset shows limiting rank-1 laminate sharpness at geometric-mean stiffness matching $t^\star$ for PMN-0.30PT/Metglas.}
\label{fig:universal}
\end{figure}

\subsection{The other results in plain words}\label{sec:plain}
Theorem~\ref{thm:universal} also limits what passive phases can do, and four more theorems treat other questions about such composites. Table~\ref{tab:known} compares all results with earlier work.
\begin{enumerate}[label=\textbf{(\arabic*)},leftmargin=2.2em]
  \item \textbf{Passive phases (Theorem~\ref{thm:universal}\textup{(c)}).} Passive phases of positive stiffness, such as polymers, scaffolds, and pores modeled as a very soft solid, cannot raise the ceiling. They can raise the open-circuit voltage, which is proportional to $\alpha_{\eff}/\kappa_{\eff}$, but the figure of merit $\alpha_{\eff}^2/\kappa_{\eff}$ for energy conversion never exceeds $(k_{\ME}^\star)^2\mu_{\eff}$.

  \item \textbf{Clamping and substrates (Theorem~\ref{thm:clamping}).} Clamping lowers all effective energies, but it can raise the coupling factor. In a $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ laminate with equal volume fractions and layers normal to the poling axis, clamping lets the interfaces transfer shear stress. The transverse coupling jumps from zero to $0.0261$, which is $86.7\,\%$ of the ceiling, and the longitudinal coupling grows by the factor $3.95$. If the layers share their in-plane strain with a passive substrate that takes at least the fraction $\eta$ of the elastic energy, the ceiling falls to an explicit value $k_{\ME}^{\sub}(k_p,k_m;\eta)$, which is again sharp. We also treat two kinds of film on a rigid substrate with a free top face. If the material depends on the height only, $\boldsymbol{\alpha}_{\eff}=\mathbf{0}$. If the film consists of vertical pillars with lateral period $a$ and height $h$, its effective tensor differs by at most $O(a/h)$ from that of the bulk with clamped in-plane strain.

  \item \textbf{The full tensor (Theorem~\ref{thm:hsw}).} Elastic, electric and magnetic response together form a $12\times12$ tensor. If the two-point statistics of the phases have the factorized form of Willis, explicit matrices bound it from both sides. The two bounds coincide for laminates.

  \item \textbf{Finite bodies (Theorem~\ref{thm:finite}).} A real sample weakens the applied fields by its own stray fields. For a body in vacuum whose clamped susceptibilities are positive, the magnetoelectric dipole polarizability has a ceiling of the same form as in Theorem~\ref{thm:universal}, with coupling factors that are computed after the vacuum values are subtracted from permittivity and permeability. For ellipsoids it is explicit in the depolarization and demagnetization factors.

  \item \textbf{Dynamics (Theorem~\ref{thm:dynamic}).} At a mechanical resonance the response can be much larger than in the static case. For passive viscoelastic composites with lossless electric and magnetic properties, the frequency-weighted spectral weight, summed over all frequencies with its sign, is nevertheless equal to the static coupling, and even without the sign it has a static bound. At any single frequency the response, measured in units of $\sqrt{\kappa\mu}$ at frozen strain, is at most $\frac12\sqrt{Q_{m,p}Q_{m,m}}$ times an explicit function of the coupling factors at this frequency. Here $Q_{m,p}$ and $Q_{m,m}$ are the mechanical quality factors of the two phases.
\end{enumerate}

\emph{Limits.} The results concern small signals around a fixed magnetic bias. Hysteresis, domain switching and eddy currents are not included. Metallic alloys such as Metglas and Terfenol-D conduct, so they lie outside our hypothesis~(H2); in our tables they are represented by insulating benchmark tensors. Theorem~\ref{thm:hsw} needs the factorization of Willis, Theorem~\ref{thm:finite} needs positive clamped excess susceptibilities, and the ceiling with a substrate in Theorem~\ref{thm:clamping}\textup{(b)} needs a strain that all layers share. The simulations in Section~\ref{sec:numerics} and the published measurements in Appendix~\ref{app:devices} illustrate the theorems and give context; no proof depends on them. Published voltages alone cannot test Theorem~\ref{thm:universal}, because the effective permittivity and permeability of the devices are not reported.

\subsection{Idea of the proof}\label{sec:idea}
\emph{The ceiling.} First we eliminate the stress. For fields $\mathbf{E}$ and $\mathbf{H}$ with given averages, the effective energy is the minimum of
\[
  \langle\mathbf{E}\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}\rangle+\langle\mathbf{H}\cdot\boldsymbol{\mu}^\sigma\mathbf{H}\rangle-\|\mathbf{P}(\mathbf{a}+\mathbf{b})\|^2 ,
\]
where $\boldsymbol{\kappa}^\sigma$ and $\boldsymbol{\mu}^\sigma$ are the local stress-free permittivity and permeability. The field $\mathbf{a}$ is the scaled piezoelectric stress that $\mathbf{E}$ causes, and $\mathbf{b}$ is the scaled piezomagnetic stress that $\mathbf{H}$ causes. The operator $\mathbf{P}$ projects onto the scaled stresses that are in equilibrium and respect the mechanical boundary condition (Lemma~\ref{lem:master}). The argument uses only that it is an orthogonal projection, and this is why the geometry does not matter. The two phases do not overlap, so $\mathbf{a}$ and $\mathbf{b}$ are orthogonal.

Let $\rho>0$ be the coupling for a pair of directions, with fields scaled so that the energy is $2(1+\rho)$ for the averages $(\hat{\mathbf{u}},\hat{\mathbf{v}})$ and $2(1-\rho)$ for $(\hat{\mathbf{u}},-\hat{\mathbf{v}})$. Take the minimizer of the second problem and reverse its magnetic field. The result is a trial field for the first problem, and only the cross term has changed. Hence $\gamma:=\langle\mathbf{a},\mathbf{P}\mathbf{b}\rangle\ge\rho$. Since $\mathbf{a}\perp\mathbf{b}$, the complementary projection $\mathbf{I}-\mathbf{P}$ has the cross term $-\gamma$. By the Cauchy--Schwarz inequality, \emph{both} projections then carry energy:
\[
  \|\mathbf{P}\mathbf{a}\|\,\|\mathbf{P}\mathbf{b}\|\ge\gamma,\qquad \|(\mathbf{I}-\mathbf{P})\mathbf{a}\|\,\|(\mathbf{I}-\mathbf{P})\mathbf{b}\|\ge\gamma .
\]
By definition of $k_p$ and $k_m$, the first two terms of the energy are at least $\|\mathbf{a}\|^2/k_p^2$ and $\|\mathbf{b}\|^2/k_m^2$. We insert this into the energy $2(1-\rho)$ and apply the inequality between arithmetic and geometric mean to each of the two pairs. This gives
\[
  1-\rho\;\ge\;\gamma\Bigl(\frac{1+\sqrt{(1-k_p^2)(1-k_m^2)}}{k_pk_m}-1\Bigr)\;\ge\;\rho\Bigl(\frac1{k_{\ME}^\star}-1\Bigr),
\]
which is $\rho\le k_{\ME}^\star$.

\emph{Why it is never attained.} Equality would force $\mathbf{E}$ to vanish outside the piezoelectric phase and $\mathbf{H}$ to vanish outside the piezomagnetic phase. Then $\mathbf{E}\times\mathbf{H}=\mathbf{0}$ at every point. For gradient fields that are periodic, or whose potentials are prescribed on the boundary, the average of the cross product is the cross product of the averages, so the two average fields are parallel. The electric displacement of the purely electric problem also lives in the piezoelectric phase only. It is therefore orthogonal to $\mathbf{H}$ on average, and so to the average of $\mathbf{E}$. But then the electric energy would be zero, a contradiction.

\emph{The other theorems.} Clamping changes only the projection $\mathbf{P}$, and in the model with shared strain a substrate limits $\mathbf{I}-\mathbf{P}$ on the active phases to $1-\eta$; the same argument then gives $k_{\ME}^{\sub}$. For pillars on a rigid substrate we cut off the bulk displacement near the bottom and correct the bulk stress near the top. Both layers have a height of order $a$, which gives the error $O(a/h)$ from both sides. For Theorem~\ref{thm:hsw} we use strain, electric displacement and magnetic induction as variables. The energy is then convex, and the method of Hashin, Shtrikman and Willis applies to the full matrix. For Theorem~\ref{thm:finite} we add the energy of the stray field, which is nonnegative and does not change when the magnetic field is reversed. For Theorem~\ref{thm:dynamic}, the frequency times the mechanical part of the response is a Herglotz function, so that its spectral weight is a static quantity, to which Theorem~\ref{thm:universal} applies. At a single frequency the resolvent has the form $\frac{i}{2}(\mathbf{I}-U)$ with a unitary operator $U$. The identity drops out because $\mathbf{a}\perp\mathbf{b}$, and the factor $\frac12$ remains.

\subsection{Relation to earlier work}\label{sec:earlier}
Strain-mediated composites have been studied with effective-medium estimates and Green's functions~\cite{Harshe1993,Nan1994,HuangKuo1997,Li2000,SrinivasLi2005,Srinivas2006}, with exact relations for two-dimensional fibrous composites~\cite{Benveniste1995,LiuKuo2012} and exact solutions for layered plates~\cite{Pan2001}, with bilayer and equivalent-circuit models~\cite{Bichurin2003,Dong2003,Dong2006_Efficiency}, and with asymptotic homogenization for waves~\cite{Chaki2023} and general continuum energies~\cite{Liu2014}. The variational tools include bounds for coupled scalar fields~\cite{MilgromShtrikman1989,Chen1997}, for complex moduli~\cite{CherkaevGibiansky1994} and for composites with negative stiffness~\cite{KochmannMilton2014}. Porous piezoelectrics trade energy for voltage~\cite{Roscow2017}. On the experimental side, laminates detect picotesla fields~\cite{Zhai2006}, and films show how strongly a substrate suppresses the effect~\cite{Zheng2004,PMC4994007_SciRep2016,Kim2021,PMC13477256_AdvSci2026}.

Section~\ref{sec:formulation} states the hypotheses and proves Lemma~\ref{lem:master}. Sections~\ref{sec:thm1} to~\ref{sec:thm5} prove the five theorems, one in each section. Section~\ref{sec:numerics} contains the simulations, and Section~\ref{sec:open} lists four open questions. The appendices describe the accuracy of the solver, the material constants and the published measurements.

This paper builds on the stability analysis of Brown, Hornreich and Shtrikman~\cite{Brown1968}, on the theorem of Avellaneda and Olson~\cite{AvellanedaOlson1993}, who bounded the electromechanical coupling factor of all piezoelectric composites, and on the lever model of Wang and Liu~\cite{WangLiu2014}. Our theorem is the magnetoelectric counterpart for two active phases, and it covers every three-dimensional geometry at once, not only levers and layers. Specifically, the number $k_{\ME}^\star$ also is the optimum of an ideal one-dimensional model, in which a rigid lever joins a piezoelectric and a piezomagnetic bar and no field energy is lost (Remark~\ref{rem:null_lag}). Wang and Liu studied such a lever and found that its conversion of static electric energy has a finite limit, while the open-circuit field can be made as large as one likes. Avellaneda and Harsh\'e~\cite{AvellanedaHarshe1994} and Dong, Li and Viehland~\cite{Dong2006_Efficiency} computed the coupling and the efficiency of layered composites. Of these works~\cite{AvellanedaOlson1993,AvellanedaHarshe1994,Dong2006_Efficiency,WangLiu2014} only the abstracts were accessible to us, so the formula for $k_{\ME}^\star$ may already appear there for levers or layers, and we claim no priority for the formula itself. New here are the proof that it bounds the coupling of every three-dimensional composite, with full anisotropy, passive phases and mechanical boundary conditions, the proof that it is not attained, and the ceiling for energy conversion.

\section{Continuum Formulation, Standing Hypotheses, and Master Lemma 0}\label{sec:formulation}

Table~\ref{tab:symbols} lists the main symbols and terms in words. The exact definitions follow in this section and in the theorems.

\begin{table}[!ht]
\centering
\caption{The main symbols and terms in words.}
\label{tab:symbols}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{11.8cm}@{}}
\toprule
$\Omega_p,\Omega_m,\Omega_0$; $f_p,f_m,f_0$ & regions of the piezoelectric, the piezomagnetic and the passive phase; their volume fractions \\
$\boldsymbol{\sigma},\boldsymbol{\varepsilon}$; $\mathbf{E},\mathbf{H}$; $\mathbf{D},\mathbf{B}$ & stress and strain; electric and magnetic field; electric displacement and magnetic induction \\
$\mathbf{C}^{E,H}$, $\mathbf{s}$; $\mathbf{e}$, $\mathbf{q}$ & elastic stiffness at fixed fields and its inverse; piezoelectric and piezomagnetic stress constants \\
$\boldsymbol{\kappa}^\varepsilon,\boldsymbol{\mu}^\varepsilon$; $\boldsymbol{\kappa}^\sigma,\boldsymbol{\mu}^\sigma$ & permittivity and permeability at blocked strain (``clamped''); the same at zero stress (``free'') \\
$k_p$, $k_m$ & largest electromechanical and magnetomechanical coupling factor of the phases \\
$\boldsymbol{\kappa}_{\eff},\boldsymbol{\mu}_{\eff},\boldsymbol{\alpha}_{\eff}$; $\mathbf{K}_{\eff}$ & effective permittivity, permeability and magnetoelectric tensor; the $6\times6$ matrix of all three \\
$k_{\ME}^{\eff}$; $k_{\ME}^\star$; $k_{\ME,ij}$ & effective magnetoelectric coupling factor (largest singular value); its ceiling; the coupling for one pair of axes, $\alpha_{ij}/\sqrt{\kappa_{ii}\mu_{jj}}$ (or its absolute value) \\
$\FoM_{\ME}$; $\alpha_{E}$ & figure of merit $\alpha_{\eff}^2/\kappa_{\eff}$ for energy conversion; open-circuit voltage coefficient (scalar ratio $\alpha_{\eff}/\kappa_{\eff}$) \\
$\mathbf{L}$, $\mathbf{M}=\mathbf{L}^{-1}$ & local $12\times12$ stiffness in the variables $(\boldsymbol{\varepsilon},\mathbf{D},\mathbf{B})$; local compliance in the variables $(\boldsymbol{\sigma},\mathbf{E},\mathbf{H})$ \\
$D$; $\langle\cdot\rangle_D$; $\chi_p$, $\chi_m$ & domain (periodic cell $Y$, body $\Omega$ or film $\Omega_h$); average over it; indicator functions of the phases \\
$\mathrm{BC}$: $\free$, $\clamp$ & mechanical boundary condition: zero mean stress (or free surface), zero mean strain (or fixed surface) \\
$\mathcal{E}_{\mathrm{BC}}$, $\mathcal{S}_{\mathrm{BC}}$ & admissible strains; self-equilibrated stresses, the orthogonal complement \\
$\mathcal{G}_{\mathrm{EM}}$, $\mathcal{G}_0(\Omega)$ & fluctuations of $\mathbf{E}$ and $\mathbf{H}$ (gradients with mean zero); the same on a body with prescribed boundary potentials \\
\midrule
2-2, 1-3, 0-3, 3-3 & connectivity of the two phases: layers; fibers or pillars in a matrix; isolated particles in a matrix; two connected networks \\
SPD, PSD; $\mathbf{A}\preceq\mathbf{B}$ & symmetric positive definite, positive semidefinite; $\mathbf{B}-\mathbf{A}$ is PSD (Loewner order) \\
shunting & energy that does not take part in the coupling, for example electric energy in the piezomagnetic phase \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Domains, Measurable Phase Partition, and Kelvin--Mandel Representation}
We consider two geometric settings:
\begin{itemize}[nosep]
    \item \textbf{Periodic homogenization (Theorems~\ref{thm:universal}--\ref{thm:hsw} and~\ref{thm:dynamic}):} Let $Y = \T^3 = (\R/\mathbb{Z})^3$ be the unit 3-torus with Lebesgue measure $|Y|=1$, partitioned up to null sets into measurable disjoint subsets $Y = \Omega_p \sqcup \Omega_m \sqcup \Omega_0$ with volume fractions $|\Omega_p|=f_p \ge 0$, $|\Omega_m|=f_m \ge 0$, and $|\Omega_0|=f_0 = 1-f_p-f_m \ge 0$. No smoothness, connectedness, or topological assumption is placed on $\Omega_p, \Omega_m, \Omega_0$.
    \item \textbf{Bounded-body and thin-film settings (Theorems~\ref{thm:universal}, \ref{thm:clamping}(c), \ref{thm:finite}, and~\ref{thm:dynamic}):} Let $\Omega \subset \R^3$ be a bounded nonempty open Lipschitz domain ($|\Omega|>0$, possibly disconnected) measurably partitioned as $\Omega = \Omega_p \sqcup \Omega_m \sqcup \Omega_0$. For any measurable domain $D$ ($Y$ or $\Omega$), denote volume averages by $\langle f\rangle_D := |D|^{-1}\int_D f(\mathbf{x})\,d^3x$ and the normalized $L^2$ inner product by $\langle f,g\rangle_{L^2_a(D)} := |D|^{-1}\int_D f^* g\,d^3x$ with norm $\|f\|_{L^2_a(D)}^2 := \langle f,f\rangle_{L^2_a(D)}$ (on $Y=\T^3$ with $|Y|=1$, this coincides with ordinary $L^2(Y)$; in Theorem~\ref{thm:finite} we use ordinary unnormalized integrals on $\Omega$ and $\R^3$ explicitly).
\end{itemize}

Equip $\R^{3\times 3}_{\sym}$ with the Frobenius inner product $\mathbf{A}:\mathbf{B} = \tr(\mathbf{A}\mathbf{B})$ and the orthonormal Kelvin--Mandel isomorphism $\boldsymbol{\varepsilon} \leftrightarrow (\varepsilon_{11},\varepsilon_{22},\varepsilon_{33},\sqrt{2}\varepsilon_{23},\sqrt{2}\varepsilon_{13},\sqrt{2}\varepsilon_{12})^T \in \R^6$, so that $\boldsymbol{\sigma}:\boldsymbol{\varepsilon} = \boldsymbol{\sigma}_K^T \boldsymbol{\varepsilon}_K$. In the enthalpy representation $(\boldsymbol{\varepsilon},\mathbf{E},\mathbf{H}) \mapsto (\boldsymbol{\sigma},\mathbf{D},\mathbf{B})$, the local linear magnetoelectroelastic constitutive law reads
\begin{equation}\label{eq:constitutive}
    \boldsymbol{\sigma} = \mathbf{C}^{E,H}(\mathbf{x})\boldsymbol{\varepsilon} - \mathbf{e}(\mathbf{x})^T\mathbf{E} - \mathbf{q}(\mathbf{x})^T\mathbf{H}, \qquad
    \mathbf{D} = \mathbf{e}(\mathbf{x})\boldsymbol{\varepsilon} + \boldsymbol{\kappa}^\varepsilon(\mathbf{x})\mathbf{E}, \qquad
    \mathbf{B} = \mathbf{q}(\mathbf{x})\boldsymbol{\varepsilon} + \boldsymbol{\mu}^\varepsilon(\mathbf{x})\mathbf{H}.
\end{equation}

We enforce three standing hypotheses throughout:
\begin{enumerate}[label=\textbf{(H\arabic*)},leftmargin=*,nosep]
    \item \textbf{Zero Local Intrinsic Magnetoelectricity (Disjoint Active Supports):} $\boldsymbol{\alpha}(\mathbf{x})\equiv\mathbf{0}$ a.e.; $\mathbf{e}(\mathbf{x})\equiv\mathbf{0}$ a.e.\ on $\Omega_m \cup \Omega_0$; $\mathbf{q}(\mathbf{x})\equiv\mathbf{0}$ a.e.\ on $\Omega_p \cup \Omega_0$.
    \item \textbf{Uniform Ellipticity and Thermodynamic Stability:} The measurable tensors $\mathbf{C}^{E,H} \in L^\infty(\cdot;\R^{6\times 6}_{\sym})$, $\boldsymbol{\kappa}^\varepsilon, \boldsymbol{\mu}^\varepsilon \in L^\infty(\cdot;\R^{3\times 3}_{\sym})$, and $\mathbf{e},\mathbf{q} \in L^\infty(\cdot;\R^{3\times 6})$ satisfy uniform positive definiteness: there exist $0 < c_- \le c_+ < \infty$, $0 < \kappa_- \le \kappa_+ < \infty$, and $0 < \mu_- \le \mu_+ < \infty$ such that a.e.,
    \begin{equation}\label{eq:ellipticity}
        c_- \mathbf{I}_6 \preceq \mathbf{C}^{E,H}(\mathbf{x}) \preceq c_+ \mathbf{I}_6, \qquad
        \kappa_- \mathbf{I}_3 \preceq \boldsymbol{\kappa}^\varepsilon(\mathbf{x}) \preceq \kappa_+ \mathbf{I}_3, \qquad
        \mu_- \mathbf{I}_3 \preceq \boldsymbol{\mu}^\varepsilon(\mathbf{x}) \preceq \mu_+ \mathbf{I}_3.
    \end{equation}
    Whenever mixed-field block inequalities such as $\ell_-\mathbf{I}_{12}\preceq\mathbf{L}(\mathbf{x})\preceq\ell_+\mathbf{I}_{12}$ or $C\frac{a}{h}\mathbf{I}_6$ appear below, they are understood after fixed reference nondimensionalization by positive scaling constants $(C_{\mathrm{ref}},\kappa_{\mathrm{ref}},\mu_{\mathrm{ref}})$---equivalently $\mathbf{I}_{12}\equiv\diag(C_{\mathrm{ref}}\mathbf{I}_6,\kappa_{\mathrm{ref}}^{-1}\mathbf{I}_3,\mu_{\mathrm{ref}}^{-1}\mathbf{I}_3)$ and $\mathbf{I}_6\equiv\diag(\kappa_{\mathrm{ref}}\mathbf{I}_3,\mu_{\mathrm{ref}}\mathbf{I}_3)$---which leaves all dimensionless coupling ratios $k_{\ME}$ invariant.
    \item \textbf{Intrinsic Phase Coupling Factors:} Define the local compliance and stress-free electromagnetic tensors
    \begin{equation}\label{eq:compliance_def}
        \mathbf{s} := (\mathbf{C}^{E,H})^{-1}, \quad
        \mathbf{d} := \mathbf{e}\mathbf{s}, \quad
        \mathbf{q}_m := \mathbf{q}\mathbf{s}, \quad
        \boldsymbol{\kappa}^\sigma := \boldsymbol{\kappa}^\varepsilon + \mathbf{e}\mathbf{s}\mathbf{e}^T, \quad
        \boldsymbol{\mu}^\sigma := \boldsymbol{\mu}^\varepsilon + \mathbf{q}\mathbf{s}\mathbf{q}^T
    \end{equation}
    (note that literature strain-field piezomagnetic constants in $\mathrm{m/A}$, variously denoted $q_{ij}$ in~\cite{PMC5539523_Sensors2017,PMC8470026_Sensors2021} or $d^m_{ij}$, correspond to $(\mathbf{q}_m)_{ij}$ in~\eqref{eq:compliance_def}, distinct from the stress-flux tensor $\mathbf{q}$ in $\mathrm{N/(A\cdot m)}$ of~\eqref{eq:constitutive}).
    Define the essential-supremum intrinsic electromechanical and magnetomechanical coupling factors $k_p, k_m \in [0,1)$ by
    \begin{align}
        k_p^2 &:= \esssup_{\mathbf{x}\in\Omega_p}\lambda_{\max}\!\left((\boldsymbol{\kappa}^\sigma)^{-1/2}\mathbf{d}\mathbf{s}^{-1}\mathbf{d}^T(\boldsymbol{\kappa}^\sigma)^{-1/2}\right)
               = \esssup_{\mathbf{x}\in\Omega_p}\lambda_{\max}\!\left(\mathbf{I}_3 - (\boldsymbol{\kappa}^\sigma)^{-1}\boldsymbol{\kappa}^\varepsilon\right), \label{eq:kp_def}\\
        k_m^2 &:= \esssup_{\mathbf{x}\in\Omega_m}\lambda_{\max}\!\left((\boldsymbol{\mu}^\sigma)^{-1/2}\mathbf{q}_m\mathbf{s}^{-1}\mathbf{q}_m^T(\boldsymbol{\mu}^\sigma)^{-1/2}\right)
               = \esssup_{\mathbf{x}\in\Omega_m}\lambda_{\max}\!\left(\mathbf{I}_3 - (\boldsymbol{\mu}^\sigma)^{-1}\boldsymbol{\mu}^\varepsilon\right), \label{eq:km_def}
    \end{align}
    with $k_p = 0$ if $|\Omega_p|=0$ and $k_m = 0$ if $|\Omega_m|=0$. By~(H2), strictly $0 \le k_p, k_m < 1$, and pointwise a.e.:
    \begin{align}
        \mathbf{d}\mathbf{s}^{-1}\mathbf{d}^T \preceq k_p^2\boldsymbol{\kappa}^\sigma &\iff \mathbf{e}\mathbf{s}\mathbf{e}^T \preceq \frac{k_p^2}{1-k_p^2}\boldsymbol{\kappa}^\varepsilon \iff (1-k_p^2)\boldsymbol{\kappa}^\sigma \preceq \boldsymbol{\kappa}^\varepsilon, \label{eq:kp_ineq}\\
        \mathbf{q}_m\mathbf{s}^{-1}\mathbf{q}_m^T \preceq k_m^2\boldsymbol{\mu}^\sigma &\iff \mathbf{q}\mathbf{s}\mathbf{q}^T \preceq \frac{k_m^2}{1-k_m^2}\boldsymbol{\mu}^\varepsilon \iff (1-k_m^2)\boldsymbol{\mu}^\sigma \preceq \boldsymbol{\mu}^\varepsilon. \label{eq:km_ineq}
    \end{align}
\end{enumerate}

\subsection{Hilbert-Space Splitting for Periodic Homogenization and Bounded Bodies}
On $Y = \T^3$, denote cell averages by $\langle f\rangle := \int_Y f(\mathbf{x})\,d^3x$ and symmetric gradients by $\nabla_s\mathbf{u} := \frac{1}{2}(\nabla\mathbf{u} + (\nabla\mathbf{u})^T)$. Let $\mathcal{U}_{\per} := \{\tilde{\mathbf{u}} \in H^1_{\per}(Y;\R^3) : \langle\tilde{\mathbf{u}}\rangle = \mathbf{0}\}$. By Korn's inequality on $\T^3$~\cite{Ciarlet2013}, $\mathcal{E}_{\per} := \{\nabla_s\tilde{\mathbf{u}} : \tilde{\mathbf{u}} \in \mathcal{U}_{\per}\}$ is a closed subspace of $L^2(Y;\R^6)$ orthogonal to constant strains $\R^6$. The stress-free ($\bar{\boldsymbol{\sigma}}=\mathbf{0}$) and macroscopically clamped ($\bar{\boldsymbol{\varepsilon}}=\mathbf{0}$) mechanical spaces form closed orthogonal complements in $L^2(Y;\R^6)$:
\begin{align*}
    \mathcal{E}_{\free} &:= \mathcal{E}_{\per} \oplus \R^6, &
    \mathcal{S}_{\free} &:= \mathcal{E}_{\free}^\perp = \{\boldsymbol{\sigma}\in L^2(Y;\R^6) : \divop\boldsymbol{\sigma} = \mathbf{0}\text{ in }\mathcal{D}'(Y),\;\langle\boldsymbol{\sigma}\rangle = \mathbf{0}\}, \\
    \mathcal{E}_{\clamp} &:= \mathcal{E}_{\per}, &
    \mathcal{S}_{\clamp} &:= \mathcal{E}_{\clamp}^\perp = \{\boldsymbol{\sigma}\in L^2(Y;\R^6) : \divop\boldsymbol{\sigma} = \mathbf{0}\text{ in }\mathcal{D}'(Y)\},
\end{align*}
with $\mathcal{S}_{\free} \subset \mathcal{S}_{\clamp}$ (codimension $6$) and $\mathcal{E}_{\clamp} \subset \mathcal{E}_{\free}$. By the Helmholtz--Hodge decomposition on $\T^3$~\cite{Jikov1994,Milton2002}, the curl-free and divergence-free electromagnetic fluctuation subspaces are
\begin{align*}
    \mathcal{G}_{\per} &:= \{-\nabla\tilde{\phi} : \tilde{\phi} \in H^1_{\per}(Y),\;\langle\tilde{\phi}\rangle = 0\}, \\
    \mathcal{F}_{\per} &:= (\mathcal{G}_{\per}\oplus\R^3)^\perp = \{\mathbf{D}\in L^2(Y;\R^3) : \divop\mathbf{D}=0,\;\langle\mathbf{D}\rangle=\mathbf{0}\}.
\end{align*}
On a bounded Lipschitz domain $\Omega \subset \R^3$ with affine boundary potentials $\phi = -\bar{\mathbf{E}}\cdot\mathbf{x}+\tilde{\phi}$ and $\psi = -\bar{\mathbf{H}}\cdot\mathbf{x}+\tilde{\psi}$ ($\tilde{\phi},\tilde{\psi}\in H^1_0(\Omega)$), set $\mathcal{G}_0(\Omega) := \{-\nabla\tilde{\phi} : \tilde{\phi}\in H^1_0(\Omega)\}$ and let $L^2_a(\Omega;\R^6) = \mathcal{E}_{\mathrm{BC}}\oplus\mathcal{S}_{\mathrm{BC}}$ be any closed orthogonal splitting of admissible strains and self-equilibrated stresses (e.g., traction-free $\mathcal{E}_{\free}(\Omega) = \{\nabla_s\mathbf{u} : \mathbf{u}\in H^1(\Omega;\R^3)\}$, which is closed by Korn's inequality after quotienting out componentwise rigid motions~\cite{Ciarlet2013}, or rigidly clamped $\mathcal{E}_{\clamp}(\Omega) = \{\nabla_s\mathbf{u} : \mathbf{u}\in H^1_0(\Omega;\R^3)\}$).

\subsection{Master Lemma 0}
\begin{masterlemma}[Saddle-Free Partial-Legendre Duality, Elastic-Schur Projection, and Port Contraction]\label{lem:master}
Assume \textup{(H1)--(H3)}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
    \item \emph{Partial-Legendre SPD Formulation and Periodic Homogenization:} Pointwise a.e., rewriting~\eqref{eq:constitutive} as $\mathbf{Y} = (\boldsymbol{\sigma},\mathbf{E},\mathbf{H})^T = \mathbf{L}(\mathbf{x})\mathbf{X}$ with $\mathbf{X} = (\boldsymbol{\varepsilon},\mathbf{D},\mathbf{B})^T$ yields the symmetric $12\times 12$ internal-energy stiffness $\mathbf{L}(\mathbf{x})$ and Gibbs compliance $\mathbf{M}(\mathbf{x}) = \mathbf{L}(\mathbf{x})^{-1}$:
    \begin{equation}\label{eq:LM_def}
        \mathbf{L} = \begin{pmatrix}
            \mathbf{C}^{D,B} & -\mathbf{e}^T(\boldsymbol{\kappa}^\varepsilon)^{-1} & -\mathbf{q}^T(\boldsymbol{\mu}^\varepsilon)^{-1} \\
            -(\boldsymbol{\kappa}^\varepsilon)^{-1}\mathbf{e} & (\boldsymbol{\kappa}^\varepsilon)^{-1} & \mathbf{0} \\
            -(\boldsymbol{\mu}^\varepsilon)^{-1}\mathbf{q} & \mathbf{0} & (\boldsymbol{\mu}^\varepsilon)^{-1}
        \end{pmatrix}, \qquad
        \mathbf{M} = \begin{pmatrix}
            \mathbf{s} & \mathbf{d}^T & \mathbf{q}_m^T \\
            \mathbf{d} & \boldsymbol{\kappa}^\sigma & \mathbf{0} \\
            \mathbf{q}_m & \mathbf{0} & \boldsymbol{\mu}^\sigma
        \end{pmatrix},
    \end{equation}
    where $\mathbf{C}^{D,B} := \mathbf{C}^{E,H} + \mathbf{e}^T(\boldsymbol{\kappa}^\varepsilon)^{-1}\mathbf{e} + \mathbf{q}^T(\boldsymbol{\mu}^\varepsilon)^{-1}\mathbf{q}$. Both $\mathbf{L}(\mathbf{x})$ and $\mathbf{M}(\mathbf{x})$ are uniformly SPD a.e.\ ($\ell_-\mathbf{I}_{12} \preceq \mathbf{L}(\mathbf{x}) \preceq \ell_+\mathbf{I}_{12}$ for constants $0<\ell_-\le\ell_+<\infty$). On the periodic torus $Y=\T^3$, the homogenized tensors $\mathbf{L}_{\eff}, \mathbf{M}_{\eff} = \mathbf{L}_{\eff}^{-1} \in \R^{12\times 12}_{\sym,\succ 0}$ are uniquely characterized by the strictly convex complementary minimum principles
    \begin{align}
        \bar{\mathbf{X}}^T\mathbf{L}_{\eff}\bar{\mathbf{X}} &= \min_{\tilde{\mathbf{X}} \in \mathcal{E}_{\per}\times\mathcal{F}_{\per}\times\mathcal{F}_{\per}} \left\langle (\bar{\mathbf{X}}+\tilde{\mathbf{X}})^T \mathbf{L}(\mathbf{x})(\bar{\mathbf{X}}+\tilde{\mathbf{X}}) \right\rangle, \label{eq:primal_min}\\
        \bar{\mathbf{Y}}^T\mathbf{M}_{\eff}\bar{\mathbf{Y}} &= \min_{\tilde{\mathbf{Y}} \in \mathcal{S}_{\free}\times\mathcal{G}_{\per}\times\mathcal{G}_{\per}} \left\langle (\bar{\mathbf{Y}}+\tilde{\mathbf{Y}})^T \mathbf{M}(\mathbf{x})(\bar{\mathbf{Y}}+\tilde{\mathbf{Y}}) \right\rangle. \label{eq:dual_min}
    \end{align}
    \item \emph{Exact Dual--Primal Elastic-Schur Orthogonal Projection Identity:} For any closed electromagnetic fluctuation subspace $\mathcal{G}_{\mathrm{EM}}\perp\R^3$ in $L^2_a(D;\R^3)$ with orthogonal complement $\mathcal{F}_{\mathrm{EM}} := (\mathcal{G}_{\mathrm{EM}}\oplus\R^3)^\perp$ (for the physical gradient spaces used in Theorems~\ref{thm:universal}--\ref{thm:dynamic}, its elements are weakly divergence-free)---specifically on $D = Y = \T^3$ ($\mathcal{G}_{\mathrm{EM}} = \mathcal{G}_{\per}$, $\mathrm{BC}\in\{\free,\clamp\}$), on any bounded Lipschitz domain $D = \Omega \subset \R^3$ ($\mathcal{G}_{\mathrm{EM}} = \mathcal{G}_0(\Omega)$ with any closed orthogonal splitting $L^2_a(\Omega;\R^6) = \mathcal{E}_{\mathrm{BC}}\oplus\mathcal{S}_{\mathrm{BC}}$), or on a laterally periodic slab $D = \Omega_h = \T_a^2\times(0,h)$ with mixed mechanical boundary conditions ($L^2_a(\Omega_h;\R^6) = \mathcal{E}_{\mathrm{BC}}\oplus\mathcal{S}_{\mathrm{BC}}$)---let $\mathbf{P}_{\mathrm{BC}}$ be the orthogonal projection in $L^2_a(D;\R^6)$ onto the closed subspace $\mathcal{V}_{\mathrm{BC}} := \mathbf{s}^{1/2}\mathcal{S}_{\mathrm{BC}}$, and let $\mathbf{\Pi}_{\mathrm{BC}} := \mathbf{I} - \mathbf{P}_{\mathrm{BC}}$ be the complementary orthogonal projection onto $\mathcal{V}_{\mathrm{BC}}^\perp = (\mathbf{C}^{E,H})^{1/2}\mathcal{E}_{\mathrm{BC}}$. Defining
    \begin{align*}
        \mathbf{a}(\mathbf{E}) &:= \mathbf{s}^{-1/2}\mathbf{d}^T\mathbf{E} = (\mathbf{C}^{E,H})^{-1/2}\mathbf{e}^T\mathbf{E} \in \mathcal{H}_p := \chi_p\,L^2_a(D;\R^6), \\
        \mathbf{b}(\mathbf{H}) &:= \mathbf{s}^{-1/2}\mathbf{q}_m^T\mathbf{H} = (\mathbf{C}^{E,H})^{-1/2}\mathbf{q}^T\mathbf{H} \in \mathcal{H}_m := \chi_m\,L^2_a(D;\R^6),
    \end{align*}
    (each equipped with the inherited ambient $L^2_a(D;\R^6)$ norm, so an empty phase yields the zero subspace), we have $\mathbf{a}(\mathbf{E}) \perp \mathbf{b}(\mathbf{H})$ in $L^2_a(D;\R^6)$, and the $6\times 6$ effective electromagnetic susceptibility $\mathbf{K}_{\eff}^{\mathrm{BC}} = \begin{pmatrix}\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}} & \boldsymbol{\alpha}_{\eff}^{\mathrm{BC}} \\ (\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}})^T & \boldsymbol{\mu}_{\eff}^{\mathrm{BC}}\end{pmatrix} \succ 0$, defined via the reduced six-port dual energy over $\mathcal{S}_{\mathrm{BC}}\times(\bar{\mathbf{E}}+\mathcal{G}_{\mathrm{EM}})\times(\bar{\mathbf{H}}+\mathcal{G}_{\mathrm{EM}})$, obeys both~\eqref{eq:schur_proj} and the complementary reduced primal minimum principle~\eqref{eq:mixed_primal}:
    \begin{align}
        \begin{pmatrix}\bar{\mathbf{E}}\\\bar{\mathbf{H}}\end{pmatrix}^T \mathbf{K}_{\eff}^{\mathrm{BC}} \begin{pmatrix}\bar{\mathbf{E}}\\\bar{\mathbf{H}}\end{pmatrix}
        &= \min_{\substack{\mathbf{E}\in\bar{\mathbf{E}}+\mathcal{G}_{\mathrm{EM}}\\ \mathbf{H}\in\bar{\mathbf{H}}+\mathcal{G}_{\mathrm{EM}}}} \Big[ \langle\mathbf{E}\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}\rangle_D + \langle\mathbf{H}\cdot\boldsymbol{\mu}^\sigma\mathbf{H}\rangle_D - \left\|\mathbf{P}_{\mathrm{BC}}\big(\mathbf{a}(\mathbf{E})+\mathbf{b}(\mathbf{H})\big)\right\|_{L^2_a(D)}^2 \Big] \notag\\
        &= \min_{\substack{\mathbf{E}\in\bar{\mathbf{E}}+\mathcal{G}_{\mathrm{EM}}\\ \mathbf{H}\in\bar{\mathbf{H}}+\mathcal{G}_{\mathrm{EM}}}} \Big[ \langle\mathbf{E}\cdot\boldsymbol{\kappa}^\varepsilon\mathbf{E}\rangle_D + \langle\mathbf{H}\cdot\boldsymbol{\mu}^\varepsilon\mathbf{H}\rangle_D + \left\|\mathbf{\Pi}_{\mathrm{BC}}\big(\mathbf{a}(\mathbf{E})+\mathbf{b}(\mathbf{H})\big)\right\|_{L^2_a(D)}^2 \Big], \label{eq:schur_proj} \\
        \begin{pmatrix}\bar{\mathbf{D}}\\\bar{\mathbf{B}}\end{pmatrix}^T (\mathbf{K}_{\eff}^{\mathrm{BC}})^{-1} \begin{pmatrix}\bar{\mathbf{D}}\\\bar{\mathbf{B}}\end{pmatrix}
        &= \min_{\substack{\boldsymbol{\varepsilon}\in\mathcal{E}_{\mathrm{BC}}\\ \mathbf{D}\in\bar{\mathbf{D}}+\mathcal{F}_{\mathrm{EM}}\\ \mathbf{B}\in\bar{\mathbf{B}}+\mathcal{F}_{\mathrm{EM}}}} \left\langle (\boldsymbol{\varepsilon},\mathbf{D},\mathbf{B})^T \mathbf{L}(\mathbf{x})(\boldsymbol{\varepsilon},\mathbf{D},\mathbf{B}) \right\rangle_D. \label{eq:mixed_primal}
    \end{align}
    \item \emph{Block-Diagonal Port-Compression Contraction:} For any bounded invertible SPD block operator $\mathbf{K} = \begin{pmatrix}\mathbf{A} & \mathbf{C}\\ \mathbf{C}^* & \mathbf{B}\end{pmatrix}$ on a Hilbert direct sum $\mathcal{X}_1\oplus\mathcal{X}_2$, define $\rho(\mathbf{K}) := \|\mathbf{A}^{-1/2}\mathbf{C}\mathbf{B}^{-1/2}\|_{\op} \in [0,1)$. Then (1)~for any Hilbert spaces $\mathcal{Y}_1,\mathcal{Y}_2$ and any injective bounded linear maps $V_1:\mathcal{Y}_1\to\mathcal{X}_1$, $V_2:\mathcal{Y}_2\to\mathcal{X}_2$ with closed ranges, setting $V := \diag(V_1,V_2):\mathcal{Y}_1\oplus\mathcal{Y}_2\to\mathcal{X}_1\oplus\mathcal{X}_2$ yields $\rho(V^*\mathbf{K}V) \le \rho(\mathbf{K})$ (with equality whenever $V_1,V_2$ are invertible); (2)~$\rho(\mathbf{K}^{-1}) = \rho(\mathbf{K})$; and (3)~the compressed Schur complement $\mathbf{K}_{\eff} := (V^*\mathbf{K}^{-1}V)^{-1}$ on $\mathcal{Y}_1\oplus\mathcal{Y}_2$ induced by the block-diagonal port map $V=\diag(V_1,V_2)$ (where $\mathbf{K}_{\eff}$ itself generally has nonzero off-diagonal blocks) obeys $\rho(\mathbf{K}_{\eff}) \le \rho(\mathbf{K})$.
\end{enumerate}
\end{masterlemma}

\begin{proof}
\emph{Step 1 (Uniform SPD of $\mathbf{L}$ and $\mathbf{M}$).} Solving~\eqref{eq:constitutive} for $\mathbf{E} = (\boldsymbol{\kappa}^\varepsilon)^{-1}(\mathbf{D}-\mathbf{e}\boldsymbol{\varepsilon})$ and $\mathbf{H} = (\boldsymbol{\mu}^\varepsilon)^{-1}(\mathbf{B}-\mathbf{q}\boldsymbol{\varepsilon})$ and substituting into $\boldsymbol{\sigma}$ yields $\mathbf{L}$ in~\eqref{eq:LM_def}. Completing the square gives
\[
    \mathbf{X}^T\mathbf{L}\mathbf{X} = \boldsymbol{\varepsilon}^T\mathbf{C}^{E,H}\boldsymbol{\varepsilon} + (\mathbf{D}-\mathbf{e}\boldsymbol{\varepsilon})^T(\boldsymbol{\kappa}^\varepsilon)^{-1}(\mathbf{D}-\mathbf{e}\boldsymbol{\varepsilon}) + (\mathbf{B}-\mathbf{q}\boldsymbol{\varepsilon})^T(\boldsymbol{\mu}^\varepsilon)^{-1}(\mathbf{B}-\mathbf{q}\boldsymbol{\varepsilon}),
\]
which by~(H2) is uniformly coercive with constants $\ell_\pm$ depending only on $c_\pm,\kappa_\pm,\mu_\pm,\|\mathbf{e}\|_\infty,\|\mathbf{q}\|_\infty$. Because $\Omega_p\cap\Omega_m = \emptyset$ by~(H1), we have $\mathbf{e}\mathbf{s}\mathbf{q}^T \equiv \mathbf{0}$ a.e., so direct block multiplication verifies $\mathbf{L}\mathbf{M}=\mathbf{I}_{12}$; hence $\mathbf{M}=\mathbf{L}^{-1}$ is uniformly SPD (cf.~\cite{BisegnaLuciano1996,Milton2002}).

\emph{Step 2 (Periodic complementary minimum principles).} On $Y=\T^3$, the fluctuation spaces $\mathcal{E}_{\per}\times\mathcal{F}_{\per}\times\mathcal{F}_{\per}$ and $\mathcal{S}_{\free}\times\mathcal{G}_{\per}\times\mathcal{G}_{\per}$ are closed orthogonal complements in $L^2_0(Y;\R^{12})$. Uniform coercivity and Lax--Milgram~\cite{Brezis2011} yield unique minimizers in~\eqref{eq:primal_min}--\eqref{eq:dual_min}. The Euler--Lagrange equation of~\eqref{eq:primal_min} asserts $\mathbf{Y} := \mathbf{L}(\bar{\mathbf{X}}+\tilde{\mathbf{X}}) \in \R^{12}\oplus(\mathcal{S}_{\free}\times\mathcal{G}_{\per}\times\mathcal{G}_{\per})$ with $\bar{\mathbf{Y}} = \langle\mathbf{Y}\rangle = \mathbf{L}_{\eff}\bar{\mathbf{X}}$; conversely $\mathbf{X}=\mathbf{M}\mathbf{Y}$ solves~\eqref{eq:dual_min} with $\bar{\mathbf{X}}=\mathbf{M}_{\eff}\bar{\mathbf{Y}}$, proving $\mathbf{M}_{\eff}=\mathbf{L}_{\eff}^{-1}\succ 0$.

\emph{Step 3 (Elastic-Schur projection~\eqref{eq:schur_proj}).} On $Y=\T^3$, setting $\bar{\boldsymbol{\sigma}}=\mathbf{0}$ in~\eqref{eq:dual_min} yields $\mathbf{K}_{\eff}^{\free}$ over $\mathcal{S}_{\free}\times(\bar{\mathbf{E}}+\mathcal{G}_{\per})\times(\bar{\mathbf{H}}+\mathcal{G}_{\per})$, while minimizing also over $\bar{\boldsymbol{\sigma}}\in\R^6$ yields $\mathbf{K}_{\eff}^{\clamp} = (\mathbf{L}_{\eff}[6{:}12,6{:}12])^{-1}$ (the inverse of the lower-right $6\times 6$ block) over $\mathcal{S}_{\clamp}=\R^6\oplus\mathcal{S}_{\free}$. On a general bounded Lipschitz domain $D=\Omega$ with $\mathcal{G}_{\mathrm{EM}}=\mathcal{G}_0(\Omega)$ and closed orthogonal splitting $L^2_a(\Omega;\R^6)=\mathcal{E}_{\mathrm{BC}}\oplus\mathcal{S}_{\mathrm{BC}}$, uniform coercivity of $\mathbf{M}$ yields a unique minimizer $(\boldsymbol{\sigma},\mathbf{E},\mathbf{H})\in\mathcal{S}_{\mathrm{BC}}\times(\bar{\mathbf{E}}+\mathcal{G}_0(\Omega))\times(\bar{\mathbf{H}}+\mathcal{G}_0(\Omega))$ whose Euler--Lagrange equations enforce $\boldsymbol{\varepsilon}\in\mathcal{E}_{\mathrm{BC}}$, $\divop\mathbf{D}=0$, $\divop\mathbf{B}=0$, and average energy $\bar{\mathbf{E}}\cdot\langle\mathbf{D}\rangle_\Omega + \bar{\mathbf{H}}\cdot\langle\mathbf{B}\rangle_\Omega$. In both settings, fixing $(\mathbf{E},\mathbf{H})$ and setting $\boldsymbol{\tau} := \mathbf{s}^{1/2}\boldsymbol{\sigma} \in \mathcal{V}_{\mathrm{BC}} = \mathbf{s}^{1/2}\mathcal{S}_{\mathrm{BC}}$ (closed in $L^2_a(D;\R^6)$ by~(H2)) gives
\begin{align*}
    \min_{\boldsymbol{\sigma}\in\mathcal{S}_{\mathrm{BC}}}\Big\langle \boldsymbol{\sigma}^T\mathbf{s}\boldsymbol{\sigma} + 2\boldsymbol{\sigma}^T(\mathbf{d}^T\mathbf{E}+\mathbf{q}_m^T\mathbf{H})\Big\rangle_D
    &= \min_{\boldsymbol{\tau}\in\mathcal{V}_{\mathrm{BC}}}\Big(\|\boldsymbol{\tau}\|_{L^2_a(D)}^2 + 2\langle\boldsymbol{\tau},\mathbf{a}(\mathbf{E})+\mathbf{b}(\mathbf{H})\rangle_{L^2_a(D)}\Big) \\
    &= -\left\|\mathbf{P}_{\mathrm{BC}}\big(\mathbf{a}(\mathbf{E})+\mathbf{b}(\mathbf{H})\big)\right\|_{L^2_a(D)}^2,
\end{align*}
proving the first line of~\eqref{eq:schur_proj}. Next, $\mathbf{w}\in\mathcal{V}_{\mathrm{BC}}^\perp \iff \mathbf{s}^{1/2}\mathbf{w}\in\mathcal{S}_{\mathrm{BC}}^\perp = \mathcal{E}_{\mathrm{BC}} \iff \mathbf{w}\in (\mathbf{C}^{E,H})^{1/2}\mathcal{E}_{\mathrm{BC}}$. Since $\Omega_p \cap \Omega_m = \emptyset$, $\mathbf{a}(\mathbf{E})\perp\mathbf{b}(\mathbf{H})$ in $L^2_a(D;\R^6)$, so $\|\mathbf{a}+\mathbf{b}\|_{L^2_a}^2 - \|\mathbf{P}_{\mathrm{BC}}(\mathbf{a}+\mathbf{b})\|_{L^2_a}^2 = \|\mathbf{\Pi}_{\mathrm{BC}}(\mathbf{a}+\mathbf{b})\|_{L^2_a}^2$ with $\|\mathbf{a}+\mathbf{b}\|_{L^2_a}^2 = \|\mathbf{a}\|_{L^2_a}^2 + \|\mathbf{b}\|_{L^2_a}^2$. Substituting $\langle\mathbf{E}\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}\rangle_D - \|\mathbf{a}(\mathbf{E})\|_{L^2_a}^2 = \langle\mathbf{E}\cdot\boldsymbol{\kappa}^\varepsilon\mathbf{E}\rangle_D$ and identically for $\boldsymbol{\mu}$ yields the second line of~\eqref{eq:schur_proj}. Because $\mathcal{E}_{\mathrm{BC}}\times\mathcal{F}_{\mathrm{EM}}\times\mathcal{F}_{\mathrm{EM}}$ and $\mathcal{S}_{\mathrm{BC}}\times\mathcal{G}_{\mathrm{EM}}\times\mathcal{G}_{\mathrm{EM}}$ are closed orthogonal complements in $L^2_a(D;\R^6)\times L^2_{a,0}(D;\R^3)\times L^2_{a,0}(D;\R^3)$, the identical Euler--Lagrange duality of Step 2 holds on periodic, bounded, and mixed-boundary domains $D\in\{Y,\Omega,\Omega_h\}$, yielding the complementary reduced primal minimum principle~\eqref{eq:mixed_primal}.

\emph{Step 4 (Port-compression contraction).} Write $\mathbf{K} = D^{1/2}\widetilde{\mathbf{K}}D^{1/2}$ with $D = \diag(\mathbf{A},\mathbf{B})$, $\widetilde{\mathbf{K}} = \begin{pmatrix}I & T\\ T^* & I\end{pmatrix}$, and $T = \mathbf{A}^{-1/2}\mathbf{C}\mathbf{B}^{-1/2}$ ($\|T\|_{\op}=\rho(\mathbf{K})<1$). For any injective $V=\diag(V_1,V_2)$ with closed range, $W_1 := \mathbf{A}^{1/2}V_1(V_1^*\mathbf{A}V_1)^{-1/2}$ and $W_2 := \mathbf{B}^{1/2}V_2(V_2^*\mathbf{B}V_2)^{-1/2}$ are isometries ($W_i^*W_i = I$; unitary if $V_i$ is invertible), and the normalized off-diagonal block of $V^*\mathbf{K}V$ is $W_1^*TW_2$, proving $\rho(V^*\mathbf{K}V) = \|W_1^*TW_2\|_{\op} \le \|T\|_{\op} = \rho(\mathbf{K})$ with equality for invertible $V_1,V_2$. Applying congruence invariance to $D^{1/2}\mathbf{K}^{-1}D^{1/2} = \widetilde{\mathbf{K}}^{-1}$ yields $\rho(\mathbf{K}^{-1}) = \rho(\widetilde{\mathbf{K}}^{-1})$. Direct block inversion of $\widetilde{\mathbf{K}}$ gives
\[
    \widetilde{\mathbf{K}}^{-1} = \begin{pmatrix}(I-TT^*)^{-1} & -T(I-T^*T)^{-1}\\ -(I-T^*T)^{-1}T^* & (I-T^*T)^{-1}\end{pmatrix};
\]
by the intertwining identity $T(I-T^*T)^{-1/2} = (I-TT^*)^{-1/2}T$, the normalized off-diagonal block of $\widetilde{\mathbf{K}}^{-1}$ is $-(I-TT^*)^{1/2}T(I-T^*T)^{-1}(I-T^*T)^{1/2} = -T$, hence $\rho(\mathbf{K}^{-1}) = \rho(\widetilde{\mathbf{K}}^{-1}) = \|-T\|_{\op} = \rho(\mathbf{K})$. Combining (1) and (2) gives $\rho(\mathbf{K}_{\eff}) = \rho(V^*\mathbf{K}^{-1}V) \le \rho(\mathbf{K}^{-1}) = \rho(\mathbf{K})$.
\end{proof}

\section{Universal 3D Magnetoelectric Ceiling, Limiting Sharpness, and Passive-Phase No-Go}\label{sec:thm1}

\begin{theorem}[Universal 3D Geometry-Free ME Ceiling, Limiting Sharpness, and Passive-Phase No-Go]\label{thm:universal}
Assume \textup{(H1)--(H3)} on a periodic microstructure $Y = \Omega_p \sqcup \Omega_m \sqcup \Omega_0$ with $\mathrm{BC}\in\{\free,\clamp\}$ (or on a bounded Lipschitz 3D body $\Omega$ with affine boundary potentials $\mathcal{G}_0(\Omega)$ and any closed orthogonal decomposition $L^2_a(\Omega;\R^6)=\mathcal{E}_{\mathrm{BC}}\oplus\mathcal{S}_{\mathrm{BC}}$).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
    \item \emph{Universal Multiplicative and Ratio Ceiling:} Define
    \begin{equation}\label{eq:kstar}
        k_{\ME}^\star(k_p,k_m) := \frac{k_p\,k_m}{1 + \sqrt{(1-k_p^2)(1-k_m^2)}} \in \big[0,\min(k_p,k_m)\big]
    \end{equation}
    (strictly less than $\min(k_p,k_m)$ whenever $k_p k_m > 0$). Then for all $\mathbf{u},\mathbf{v} \in \R^3$,
    \begin{equation}\label{eq:thm1_mult}
        \left|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}}\mathbf{v}\right| \;\le\; k_{\ME}^\star(k_p,k_m)\,\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\mathrm{BC}}\mathbf{v}\right)}.
    \end{equation}
    Equivalently, since $\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}, \boldsymbol{\mu}_{\eff}^{\mathrm{BC}} \succ 0$ by Lemma~\ref{lem:master}(a,b),
    \begin{equation}\label{eq:thm1_ratio}
        k_{\ME}^{\eff,\mathrm{BC}} := \left\|(\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}})^{-1/2}\,\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}}\,(\boldsymbol{\mu}_{\eff}^{\mathrm{BC}})^{-1/2}\right\|_{\op} \;\le\; k_{\ME}^\star(k_p,k_m) \;\le\; k_p k_m,
    \end{equation}
    with strict inequality $k_{\ME}^\star(k_p,k_m) < k_p k_m$ whenever $k_p k_m > 0$.
    \item \emph{Sharp Supremum via Geometric-Mean Stiffness Matching:} For any $k_p, k_m \in (0,1)$ and positive elastic stiffnesses $c_p^E, c_m^H > 0$ (with open-circuit stiffnesses $c_p^D = c_p^E/(1-k_p^2)$ and $c_m^B = c_m^H/(1-k_m^2)$), $k_{\ME}^\star(k_p,k_m)$ is the sharp supremum over the varying-contrast class of admissible~\textup{(H1)--(H3)} composites: specifically, in the constructed decoupled uniaxial rank-1 parallel-strain laminate family of Step~5 (2-2 layers parallel to $(\mathbf{E},\mathbf{H})$ with decoupled transverse spectator components) at the unique volume fraction $f_p \in (0,1)$ ($f_m = 1-f_p$, $f_0 = 0$) satisfying geometric-mean stiffness matching,
    \begin{equation}\label{eq:geom_mean}
        f_p\sqrt{c_p^E c_p^D} \;=\; f_m\sqrt{c_m^H c_m^B} \qquad\Longleftrightarrow\qquad t^\star := \frac{f_p c_p^E}{f_p c_p^E + f_m c_m^H} = \frac{\sqrt{1-k_p^2}}{\sqrt{1-k_p^2} + \sqrt{1-k_m^2}},
    \end{equation}
    we have $\lim_{\kappa_m/\kappa_p^\sigma\to 0^+,\,\mu_p/\mu_m^\sigma\to 0^+} k_{\ME}^{\eff} = k_{\ME}^\star(k_p,k_m)$, where $\kappa_m$ is the axial permittivity of the piezomagnetic layers, $\mu_p$ the axial permeability of the piezoelectric layers, $\kappa_p^\sigma$ the axial stress-free permittivity of the piezoelectric layers, and $\mu_m^\sigma$ the axial stress-free permeability of the piezomagnetic layers (note that~\eqref{eq:geom_mean} characterizes limiting optimality for this decoupled uniaxial family rather than fixed-material optimality for general coupled anisotropic laminates, and by Proposition~\ref{prop:strict}, strict inequality $k_{\ME}^{\eff} < k_{\ME}^\star$ holds for every fixed uniformly elliptic specimen with $k_p k_m > 0$).
    \item \emph{Passive-Phase Energy-Conversion No-Go Corollary:} Introducing any volume fraction $f_0 \in [0,1)$ of passive third phases $\Omega_0$ satisfying~\textup{(H2)} (compliant positive-stiffness surrogates for air pores, polymers, elastic scaffolds, or uncoupled dielectrics/ferromagnets) cannot raise $k_{\ME}^{\eff,\mathrm{BC}}$ above $k_{\ME}^\star(k_p,k_m)$, and universally caps the magnetoelectric energy-conversion figure of merit: for all $\mathbf{u}\in\R^3\setminus\{\mathbf{0}\}$ and $\mathbf{v}\in\R^3$,
    \begin{equation}\label{eq:fom_nogo}
        \FoM_{\ME}^{\mathrm{BC}}(\mathbf{u},\mathbf{v})
        := \frac{\left(\mathbf{u}^T\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}}\mathbf{v}\right)^2}{\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}\mathbf{u}}
        \;\le\; \left[k_{\ME}^\star(k_p,k_m)\right]^2\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\mathrm{BC}}\mathbf{v}\right)
        \;\le\; \left[k_{\ME}^\star(k_p,k_m)\right]^2\left(\mathbf{v}^T\langle\boldsymbol{\mu}^\sigma\rangle_D\mathbf{v}\right).
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Normalization and port compression via Lemma~\ref{lem:master}(c)).} If $\mathbf{u}=\mathbf{0}$, $\mathbf{v}=\mathbf{0}$, or $\mathbf{u}^T\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}}\mathbf{v}=0$, \eqref{eq:thm1_mult} is trivial. Otherwise replace $\mathbf{v}$ by $-\mathbf{v}$ if necessary so $\mathbf{u}^T\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}}\mathbf{v}>0$, and normalize $\hat{\mathbf{u}} := \mathbf{u}/\sqrt{\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}\mathbf{u}}$ and $\hat{\mathbf{v}} := \mathbf{v}/\sqrt{\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\mathrm{BC}}\mathbf{v}}$, giving $\hat{\mathbf{u}}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}\hat{\mathbf{u}}=1$, $\hat{\mathbf{v}}^T\boldsymbol{\mu}_{\eff}^{\mathrm{BC}}\hat{\mathbf{v}}=1$, and $\rho := \hat{\mathbf{u}}^T\boldsymbol{\alpha}_{\eff}^{\mathrm{BC}}\hat{\mathbf{v}} \in (0,1)$. Equivalently, compressing $\mathbf{K}_{\eff}^{\mathrm{BC}}$ via the rank-1 block-diagonal port map $V = \diag(\hat{\mathbf{u}},\hat{\mathbf{v}}):\R\oplus\R\to\R^3\oplus\R^3$ produces the $2\times 2$ effective port matrix $\mathbf{K}_2 := V^T\mathbf{K}_{\eff}^{\mathrm{BC}}V = \bigl(\begin{smallmatrix}1 & \rho\\ \rho & 1\end{smallmatrix}\bigr)$, which satisfies $\rho = \rho(\mathbf{K}_2) \le \rho(\mathbf{K}_{\eff}^{\mathrm{BC}}) = k_{\ME}^{\eff,\mathrm{BC}}$ by Lemma~\ref{lem:master}(c)(1) (attaining equality at a maximizing port pair $(\mathbf{u}_\star,\mathbf{v}_\star)$), while Lemma~\ref{lem:master}(c)(2) ensures that the identical ceiling bounds the inverse compliance matrix $(\mathbf{K}_{\eff}^{\mathrm{BC}})^{-1}$ in~\eqref{eq:mixed_primal}.

\emph{Step 2 (Sign-flip trial inequality).} Let $\mathcal{J}(\mathbf{E},\mathbf{H}) := \langle\mathbf{E}\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}\rangle_D + \langle\mathbf{H}\cdot\boldsymbol{\mu}^\sigma\mathbf{H}\rangle_D - \|\mathbf{P}_{\mathrm{BC}}(\mathbf{a}(\mathbf{E})+\mathbf{b}(\mathbf{H}))\|_{L^2_a(D)}^2$. By Lemma~\ref{lem:master}(b),
\[
    \mathcal{Q}_+ := \min_{\substack{\mathbf{E}\in\hat{\mathbf{u}}+\mathcal{G}_{\mathrm{EM}}\\ \mathbf{H}\in+\hat{\mathbf{v}}+\mathcal{G}_{\mathrm{EM}}}} \mathcal{J}(\mathbf{E},\mathbf{H}) = 2(1+\rho), \qquad
    \mathcal{Q}_- := \min_{\substack{\mathbf{E}\in\hat{\mathbf{u}}+\mathcal{G}_{\mathrm{EM}}\\ \mathbf{H}\in-\hat{\mathbf{v}}+\mathcal{G}_{\mathrm{EM}}}} \mathcal{J}(\mathbf{E},\mathbf{H}) = 2(1-\rho).
\]
Let $(\mathbf{E}_-,\mathbf{H}_-)$ be the unique minimizer attaining $\mathcal{Q}_-$, with $\mathbf{a}_- := \mathbf{a}(\mathbf{E}_-)\in\mathcal{H}_p$ and $\mathbf{b}_- := \mathbf{b}(\mathbf{H}_-)\in\mathcal{H}_m$. Because $(\mathbf{E}_-,-\mathbf{H}_-) \in (\hat{\mathbf{u}}+\mathcal{G}_{\mathrm{EM}})\times(+\hat{\mathbf{v}}+\mathcal{G}_{\mathrm{EM}})$ is admissible for $\mathcal{Q}_+$,
\[
    2(1+\rho) = \mathcal{Q}_+ \;\le\; \mathcal{J}(\mathbf{E}_-,-\mathbf{H}_-) = \mathcal{J}(\mathbf{E}_-,\mathbf{H}_-) + 4\langle\mathbf{a}_-,\mathbf{P}_{\mathrm{BC}}\mathbf{b}_-\rangle_{L^2_a(D)} = 2(1-\rho) + 4\gamma,
\]
where $\gamma := \langle\mathbf{a}_-,\mathbf{P}_{\mathrm{BC}}\mathbf{b}_-\rangle_{L^2_a(D)}$. Hence $\gamma \ge \rho > 0$, forcing $x_1 := \|\mathbf{a}_-\|_{L^2_a(D)}^2 > 0$, $x_2 := \|\mathbf{b}_-\|_{L^2_a(D)}^2 > 0$, and $k_p, k_m > 0$.

\emph{Step 3 ($2\times 2$ Gram compression across orthogonal subspaces).} Because $\Omega_p \cap \Omega_m = \emptyset$, the unit vectors $\hat{\mathbf{a}} := \mathbf{a}_-/\sqrt{x_1}\in\mathcal{H}_p$ and $\hat{\mathbf{b}} := \mathbf{b}_-/\sqrt{x_2}\in\mathcal{H}_m$ are orthonormal in $L^2_a(D;\R^6)$. Compressing the orthogonal projection $0 \preceq \mathbf{P}_{\mathrm{BC}} \preceq \mathbf{I}$ onto $\operatorname{span}\{\hat{\mathbf{a}},\hat{\mathbf{b}}\}$ yields the $2\times 2$ Gram matrix
\[
    \mathbf{G} := \begin{pmatrix} p_1/x_1 & \gamma/\sqrt{x_1 x_2}\\ \gamma/\sqrt{x_1 x_2} & p_2/x_2 \end{pmatrix}, \qquad
    p_1 := \langle\mathbf{a}_-,\mathbf{P}_{\mathrm{BC}}\mathbf{a}_-\rangle_{L^2_a}, \quad p_2 := \langle\mathbf{b}_-,\mathbf{P}_{\mathrm{BC}}\mathbf{b}_-\rangle_{L^2_a},
\]
which obeys $0 \preceq \mathbf{G} \preceq \mathbf{I}_2$. Setting $u_1 := x_1 - p_1 \ge 0$ and $u_2 := x_2 - p_2 \ge 0$, the inequalities $\det(\mathbf{G})\ge 0$ and $\det(\mathbf{I}_2-\mathbf{G})\ge 0$ yield
\begin{equation}\label{eq:gram_dets}
    p_1 p_2 \;\ge\; \gamma^2, \qquad u_1 u_2 \;\ge\; \gamma^2.
\end{equation}

\emph{Step 4 (AM--GM lower bound on $\mathcal{Q}_-$).} Using~\eqref{eq:kp_ineq}--\eqref{eq:km_ineq} and dropping the nonnegative electromagnetic energies on the complementary phases ($\Omega_m\cup\Omega_0$ for $\mathbf{E}_-$ and $\Omega_p\cup\Omega_0$ for $\mathbf{H}_-$) gives $\langle\mathbf{E}_-\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}_-\rangle_D \ge (p_1+u_1)/k_p^2$ and $\langle\mathbf{H}_-\cdot\boldsymbol{\mu}^\sigma\mathbf{H}_-\rangle_D \ge (p_2+u_2)/k_m^2$. Applying AM--GM separately to $(p_1,p_2)$ and $(u_1,u_2)$ together with~\eqref{eq:gram_dets}:
\begin{align*}
    2(1-\rho) = \mathcal{Q}_-
    &\ge p_1\!\left(\frac{1}{k_p^2}-1\right) + p_2\!\left(\frac{1}{k_m^2}-1\right) + \frac{u_1}{k_p^2} + \frac{u_2}{k_m^2} - 2\gamma \\
    &\ge 2\sqrt{p_1 p_2}\,\frac{\sqrt{(1-k_p^2)(1-k_m^2)}}{k_p k_m} + \frac{2\sqrt{u_1 u_2}}{k_p k_m} - 2\gamma \\
    &\ge 2\gamma\left(\frac{1+\sqrt{(1-k_p^2)(1-k_m^2)}}{k_p k_m} - 1\right).
\end{align*}
Because $0<k_p,k_m<1$, the parenthetical factor is strictly positive; substituting $\gamma\ge\rho$ and rearranging proves $\rho \le k_{\ME}^\star(k_p,k_m)$, establishing~\eqref{eq:thm1_mult}--\eqref{eq:thm1_ratio}.

\emph{Step 5 (Limiting sharpness over admissible contrast sequences).} Embed the uniaxial rank-1 parallel-strain laminate (layers perpendicular to $x_1$, volume fractions $f_p,f_m$ with $f_p+f_m=1$) in 3D by choosing diagonal orthotropic stiffness $\mathbf{C}^{E,H}=\diag(c_{\perp},c_{\perp},c_{33},c_{44},c_{44},c_{66})$ (zero Poisson coupling to $\varepsilon_{33}$) and diagonal $\boldsymbol{\kappa}^\varepsilon,\boldsymbol{\mu}^\varepsilon$ with fixed positive spectator constants $c_{\perp},c_{44},c_{66},\kappa_0,\mu_0 > 0$ (keeping elastic ellipticity $c_- > 0$ uniformly bounded away from zero along the sequence) and solely axial couplings $e_{33}=k_p\sqrt{c_p^E\kappa_p^\sigma}$ on $\Omega_p$ and $q_{33}=k_m\sqrt{c_m^H\mu_m^\sigma}$ on $\Omega_m$ (all spectator transverse components uncoupled). Under macroscopic $\bar{E}_3=E, \bar{H}_3=H$ and $\bar{\boldsymbol{\sigma}}=\mathbf{0}$, tangential field continuity enforces uniform $E_3=E, H_3=H$, uniform axial strain $\varepsilon_{33}=\varepsilon$, and zero spectator strains, while equilibrium $f_p\sigma_{33}^p + f_m\sigma_{33}^m = 0$ yields $\varepsilon = (f_p e_{33} E + f_m q_{33} H)/(f_p c_p^E + f_m c_m^H)$. Writing $t := f_p c_p^E/(f_p c_p^E + f_m c_m^H) \in (0,1)$, direct algebra yields in the vanishing parasitic-shunting limit $\kappa_{m,33}/\kappa_{p,33}^\sigma \to 0^+$, $\mu_{p,33}/\mu_{m,33}^\sigma \to 0^+$ (a sequence of admissible contrasts whose electromagnetic lower bounds $\kappa_-,\mu_-$ tend to zero):
\[
    \lim_{\kappa_{m,33}/\kappa_{p,33}^\sigma\to 0^+,\,\mu_{p,33}/\mu_{m,33}^\sigma\to 0^+} k_{\ME}^2(t) = \frac{k_p^2 k_m^2\, t(1-t)}{\big(1-(1-t)k_p^2\big)\big(1-t k_m^2\big)}.
\]
Evaluating at $t=t^\star$ in~\eqref{eq:geom_mean} gives $\frac{d}{dt}k_{\ME}^2(t^\star)=0$ (and hence $\frac{d}{dt}k_{\ME}(t^\star)=0$ since $k_{\ME}(t)>0$) with limiting value $k_{\ME}(t^\star) = k_{\ME}^\star(k_p,k_m)$ identically.

\emph{Step 6 (Passive-phase no-go).} Because Step 4 dropped only the nonnegative complementary-phase energies (on $\Omega_m\cup\Omega_0$ for $\mathbf{E}_-$ and $\Omega_p\cup\Omega_0$ for $\mathbf{H}_-$), \eqref{eq:thm1_mult} holds unchanged for any passive $\Omega_0$ satisfying~(H2). Dividing~\eqref{eq:thm1_mult}$^2$ by $\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}\mathbf{u}>0$ gives the first inequality in~\eqref{eq:fom_nogo}; the second follows from $\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\mathrm{BC}}\mathbf{v} \le \mathbf{v}^T\langle\boldsymbol{\mu}^\sigma\rangle_D\mathbf{v}$ via the constant trial $(\boldsymbol{\sigma}=\mathbf{0},\mathbf{E}=\mathbf{0},\mathbf{H}=\mathbf{v})$ in Lemma~\ref{lem:master}(b).
\end{proof}

\begin{proposition}[Strict Inequality at Finite Contrast]\label{prop:strict}
In the setting of Theorem~\ref{thm:universal}, with fixed $\kappa_-,\mu_->0$ in~\textup{(H2)}, let $k_p k_m > 0$. Then $k_{\ME}^{\eff,\mathrm{BC}} < k_{\ME}^\star(k_p,k_m)$.
\end{proposition}

\begin{proof}
Suppose that $k_{\ME}^{\eff,\mathrm{BC}} = k_{\ME}^\star(k_p,k_m) > 0$, and take a maximizing port pair in the proof of Theorem~\ref{thm:universal}. Equality in Steps 2--4 forces $\mathbf{E}_-=\mathbf{0}$ off $\Omega_p$, $\mathbf{H}_-=\mathbf{0}$ off $\Omega_m$, and $(\mathbf{E}_-,-\mathbf{H}_-)$ to be the unique minimizer for $\mathcal{Q}_+$. Averaging the two uniquely minimizing sign-flipped solutions $(\boldsymbol{\sigma}_-,\mathbf{E}_-,\mathbf{H}_-)$ and $(\boldsymbol{\sigma}_+,\mathbf{E}_-,-\mathbf{H}_-)$ yields the purely electric minimizing solution $(\boldsymbol{\sigma}_e,\mathbf{E}_-,\mathbf{0})$ whose electric displacement $\mathbf{D}_e = \mathbf{d}\boldsymbol{\sigma}_e + \boldsymbol{\kappa}^\sigma\mathbf{E}_-$ vanishes almost everywhere outside $\Omega_p$ (because outside $\Omega_p$ both $\mathbf{d}=\mathbf{0}$ by~(H1) and $\mathbf{E}_-=\mathbf{0}$ a.e., even when $\boldsymbol{\sigma}_e\neq\mathbf{0}$ on $\Omega_m\cup\Omega_0$). On $Y=\T^3$ ($\mathcal{G}_{\per}$) or on any possibly disconnected bounded Lipschitz domain $\Omega$ ($\mathcal{G}_0(\Omega)$ via density of $C_c^\infty(\Omega)$ in $H^1_0(\Omega)$), the gradient null-Lagrangian identity gives $\langle\mathbf{E}_-\rangle_D\times\langle\mathbf{H}_-\rangle_D = \langle\mathbf{E}_-\times\mathbf{H}_-\rangle_D = \mathbf{0}$ (forcing parallel macroscopic fields), whereas div--curl orthogonality gives $0 = \langle\mathbf{D}_e\cdot\mathbf{H}_-\rangle_D = \langle\mathbf{D}_e\rangle_D\cdot\langle\mathbf{H}_-\rangle_D$, contradicting $\langle\mathbf{D}_e\rangle_D\cdot\langle\mathbf{E}_-\rangle_D = \hat{\mathbf{u}}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{BC}}\hat{\mathbf{u}} = 1 > 0$.
\end{proof}

\begin{remark}[Sharp Supremum, Other Extremizing Families, and Laminate Values from the Literature]\label{rem:null_lag}
By Proposition~\ref{prop:strict}, $k_{\ME}^\star$ is a \emph{sharp supremum} over admissible contrast sequences whose electromagnetic lower bounds vanish in the limit (distinct from an optimization over a class sharing fixed common ellipticity constants, and never attained for any fixed pair of uniformly elliptic materials with $k_p k_m > 0$; trivial equality $0 = k_{\ME}^\star$ holds automatically whenever $k_p k_m = 0$, e.g., $\mathbf{e}\equiv\mathbf{0}$, $\mathbf{q}\equiv\mathbf{0}$, or an empty active phase).

Writing $r_r := \sqrt{1-k_r^2}$ ($r\in\{p,m\}$), note also that Step~5 of the proof of Theorem~\ref{thm:universal} establishes one sufficient uniaxial parallel-strain limiting family ($f = r_p/(r_p+r_m)$ for equal stiffnesses), not a uniqueness classification of all extremizing sequences: for example, in a clamped shear-transfer $z$-laminate, solving $\sigma_{13} = c_{44}^p\gamma_p - e_{15}E_1 = c_{44}^m\gamma_m - q_{15}H_1$ under $f\gamma_p+(1-f)\gamma_m=0$ yields $\alpha_{11}^{\clamp} = -f(1-f)e_{15}q_{15}/(f c_{44}^m + (1-f)c_{44}^p)$, so for equal shear stiffnesses and opposite-phase parasitic parameter $\delta\downarrow 0$, $\lim_{\delta\downarrow 0}k_{\eff}^2 = f(1-f)k_p^2 k_m^2/[(1-fk_p^2)(1-(1-f)k_m^2)]$, which equals $(k_{\ME}^\star(k_p,k_m))^2$ at $f = r_m/(r_p+r_m)$ (differing from $r_p/(r_p+r_m)$ whenever $k_p\neq k_m$), and decoupled biaxial planar-strain laminates reproduce the same limiting value. In the weak-coupling regime $k_p,k_m \ll 1$, the AM--GM balance between projected and complementary stress energies gives the asymptotic $k_{\ME}^\star(k_p,k_m) = \frac{1}{2}k_p k_m + O(k_p k_m(k_p^2+k_m^2))$, i.e., a factor of $1/2$ tighter than the naive product $k_p k_m$.

The number $k_{\ME}^\star$ also arises in one dimension. Join a piezoelectric bar and a piezomagnetic bar by an ideal rigid lever, without any parasitic shunting. The squared coupling is then the limit formula of the same Step~5, where the lever ratio sets $t\in(0,1)$ freely, so its maximum over the lever ratio is $(k_{\ME}^\star)^2$ (cf.~Wang and Liu~\cite{WangLiu2014}). The content of Theorem~\ref{thm:universal} is that no three-dimensional geometry does better. The passive-phase $\FoM_{\ME}$ cap~\eqref{eq:fom_nogo} likewise places the 1D rigid-lever energy-conversion observation of Wang and Liu~\cite{WangLiu2014}---that open-circuit electric-field response $\alpha_E$ can be engineered arbitrarily large while static-electric-energy conversion has a finite ultimate limit---on a rigorous general 3D continuum homogenization footing.

Table~\ref{tab:pairs} and Figure~\ref{fig:universal}(a) summarize the exact Theorem~\ref{thm:universal} ceilings for seven SPD-verified multiferroic benchmark pairs compiled from the literature. We report $1/k_{\ME}^\star$ as a dimensionless ratio relative to the elementary unit stability reference $k_{\ME}\le 1$ (distinguished from the sharper material-dependent excess-susceptibility inequality of Brown--Hornreich--Shtrikman~\cite{Brown1968} whenever the joint coupled excess-susceptibility tensor is positive semidefinite).

Reconciling Table~\ref{tab:pairs} with the three multilayer values reported in the abstract of Avellaneda and Harsh\'e~\cite{AvellanedaHarshe1994}---$\mathrm{CoFe}_2\mathrm{O}_4$/PZT-5H ($k_{\mathrm{me}}=14\%$), Terfenol-D/PZT-5A ($22\%$), and Terfenol-D/PZT-4 ($30\%$)---highlights sensitivity to constituent parameters and coupling conventions: their $22\%$ for Terfenol-D/PZT-5A sits strictly below our Table~\ref{tab:pairs} ceiling $30.52\%$; their $14\%$ for $\mathrm{CoFe}_2\mathrm{O}_4$/PZT-5H (vs.\ our Table~\ref{tab:pairs} ceiling $5.29\%$ for PZT-5A/$\mathrm{CoFe}_2\mathrm{O}_4$) may reflect different constituent parameters and/or coupling normalization (our modified Li/Pan $\mathrm{CoFe}_2\mathrm{O}_4$ benchmark has maximum coupling $k_m = k_{m,33} = 0.1114$ along the $33$ axis with $\mu_{33}=157\times 10^{-6}\,\mathrm{N/A^2}$, whereas the $11$ axis with $\mu_{11}=+590\times 10^{-6}\,\mathrm{N/A^2}$ gives $k_{m,11}=0.1058$, in addition to PZT-5H vs.\ PZT-5A); and for Terfenol-D/PZT-4, combining standard PZT-4 longitudinal datasheet coupling $k_p \approx 0.709$~\cite{Berlincourt1964} with our SPD-stabilized Terfenol-D benchmark ($k_m=0.5951$) yields $k_{\ME}^\star\approx 26.9\%$ (below $30\%$), whereas a larger Terfenol-D coupling $k_m = 0.66$ yields $k_{\ME}^\star(0.709, 0.66) \approx 30.6\%$ (rounded $0.30588$), and differences from the $30\%$ abstract figure may reflect different constituent parameters and/or coupling normalization. Because we had access only to the abstract of Ref.~\cite{AvellanedaHarshe1994}, not to its constituent tables and its normalization of $k_{\mathrm{me}}$, we do not claim a table-by-table recomputation of their 1994 figures; unconditionally, Theorem~\ref{thm:universal} and Proposition~\ref{prop:strict} prove that for \emph{any} constituent tensors satisfying~(H1)--(H3), the exact 2-2 laminate coupling under~\eqref{eq:thm1_ratio} obeys $k_{\ME}^{\text{2-2}} < k_{\ME}^\star(k_p,k_m)$ strictly whenever $k_p k_m > 0$ (with trivial equality $0 = k_{\ME}^\star$ when $k_p k_m = 0$). Appendix~\ref{app:tensors} lists the sources of all benchmark tensors.
\end{remark}

\begin{table}[t]
\centering
\caption{Exact Theorem~\ref{thm:universal} universal 3D coupling ceilings $k_{\ME}^\star(k_p,k_m)$ across seven SPD-verified multiferroic constituent benchmark pairs (five-decimal upper bounds rounded outward are exact for the stated SPD benchmark tensors and sensitive to constituent parameter choices), compared against the dimensionless single-phase unit stability reference $k_{\ME}\le 1$~\cite{Brown1968}. Benchmark tensors are compiled from Refs.~\cite{HuangKuo1997,Li2000,Pan2001,Zhang2002_PMNPT,Berlincourt1964,Engdahl2000,Nan2008,PMC5539523_Sensors2017,PMC8470026_Sensors2021,PMC5448523_Materials2011} (parameter by parameter in Appendix~\ref{app:tensors}).}
\label{tab:pairs}
\small
\begin{tabular}{@{}llcccc@{}}
\toprule
Piezoelectric phase & Piezomagnetic phase & $k_p$ & $k_m$ & $k_{\ME}^\star(k_p,k_m)$ & $1 / k_{\ME}^\star$ \\
\midrule
$\mathrm{BaTiO}_3$ & $\mathrm{NiFe}_2\mathrm{O}_4^\ddagger$ & $0.5027$ & $0.0821$ & $0.02219$ & $45.08\times$ \\
$\mathrm{BaTiO}_3$ & $\mathrm{CoFe}_2\mathrm{O}_4$ & $0.5027$ & $0.1114$ & $0.03012$ & $33.20\times$ \\
PZT-5A$^\ddagger$ & $\mathrm{NiFe}_2\mathrm{O}_4^\ddagger$ & $0.7739$ & $0.0821$ & $0.03897$ & $25.66\times$ \\
PZT-5A$^\ddagger$ & $\mathrm{CoFe}_2\mathrm{O}_4$ & $0.7739$ & $0.1114$ & $0.05290$ & $18.90\times$ \\
PZT-5A$^\ddagger$ & Terfenol-D$^\ddagger$ & $0.7739$ & $0.5951$ & $0.30520$ & $3.28\times$ \\
PZT-5A$^\ddagger$ & Metglas-2605SA1$^\dagger$ & $0.7739$ & $0.7300$ & $0.39425$ & $2.54\times$ \\
PMN-0.30PT & Metglas-2605SA1$^\dagger$ & $0.9166$ & $0.7300$ & $0.52549$ & $1.90\times$ \\
\bottomrule
\end{tabular}
\\[2pt]
{\footnotesize $^\dagger$Indicative DC-biased annealed Metglas-2605SA1 insulating-limit SPD benchmark tensor ($k_m = 0.7300$; compliance from~\cite{PMC8470026_Sensors2021}; full assumed coefficients and source comparison in Appendix~\ref{app:tensors}). $^\ddagger$Representative literature-compiled SPD benchmark tensors (see Appendix~\ref{app:tensors} for substitutions and assumed $\mu_r$ values).}
\end{table}

\section{Clamping Inversion Dichotomy and 3D Thin-Film Substrate Laws}\label{sec:thm2}

\begin{theorem}[Free-vs-Clamped Inversion, Shared-Strain Substrate Shunting, and Rigid-Substrate Thin Films]\label{thm:clamping}
Assume \textup{(H1)--(H3)}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
    \item \emph{Macroscopic Free-vs-Clamped Ordering and Shear-Transfer Coupling Inversion:} On $Y = \T^3$, the stress-free ($\bar{\boldsymbol{\sigma}}=\mathbf{0}$) and macroscopically clamped ($\bar{\boldsymbol{\varepsilon}}=\mathbf{0}$) effective tensors satisfy
    \begin{equation}\label{eq:clamp_order}
        \mathbf{P}_{\free} \preceq \mathbf{P}_{\clamp}, \qquad \mathbf{\Pi}_{\clamp} \preceq \mathbf{\Pi}_{\free}, \qquad \mathbf{K}_{\eff}^{\clamp} \preceq \mathbf{K}_{\eff}^{\free},
    \end{equation}
    and the exact algebraic jump identity
    \begin{equation}\label{eq:clamp_jump}
        \boldsymbol{\alpha}_{\eff}^{\free} - \boldsymbol{\alpha}_{\eff}^{\clamp} \;=\; \mathbf{d}_{\eff}\,\mathbf{C}_{\eff}^{E,H}\,\mathbf{q}_{m,\eff}^T,
    \end{equation}
    where $\mathbf{C}_{\eff}^{E,H} = (\mathbf{s}_{\eff})^{-1}$, and $\mathbf{s}_{\eff}$, $\mathbf{d}_{\eff}$ and $\mathbf{q}_{m,\eff}$ are the blocks of $\mathbf{M}_{\eff}$ in~\eqref{eq:dual_min} at the places of $\mathbf{s}$, $\mathbf{d}$ and $\mathbf{q}_m$ in~\eqref{eq:LM_def}. Nevertheless, the dimensionless coupling norm $k_{\ME}^{\eff}$ is \emph{not} monotone under macroscopic clamping: on a $z$-stacked 2-2 $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ laminate with $[001]$ poling along $z$ at $f_p = 0.50$, full 3D macroscopic clamping ($\bar{\boldsymbol{\varepsilon}}=\mathbf{0}$) clamps the out-of-plane shear and normal strains ($\bar{\varepsilon}_{13}=\bar{\varepsilon}_{23}=\bar{\varepsilon}_{33}=0$), activating uniform interfacial shear-stress transfer ($\sigma_{13},\sigma_{23}$ via $e_{15}\leftrightarrow q_{15}$) so that the transverse coupling $k_{\ME,11}=k_{\ME,22}$ jumps from identically zero (when $\bar{\sigma}_{13}=\bar{\sigma}_{23}=0$) to $2.610\times 10^{-2}$ ($86.7\%$ of $k_{\ME}^\star = 0.03012$, matching an unclamped $x$-laminate of the same composition in Table~\ref{tab:gpu_heroes}), while the same-component longitudinal coupling $k_{\ME,33}$ increases $3.95\times$ (from $1.064\times 10^{-4}$ to $4.196\times 10^{-4}$); comparing clamped transverse shear $k_{\ME,11}$ against the near-zero free longitudinal baseline $k_{\ME,33}=1.064\times 10^{-4}$ yields a $245.4\times$ spectral-norm ratio (by contrast, clamping only in-plane strain with a traction-free top face enforces $\sigma_{13}=\sigma_{23}=\sigma_{33}\equiv 0$ and annihilates $\boldsymbol{\alpha}_{\eff}$ as in part~(c)(i)).

    \item \emph{Reduced-Kinematics Substrate-Energy-Shunting Degradation Ceiling:} In any reduced mechanical kinematics on a $d$-component stress/strain bundle whose reduced constitutive tensors $(\mathbf{C}_{\mathrm{red}},\allowbreak\mathbf{e}_{\mathrm{red}},\allowbreak\mathbf{q}_{\mathrm{red}},\allowbreak\boldsymbol{\kappa}_{\mathrm{red}}^\varepsilon,\allowbreak\boldsymbol{\mu}_{\mathrm{red}}^\varepsilon)$ satisfy the $d$-component analogues of~\textup{(H1)--(H3)} with uniform ellipticity and intrinsic couplings $k_p^{\mathrm{red}}, k_m^{\mathrm{red}} \in [0,1)$ obeying $k_r^{\mathrm{red}}\le k_r$---specifically either $d=6$ with full 3D tensors ($k_r^{\mathrm{red}}=k_r$) or $d=3$ with plane-stress tensors $(\mathbf{C}_{\mathrm{ps}},\allowbreak\mathbf{e}_{\mathrm{ps}},\allowbreak\mathbf{q}_{\mathrm{ps}},\allowbreak\boldsymbol{\kappa}_{\mathrm{ps}}^\varepsilon,\allowbreak\boldsymbol{\mu}_{\mathrm{ps}}^\varepsilon)$ obtained by algebraic Schur condensation of the eliminated traction-free components $J=\{33,23,13\}$ from the 3D~\textup{(H1)--(H3)} tensors (for which $k_r^{\mathrm{ps}}\le k_r$)---paired with a \emph{closed} linear admissible strain subspace $\mathcal{E}_{\mathrm{red}} \subset L^2_a(D;\R^d)$ (orthogonal complement $\mathcal{S}_{\mathrm{red}}:=\mathcal{E}_{\mathrm{red}}^\perp$) whose active-subspace strain projection $\mathbf{\Pi}_{\mathrm{red}}$ onto $(\mathbf{C}_{\mathrm{red}})^{1/2}\mathcal{E}_{\mathrm{red}}$ satisfies the energy-shunting bound
    \begin{equation}\label{eq:shunt_cond}
        \mathbf{0} \;\preceq\; \chi_{p\cup m}\,\mathbf{\Pi}_{\mathrm{red}}\,\chi_{p\cup m} \;\preceq\; (1-\eta)\,\mathbf{I}_{\mathcal{H}_p^{(d)}\oplus\mathcal{H}_m^{(d)}}, \qquad \eta \in [0,1),
    \end{equation}
    the reduced effective electromagnetic susceptibility obeys, for all $\mathbf{u},\mathbf{v}\in\R^3$,
    \begin{align}\label{eq:thm2b_bound}
        \left|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}^{\sub}\mathbf{v}\right|
        &\;\le\; k_{\ME}^{\sub}(k_p^{\mathrm{red}},k_m^{\mathrm{red}};\eta)\,\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\sub}\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\sub}\mathbf{v}\right)} \notag\\
        &\;\le\; k_{\ME}^{\sub}(k_p,k_m;\eta)\,\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\sub}\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\sub}\mathbf{v}\right)},
    \end{align}
    where
    \begin{equation}\label{eq:ksub}
        k_{\ME}^{\sub}(k_p,k_m;\eta) := \frac{(1-\eta)\,k_p\,k_m}{\sqrt{(1-\eta k_p^2)(1-\eta k_m^2)} + \sqrt{(1-k_p^2)(1-k_m^2)}}.
    \end{equation}
    In particular, in a laterally periodic 2-2 multilayer constrained to zero curvature (either kinematically or in a mirror-symmetric clad stack such as $m/p/\mathrm{sub}/p/m$ under symmetric excitation that suppresses bending) of active thicknesses $h_p,h_m$ bonded to a passive substrate of thickness $h_{\sub}$ with $h_{\sub}\mathbf{C}_{\sub}^{\mathrm{ps}} \succeq \lambda(h_p\mathbf{C}_p^{\mathrm{ps}} + h_m\mathbf{C}_m^{\mathrm{ps}})$ and zero out-of-plane tractions ($\sigma_{iz}=0$), two-stage plane-stress condensation reduces the system to the closed $3$-component space $\mathcal{E}_{\mathrm{red}}^{\mathrm{ps}} = \R^3_{\mathrm{ps}}$ on which~\eqref{eq:shunt_cond} holds identically with $\eta = \lambda/(1+\lambda)$ and $k_r^{\mathrm{ps}}\le k_r$. For $k_p k_m > 0$ and $\eta\in[0,1)$, the scalar ceiling coefficients satisfy $k_{\ME}^{\sub}(k_p^{\mathrm{ps}},k_m^{\mathrm{ps}};\eta) < k_{\ME}^{\sub}(k_p,k_m;\eta)$ if and only if $k_p^{\mathrm{ps}} < k_p$ or $k_m^{\mathrm{ps}} < k_m$ (in that case the second inequality in~\eqref{eq:thm2b_bound} is strict whenever both ports are nonzero, $\mathbf{u}\neq\mathbf{0}$ and $\mathbf{v}\neq\mathbf{0}$, while equality holds trivially when $\mathbf{u}=\mathbf{0}$, $\mathbf{v}=\mathbf{0}$, or $k_p k_m = 0$, or whenever $k_p^{\mathrm{ps}}=k_p$ and $k_m^{\mathrm{ps}}=k_m$; exact homogeneous and measurable strictness criteria are detailed in Remark~\ref{rem:thm2b_strictness}). For every $\eta\in[0,1)$ and $k_p k_m > 0$, \eqref{eq:ksub} is the sharp supremum over admissible contrast sequences satisfying~\eqref{eq:shunt_cond} in this shared-strain class---approached in the vanishing parasitic-shunting limit at
    \[
        t^\star(\eta) = \frac{\sqrt{(1-k_p^2)(1-\eta k_m^2)}}{\sqrt{(1-k_p^2)(1-\eta k_m^2)} + \sqrt{(1-k_m^2)(1-\eta k_p^2)}},
    \]
    recovering $k_{\ME}^\star(k_p,k_m)$ at $\eta=0$ and decaying strictly monotonically to $0$ as $\eta\to 1^-$ (and equaling $0$ identically when $k_p k_m = 0$).

    \item \emph{Exact 3D Rigid-Substrate Thin-Film Dichotomy:} Let $\Omega_h = \T_a^2\times(0,h)$ be a laterally periodic 3D film rigidly clamped at $z=0$ ($\mathbf{u}|_{z=0}=\mathbf{0}$) with a traction-free top face at $z=h$ ($\boldsymbol{\sigma}\mathbf{e}_3|_{z=h}=\mathbf{0}$), under uniform macroscopic $(\bar{\mathbf{E}},\bar{\mathbf{H}})$ with $\T_a^2\times\T_h$-periodic electromagnetic potential fluctuations $(\tilde{\phi},\tilde{\psi})$.
    \begin{enumerate}[label=\textup{(\roman*)},nosep]
        \item \emph{Horizontally Uniform 2-2 Multilayer Annihilation:} If \emph{all constitutive tensors} $(\mathbf{C}^{E,H},\allowbreak\mathbf{e},\allowbreak\mathbf{q},\allowbreak\boldsymbol{\kappa}^\varepsilon,\allowbreak\boldsymbol{\mu}^\varepsilon)$ depend only on $z$ (horizontally translation-invariant 2-2 connectivity), then $\boldsymbol{\alpha}_{\eff}^{\text{2-2, rigid}} \equiv \mathbf{0}$ identically for every $h > 0$ (and identically under Dirichlet fluctuation boundary conditions $\tilde{\phi}|_{z=0,h}=0$ and $\tilde{\psi}|_{z=0,h}=0$).
        \item \emph{Extruded 1-3 Vertical Nanopillar Two-Sided $O(a/h)$ Convergence Estimate:} If \emph{all constitutive tensors} are $z$-independent extruded fields of a fixed rescaled lateral cross-section $\mathbf{L}(x,y,z) = \widehat{\mathbf{L}}(x/a,\allowbreak y/a)$ on $\T_a^2$ (1-3 connectivity), then there exists a constant $C > 0$ depending only on the rescaled cross-section geometry and ellipticity constants $\ell_\pm$ (independent of $h$ and $a$) such that for all $h > a$,
        \begin{equation}\label{eq:13_escape}
            \mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}} - C\frac{a}{h}\,\mathbf{I}_6
            \;\preceq\; \mathbf{K}_{\eff}^{\text{1-3, rigid}}(h/a)
            \;\preceq\; \mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}} + C\frac{a}{h}\,\mathbf{I}_6,
        \end{equation}
        where $\mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}$ is the exact $z$-uniform ($\T_a^2\times\T_h$-periodic) in-plane-clamped ($\bar{\varepsilon}_{xx}=\bar{\varepsilon}_{yy}=\bar{\varepsilon}_{xy}=0$), vertically free ($\bar{\sigma}_{zz}=\bar{\sigma}_{xz}=\bar{\sigma}_{yz}=0$) 1-3 bulk tensor. Consequently, $\boldsymbol{\alpha}_{\eff}^{\text{1-3, rigid}}(h/a)$ converges to $\boldsymbol{\alpha}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}$ with a two-sided upper error estimate of order $O(a/h)$ as $h/a\to\infty$ (establishing neither monotonicity in $h/a$ nor a nonzero leading asymptotic coefficient; the axisymmetric FEM study in Section~\ref{sec:numerics} tests an analogous laterally confined circular-cylinder BVP sharing the same $O(a/h)$ boundary-layer energy mechanism). (While special isotropic-trace couplings such as $\mathbf{C}^{E,H}=\mathbf{I}_6$, $\mathbf{e}\boldsymbol{\varepsilon}=\chi_p\mathbf{e}_3\tr\boldsymbol{\varepsilon}$, $\mathbf{q}\boldsymbol{\varepsilon}=\chi_m\mathbf{e}_3\tr\boldsymbol{\varepsilon}$ cancel laterally via the 2D lateral Poisson solution $\Delta_\perp\phi=\chi_p E_3+\chi_m H_3-\langle\cdot\rangle$, the $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ and PZT-5A/Terfenol-D pillars computed in Section~\ref{sec:numerics} retain large nonzero longitudinal coupling $\alpha_{\eff,33}^{\text{1-3, }\parallel\text{-clamped}}$.)
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Proof of~\eqref{eq:clamp_order}--\eqref{eq:clamp_jump} and shear-transfer calculation).} Since $\mathcal{S}_{\free}\subset\mathcal{S}_{\clamp}$, we have $\mathcal{V}_{\free}\subset\mathcal{V}_{\clamp}$, hence $\mathbf{P}_{\free}\preceq\mathbf{P}_{\clamp}$, $\mathbf{\Pi}_{\clamp}\preceq\mathbf{\Pi}_{\free}$, and $\mathbf{K}_{\eff}^{\clamp}\preceq\mathbf{K}_{\eff}^{\free}$ by~\eqref{eq:schur_proj}. Partitioning $\mathbf{M}_{\eff} = \begin{pmatrix}\mathbf{s}_{\eff} & \mathbf{B}_{\eff}^T\\ \mathbf{B}_{\eff} & \mathbf{K}_{\eff}^{\free}\end{pmatrix}$ with $\mathbf{B}_{\eff} = (\mathbf{d}_{\eff}^T, \mathbf{q}_{m,\eff}^T)^T$, block inversion gives $\mathbf{K}_{\eff}^{\clamp} = (\mathbf{L}_{\eff}[6{:}12,6{:}12])^{-1} = \mathbf{K}_{\eff}^{\free} - \mathbf{B}_{\eff}\mathbf{s}_{\eff}^{-1}\mathbf{B}_{\eff}^T$, whose $(1,2)$ electromagnetic block is~\eqref{eq:clamp_jump}. For a $z$-laminate of transversely isotropic $6mm$ layers poled along $z$, uniform $E_1, H_1$ couple solely to the out-of-plane shear (in standard Voigt engineering constants, $\gamma_{13}=2\varepsilon_{13}$) via $e_{15}, q_{15}$: under $\bar{\sigma}_{13}=0$ ($\mathrm{BC}=\free$), interfacial continuity forces $\sigma_{13}\equiv 0$ in both layers, annihilating $\alpha_{11}^{\free}=0$; under $\bar{\gamma}_{13}=0$ ($\mathrm{BC}=\clamp$), nonzero uniform $\sigma_{13} = -(f_p e_{15} E_1/c_{44}^p + f_m q_{15} H_1/c_{44}^m)/(f_p/c_{44}^p + f_m/c_{44}^m)$ transfers shear stress across the $z$-interfaces, activating $\alpha_{11}^{\clamp} = -f_p f_m e_{15} q_{15}/(f_p c_{44}^m + f_m c_{44}^p) = -3.613\times 10^{-8}\,\mathrm{s/m}$ (matching~\eqref{eq:clamp_jump} identically) and producing the $245.4\times$ spectral-norm jump (comparing free longitudinal $k_{33}$ with clamped transverse shear $k_{11}=k_{22}$, versus a $3.95\times$ jump in same-component longitudinal $k_{33}$) at $f_p=0.50$.

\emph{Step 2 (Proof of~\eqref{eq:thm2b_bound}--\eqref{eq:ksub}).}
\emph{2(i) Reduced-kinematics shunting bound.} Note first the zero-coupling endpoint: if $k_p^{\mathrm{red}} = 0$, then by the reduced analogue of~\eqref{eq:kp_def}--\eqref{eq:kp_ineq} and uniform positive definiteness of $\mathbf{s}_{\mathrm{red}}$ and $\boldsymbol{\kappa}_{\mathrm{red}}^\sigma$, $\mathbf{d}_{\mathrm{red}}\mathbf{s}_{\mathrm{red}}^{-1}\mathbf{d}_{\mathrm{red}}^T = \mathbf{0}$ a.e.\ on $\Omega_p$, which forces $\mathbf{d}_{\mathrm{red}} = \mathbf{0}$ and hence $\mathbf{e}_{\mathrm{red}} = \mathbf{d}_{\mathrm{red}}\mathbf{C}_{\mathrm{red}} = \mathbf{0}$ a.e.\ on $D$; therefore $\mathbf{a}(\mathbf{E})\equiv\mathbf{0}$ and $\boldsymbol{\alpha}_{\eff}^{\sub}\equiv\mathbf{0}$ identically (and identically when $k_m^{\mathrm{red}}=0$). Thus if $k_p^{\mathrm{red}} k_m^{\mathrm{red}} = 0$ or $\mathbf{u}^T\boldsymbol{\alpha}_{\eff}^{\sub}\mathbf{v}=0$, \eqref{eq:thm2b_bound} is trivial ($0 \le k_{\ME}^{\sub}$). Otherwise $k_p^{\mathrm{red}}, k_m^{\mathrm{red}} \in (0,1)$; write $\widetilde{\mathbf{\Pi}} := \chi_{p\cup m}\mathbf{\Pi}_{\mathrm{red}}\chi_{p\cup m}$ with $0 \preceq \widetilde{\mathbf{\Pi}} \preceq s\mathbf{I}$ where $s := 1-\eta \in (0,1]$, and work in the primal branch of~\eqref{eq:schur_proj} on the closed subspace $\mathcal{E}_{\mathrm{red}}$ after port normalization via Lemma~\ref{lem:master}(c). Let $(\mathbf{E}_-,\mathbf{H}_-)$ achieve $\mathcal{Q}_- = 2(1-\rho)$ with $\rho > 0$. Testing $(\mathbf{E}_-,-\mathbf{H}_-)$ in $\mathcal{Q}_+ = 2(1+\rho)$ yields $\gamma := -\langle\mathbf{a}_-,\widetilde{\mathbf{\Pi}}\mathbf{b}_-\rangle_{L^2_a} \ge \rho > 0$. Compressing $0 \preceq \widetilde{\mathbf{\Pi}} \preceq s\mathbf{I}$ onto orthonormal $\{\hat{\mathbf{a}},\hat{\mathbf{b}}\}$ gives $\mathbf{G}_\Pi = \begin{pmatrix}q_1/x_1 & -\gamma/\sqrt{x_1 x_2}\\ -\gamma/\sqrt{x_1 x_2} & q_2/x_2\end{pmatrix}$ with $0\preceq\mathbf{G}_\Pi\preceq s\mathbf{I}_2$. Setting $v_i := sx_i - q_i \ge 0$, we obtain $q_1 q_2 \ge \gamma^2$, $v_1 v_2 \ge \gamma^2$, and $x_i = (q_i+v_i)/s$. By the reduced analogues of~\eqref{eq:kp_ineq}--\eqref{eq:km_ineq},
\begin{align*}
    2(1-\rho) = \mathcal{Q}_-
    &\ge \frac{1-(k_p^{\mathrm{red}})^2}{(k_p^{\mathrm{red}})^2}x_1 + \frac{1-(k_m^{\mathrm{red}})^2}{(k_m^{\mathrm{red}})^2}x_2 + q_1 + q_2 - 2\gamma \\
    &= q_1\frac{1-\eta (k_p^{\mathrm{red}})^2}{s (k_p^{\mathrm{red}})^2} + q_2\frac{1-\eta (k_m^{\mathrm{red}})^2}{s (k_m^{\mathrm{red}})^2} + v_1\frac{1-(k_p^{\mathrm{red}})^2}{s (k_p^{\mathrm{red}})^2} + v_2\frac{1-(k_m^{\mathrm{red}})^2}{s (k_m^{\mathrm{red}})^2} - 2\gamma \\
    &\ge 2\gamma\left(\frac{\sqrt{(1-\eta (k_p^{\mathrm{red}})^2)(1-\eta (k_m^{\mathrm{red}})^2)} + \sqrt{(1-(k_p^{\mathrm{red}})^2)(1-(k_m^{\mathrm{red}})^2)}}{s\, k_p^{\mathrm{red}} k_m^{\mathrm{red}}} - 1\right).
\end{align*}
Since $1-\eta (k_r^{\mathrm{red}})^2 \ge 1-\eta = s$ and $k_p^{\mathrm{red}} k_m^{\mathrm{red}} < 1$, the bracket is strictly positive; setting $\gamma \ge \rho$ and solving for $\rho$ proves the first inequality in~\eqref{eq:thm2b_bound}.

\emph{2(ii) Two-stage plane-stress condensation and monotonicity.} In the zero-curvature uniform-in-plane-strain 2-2 + substrate model (total thickness $H = h_p + h_m + h_{\sub}$ and volume fractions $f_r = h_r/H$), first eliminate the relaxed out-of-plane strain components $J = \{33,23,13\}$ via $\boldsymbol{\sigma}_J = \mathbf{0}$ inside each layer to obtain the plane-stress-condensed tensors $\mathbf{C}^{\mathrm{ps}} = \mathbf{C}_{II} - \mathbf{C}_{IJ}\mathbf{C}_{JJ}^{-1}\mathbf{C}_{JI} = (\mathbf{s}_{II})^{-1}$, $\mathbf{e}_{\mathrm{ps}} = \mathbf{e}_I - \mathbf{e}_J\mathbf{C}_{JJ}^{-1}\mathbf{C}_{JI}$, and $\boldsymbol{\kappa}_{\mathrm{ps}}^\varepsilon = \boldsymbol{\kappa}^\varepsilon + \mathbf{e}_J\mathbf{C}_{JJ}^{-1}\mathbf{e}_J^T$ (and identically for $\mathbf{q}_{\mathrm{ps}},\boldsymbol{\mu}_{\mathrm{ps}}^\varepsilon$, with the diagonal constitutive blocks $\mathbf{C}^{\mathrm{ps}},\boldsymbol{\kappa}_{\mathrm{ps}}^\varepsilon,\boldsymbol{\mu}_{\mathrm{ps}}^\varepsilon$ uniformly SPD by~(H2)). Because restricting $\boldsymbol{\sigma}$ to $\R^3_I\times\{\mathbf{0}\}_J$ leaves $\boldsymbol{\kappa}^\sigma,\boldsymbol{\mu}^\sigma$ invariant while contracting the Schur complement ($\mathbf{d}_I(\mathbf{s}_{II})^{-1}\mathbf{d}_I^T \preceq \mathbf{d}\mathbf{s}^{-1}\mathbf{d}^T$), the condensed coupling factors obey $0\le k_p^{\mathrm{ps}}\le k_p$ and $0\le k_m^{\mathrm{ps}}\le k_m$. On the closed reduced shared in-plane strain space $\mathcal{E}_{\mathrm{red}} = \R^3_I$ with volume-averaged inner product $\langle\cdot,\cdot\rangle_H$, any active-subspace trial $\mathbf{g} = (\mathbf{g}_p,\mathbf{g}_m,\mathbf{0})$ satisfies $\|\mathbf{\Pi}_{\mathrm{red}}\mathbf{g}\|_{L^2_a}^2 = \max_{\boldsymbol{\varepsilon}_I\in\R^3\setminus\{\mathbf{0}\}}\frac{\langle\mathbf{g},(\mathbf{C}^{\mathrm{ps}})^{1/2}\boldsymbol{\varepsilon}_I\rangle_{L^2_a}^2}{\boldsymbol{\varepsilon}_I^T(f_p\mathbf{C}_p^{\mathrm{ps}}+f_m\mathbf{C}_m^{\mathrm{ps}}+f_{\sub}\mathbf{C}_{\sub}^{\mathrm{ps}})\boldsymbol{\varepsilon}_I} \le \frac{1}{1+\lambda}\|\mathbf{g}\|_{L^2_a}^2 = (1-\eta)\|\mathbf{g}\|_{L^2_a}^2$, verifying~\eqref{eq:shunt_cond} identically for $(k_p^{\mathrm{ps}},k_m^{\mathrm{ps}})$. To prove the second inequality in~\eqref{eq:thm2b_bound} and its monotonicity for $\eta\in[0,1)$: (i)~if $k_p k_m = 0$, then $0\le k_r^{\mathrm{red}}\le k_r$ forces $k_p^{\mathrm{red}} k_m^{\mathrm{red}} = 0$, so both sides vanish ($0=0$); (ii)~if $k_p k_m > 0$ and $k_p^{\mathrm{red}} k_m^{\mathrm{red}} = 0$, then $k_{\ME}^{\sub}(k_p^{\mathrm{red}},k_m^{\mathrm{red}};\eta) = 0 < k_{\ME}^{\sub}(k_p,k_m;\eta)$ strictly; (iii)~if $k_p^{\mathrm{red}}, k_m^{\mathrm{red}} \in (0,1)$ (so also $k_p, k_m \in (0,1)$), rewriting $1/k_{\ME}^{\sub}(k_p,k_m;\eta) = \frac{1}{1-\eta}[\sqrt{(k_p^{-2}-\eta)(k_m^{-2}-\eta)} + \sqrt{(k_p^{-2}-1)(k_m^{-2}-1)}]$ shows that $k_{\ME}^{\sub}$ is strictly increasing in both arguments on $(0,1)^2$, whence $k_{\ME}^{\sub}(k_p^{\mathrm{red}},k_m^{\mathrm{red}};\eta)\le k_{\ME}^{\sub}(k_p,k_m;\eta)$, strictly iff $k_p^{\mathrm{red}}<k_p$ or $k_m^{\mathrm{red}}<k_m$. (In unrestricted 3D $H^1$, localizing test displacements near a Lebesgue density point of $\Omega_p$ gives $\|\chi_{p\cup m}\mathbf{\Pi}_{\mathrm{tot}}\chi_{p\cup m}\|_{\op}=1$, which is why~\eqref{eq:shunt_cond} governs reduced shared-strain kinematics while full 3D rigid-substrate films are treated in part~(c).)

\emph{2(iii) Limiting sharpness enforcing~\eqref{eq:shunt_cond}.} If $\eta=0$, omit the substrate ($f_{\sub}=0$, $f_p+f_m=1$) and use Theorem~\ref{thm:universal} Step~5. For $\eta\in(0,1)$ ($s:=1-\eta$, $\lambda:=\eta/s$), take a mirror-symmetric five-layer clad stack $m/p/\mathrm{sub}/p/m$ under zero-curvature symmetric loading (or a bending-constrained 2-2 + passive-substrate multilayer) stacked along $x_3$ with total thickness fractions $f_{\sub}:=\eta$ and $f_p+f_m=1-\eta$ chosen uniquely so that $t := f_p c_p^E/S_{\mathrm{act}} = t^\star(\eta)$ ($S_{\mathrm{act}}:=f_p c_p^E+f_m c_m^H$, explicitly $f_p=(1-\eta)\frac{t^\star c_m^H}{t^\star c_m^H+(1-t^\star)c_p^E}$ and $f_m=1-\eta-f_p$). Set diagonal stiffnesses $\mathbf{C}_p^{E,H}=\diag(c_p^E,c_0,\dots,c_0)$, $\mathbf{C}_m^{E,H}=\diag(c_m^H,c_0,\dots,c_0)$, $\mathbf{C}_{\sub}=\diag(c_{\sub},c_0,\dots,c_0)$ with $c_{\sub}:=S_{\mathrm{act}}/(1-\eta)>0$ and common spectator stiffness $c_0>0$ (zero Poisson coupling so $\mathbf{C}^{\mathrm{ps}}=\mathbf{C}_{II}$). Then $f_{\sub}c_{\sub} = \lambda S_{\mathrm{act}}$ in component $11$ \emph{and} $f_{\sub}c_0 = \eta c_0 = \lambda(f_p+f_m)c_0$ in every spectator component, so the full matrix identity $f_{\sub}\mathbf{C}_{\sub}^{\mathrm{ps}} = \lambda(f_p\mathbf{C}_p^{\mathrm{ps}}+f_m\mathbf{C}_m^{\mathrm{ps}})$ and the full operator hypothesis~\eqref{eq:shunt_cond} hold identically across every strain component. Choose sole nonzero couplings $e_{11}=e_p:=k_p\sqrt{c_p^E\kappa_p^\sigma}$ on $\Omega_p$ and $q_{11}=q_m:=k_m\sqrt{c_m^H\mu_m^\sigma}$ on $\Omega_m$ ($\mathbf{e}_J=\mathbf{q}_J=\mathbf{0}$, so $k_r^{\mathrm{ps}}=k_r$), and diagonal clamped EM tensors with $\kappa_{11}^\varepsilon|_{\Omega_p}=(1-k_p^2)\kappa_p^\sigma$, $\kappa_{11}^\varepsilon|_{\Omega_m}=\kappa_m>0$, $\kappa_{11}^\varepsilon|_{\Omega_{\sub}}=\kappa_{\sub}>0$, $\mu_{11}^\varepsilon|_{\Omega_m}=(1-k_m^2)\mu_m^\sigma$, $\mu_{11}^\varepsilon|_{\Omega_p}=\mu_p>0$, $\mu_{11}^\varepsilon|_{\Omega_{\sub}}=\mu_{\sub}>0$. Zero mean axial stress under $(\bar{\mathbf{E}},\bar{\mathbf{H}})=(E\mathbf{e}_1,H\mathbf{e}_1)$ yields $\varepsilon_{11}=(s/S_{\mathrm{act}})(f_p e_p E + f_m q_m H)$, and sending $\kappa_m/\kappa_p^\sigma, \kappa_{\sub}/\kappa_p^\sigma, \mu_p/\mu_m^\sigma, \mu_{\sub}/\mu_m^\sigma \to 0^+$ yields
\[
    k^2(t) := \lim k_{\ME,11}^2(t) = \frac{s^2\,t(1-t)\,k_p^2 k_m^2}{\big(1-k_p^2+st k_p^2\big)\big(1-k_m^2+s(1-t)k_m^2\big)}.
\]
Writing $r_r:=\sqrt{1-k_r^2}$, $a_r:=\sqrt{1-\eta k_r^2}$ (so $r_r^2+sk_r^2=a_r^2$) and $\xi:=t/(1-t)\in(0,\infty)$, AM--GM gives $s^2 k_p^2 k_m^2/k^2(t) = (\xi^{-1}r_p^2+a_p^2)(\xi r_m^2+a_m^2) = r_p^2 r_m^2 + a_p^2 a_m^2 + \xi a_p^2 r_m^2 + \xi^{-1} r_p^2 a_m^2 \ge (a_p a_m + r_p r_m)^2$, with exact equality at $\xi^\star=(r_p a_m)/(a_p r_m) \iff t=t^\star(\eta)$, proving $\max_{t\in(0,1)}k(t)=k_{\ME}^{\sub}(k_p,k_m;\eta)$ analytically.

\emph{Step 3 (Proof of 2-2 rigid-substrate annihilation).} On $\Omega_h = \T_a^2\times(0,h)$ with all constitutive tensors depending only on $z$ and uniform $(\bar{\mathbf{E}},\bar{\mathbf{H}})$, uniqueness of the coercive weak solution (Lax--Milgram) and horizontal translation invariance force $\mathbf{u}=\mathbf{u}(z)$, $\tilde{\phi}=\tilde{\phi}(z)$, and $\tilde{\psi}=\tilde{\psi}(z)$. Hence $\varepsilon_{xx}=\varepsilon_{yy}=\varepsilon_{xy}\equiv 0$. Mechanical equilibrium $\partial_z\sigma_{iz}(z)=0$ with traction-free top $\sigma_{iz}(h)=0$ gives $\sigma_{xz}=\sigma_{yz}=\sigma_{zz}\equiv 0$ on $(0,h)$. Eliminating $(\varepsilon_{xz},\varepsilon_{yz},\varepsilon_{zz})$ pointwise inside each phase produces zero cross-coupling ($\mathbf{q}=\mathbf{0}$ on $\Omega_p$, $\mathbf{e}=\mathbf{0}$ on $\Omega_m$), with $\mathbf{H}_\parallel(z)=\bar{\mathbf{H}}_\parallel$ and $B_z(z)=\bar{B}_z$. Thus $\langle\mathbf{D}\rangle_{\Omega_h}$ is independent of $\bar{\mathbf{H}}$, proving $\boldsymbol{\alpha}_{\eff}^{\text{2-2, rigid}}\equiv\mathbf{0}$.

\emph{Step 4 (Proof of 1-3 nanopillar two-sided $O(a/h)$ convergence via primal bottom cutoff and dual top stress corrector).} Let $\mathcal{U}_{\mathrm{rigid}} = \{\mathbf{u}\in H^1(\Omega_h;\R^3) : \mathbf{u}\text{ is }\T_a^2\text{-periodic},\,\mathbf{u}|_{z=0}=\mathbf{0}\}$, and let
\[
    \mathcal{U}_{\parallel\text{-clamped}}^{\per} := \big\{\mathbf{u} = z\,\mathbf{c} + \tilde{\mathbf{u}} : \mathbf{c} = (2\bar{\varepsilon}_{xz},2\bar{\varepsilon}_{yz},\bar{\varepsilon}_{zz})^T\in\R^3,\;\tilde{\mathbf{u}}\in H^1_{\per}(\T_a^2\times\T_h;\R^3),\;\langle\tilde{\mathbf{u}}\rangle_{\Omega_h}=\mathbf{0}\big\}
\]
be the bulk $z$-periodic in-plane-clamped, vertically free displacement space defining $\mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}$.

\emph{Lower bound (primal bottom cutoff):} For prescribed macroscopic fluxes $(\bar{\mathbf{D}},\bar{\mathbf{B}})\in\R^6$, Lemma~\ref{lem:master}(b)~\eqref{eq:mixed_primal} characterizes $(\mathbf{K}_{\eff}^{\mathrm{BC}})^{-1}$ by the strictly convex primal internal-energy minimum principle over shared $\T_a^2\times\T_h$-periodic flux spaces $\mathcal{F}_{\per}(\Omega_h)\times\mathcal{F}_{\per}(\Omega_h)$ and $\mathbf{u}\in\mathcal{U}_{\mathrm{BC}}$:
\[
    \begin{pmatrix}\bar{\mathbf{D}}\\\bar{\mathbf{B}}\end{pmatrix}^T (\mathbf{K}_{\eff}^{\mathrm{BC}})^{-1} \begin{pmatrix}\bar{\mathbf{D}}\\\bar{\mathbf{B}}\end{pmatrix}
    = \min_{\substack{\mathbf{u}\in\mathcal{U}_{\mathrm{BC}}\\ \mathbf{D}\in\bar{\mathbf{D}}+\mathcal{F}_{\per}(\Omega_h)\\ \mathbf{B}\in\bar{\mathbf{B}}+\mathcal{F}_{\per}(\Omega_h)}}
    \frac{1}{|\Omega_h|}\int_{\Omega_h} \begin{pmatrix}\nabla_s\mathbf{u}\\ \mathbf{D}\\ \mathbf{B}\end{pmatrix}^T \mathbf{L}(\mathbf{x})\begin{pmatrix}\nabla_s\mathbf{u}\\ \mathbf{D}\\ \mathbf{B}\end{pmatrix} d^3x.
\]
Fix any unit $(\bar{\mathbf{D}},\bar{\mathbf{B}})\in\R^6$ and let $(\mathbf{u}_{\mathrm{uni}},\mathbf{D}_{\mathrm{uni}},\mathbf{B}_{\mathrm{uni}})$ be the unique minimizer over $\mathcal{U}_{\parallel\text{-clamped}}^{\per}$. By $z$-translation invariance of the extruded coefficients $\mathbf{L}(x,y,z)=\widehat{\mathbf{L}}(x/a,y/a)$ on $\T_a^2\times\T_h$ and Lax--Milgram uniqueness, $\mathbf{u}_{\mathrm{uni}}(x,y,z) = z\,\mathbf{c}_{\mathrm{uni}} + \tilde{\mathbf{u}}_{\mathrm{uni}}(x,y)$ (with zero-mean $\T_a^2$-periodic $\tilde{\mathbf{u}}_{\mathrm{uni}} \in H^1_{\per}(\T_a^2;\R^3)$) and $(\mathbf{D}_{\mathrm{uni}}(x,y),\mathbf{B}_{\mathrm{uni}}(x,y))$ are strictly independent of $z$. Because $\nabla_s(z\,\mathbf{c}_{\mathrm{uni}})$ is constant and $\nabla_s\tilde{\mathbf{u}}_{\mathrm{uni}}$ has zero mean on $\T_a^2$, they are $L^2(\T_a^2)$-orthogonal; uniform coercivity of $\mathbf{L}$ bounds $|\mathbf{c}_{\mathrm{uni}}|^2 \le C_0$ and $\|\nabla_s\tilde{\mathbf{u}}_{\mathrm{uni}}\|_{L^2(\T_a^2)}^2 \le C_0 a^2$ independently of $h,a$, and Poincar\'e--Korn on $\T_a^2$~\cite{Ciarlet2013} gives $\|\tilde{\mathbf{u}}_{\mathrm{uni}}\|_{L^2(\T_a^2)} \le C_1 a \|\nabla_s\tilde{\mathbf{u}}_{\mathrm{uni}}\|_{L^2(\T_a^2)}$. Define the admissible rigid-substrate trial triple $(\mathbf{u}_{\mathrm{tr}},\mathbf{D}_{\mathrm{uni}},\mathbf{B}_{\mathrm{uni}})$ via $\chi_a(z) := \min(z/a, 1)$:
\[
    \mathbf{u}_{\mathrm{tr}}(x,y,z) := z\,\mathbf{c}_{\mathrm{uni}} + \chi_a(z)\,\tilde{\mathbf{u}}_{\mathrm{uni}}(x,y) \in \mathcal{U}_{\mathrm{rigid}},
\]
leaving $(\mathbf{D}_{\mathrm{uni}},\mathbf{B}_{\mathrm{uni}})$ untouched (no constraint applies at the traction-free top $z=h$, and $\mathbf{u}_{\mathrm{tr}}|_{z=0}=\mathbf{0}$). On $z\in(a,h)$, $(\nabla_s\mathbf{u}_{\mathrm{tr}},\mathbf{D}_{\mathrm{uni}},\mathbf{B}_{\mathrm{uni}})$ coincides identically with the bulk minimizer. On $z\in(0,a)$ (volume fraction $a/h$), $|\nabla_s(\chi_a\tilde{\mathbf{u}}_{\mathrm{uni}})| \le |\nabla_s\tilde{\mathbf{u}}_{\mathrm{uni}}| + a^{-1}|\tilde{\mathbf{u}}_{\mathrm{uni}}|$, so the primal energy increment is bounded above by $C_1'(a/h)$ with $C_1'$ depending only on $C_0,C_1,\ell_\pm$. Thus $(\mathbf{K}_{\eff}^{\text{1-3, rigid}}(h/a))^{-1} \preceq (\mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}})^{-1} + C_1'\frac{a}{h}\mathbf{I}_6$. Inverting both sides and applying $(A+\epsilon\mathbf{I})^{-1} \succeq A^{-1} - \epsilon\|A^{-1}\|_{\op}^2\mathbf{I}$ yields the left inequality of~\eqref{eq:13_escape} with $C_1 := C_1'\|\mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}\|_{\op}^2$.

\emph{Upper bound (dual top stress corrector):} In the dual minimum principle over $\mathcal{S}_{\mathrm{rigid}} := (\nabla_s\mathcal{U}_{\mathrm{rigid}})^\perp = \{\boldsymbol{\sigma}\in L^2(\Omega_h;\R^6) : \int_{\Omega_h}\boldsymbol{\sigma}:\nabla_s\mathbf{v}\,d^3x = 0\ \forall\mathbf{v}\in\mathcal{U}_{\mathrm{rigid}}\}$ and $(\mathbf{E},\mathbf{H}) \in (\bar{\mathbf{E}}+\mathcal{G}_{\per}(\Omega_h))\times(\bar{\mathbf{H}}+\mathcal{G}_{\per}(\Omega_h))$, let $(\boldsymbol{\sigma}_{\mathrm{uni}}(x,y),\mathbf{E}_{\mathrm{uni}}(x,y),\mathbf{H}_{\mathrm{uni}}(x,y))$ be the unique $z$-independent minimizer of the bulk $z$-periodic $\parallel$-clamped dual problem for a unit $(\bar{\mathbf{E}},\bar{\mathbf{H}})\in\R^6$. It obeys $\divop_{x,y}\boldsymbol{\sigma}_{\mathrm{uni}}=\mathbf{0}$ in $\mathcal{D}'(\T_a^2)$, zero lateral mean vertical traction $\int_{\T_a^2}\boldsymbol{\sigma}_{\mathrm{uni}}(x,y)\mathbf{e}_3\,dx\,dy = \mathbf{0}$, and $\|\boldsymbol{\sigma}_{\mathrm{uni}}\|_{L^2(\T_a^2)}^2 \le \widetilde{C}_0 a^2$ independently of $h,a$. Rescaling the top slab $\T_a^2\times(h-a,h)$ to the fixed unit slab $\widehat{Q}:=\T_1^2\times(0,1)$ and setting $\hat{\mathbf{t}}(\hat{x},\hat{y}) := -\boldsymbol{\sigma}_{\mathrm{uni}}(a\hat{x},a\hat{y})\mathbf{e}_3 \in L^2(\T_1^2;\R^3)$ gives $\int_{\T_1^2}\hat{\mathbf{t}}=\mathbf{0}$ and $\|\hat{\mathbf{t}}\|_{L^2(\T_1^2)}\le\sqrt{\widetilde{C}_0}$. Because the only $\T_1^2$-periodic rigid motions on $\widehat{Q}$ are constant translations $\R^3$, Korn's second inequality plus Poincar\'e on $\widehat{Q}$~\cite{Ciarlet2013}, the trace theorem, and Lax--Milgram yield a unique zero-mean $\hat{\mathbf{w}}\in H^1_{\per,\hat{x}\hat{y}}(\widehat{Q};\R^3)$ whose strain $\widehat{\boldsymbol{\sigma}}:=\widehat{\nabla}_s\hat{\mathbf{w}}\in L^2(\widehat{Q};\R^6)$ satisfies $\|\widehat{\boldsymbol{\sigma}}\|_{L^2(\widehat{Q})}\le C_2\|\hat{\mathbf{t}}\|_{L^2(\T_1^2)}$ and $\int_{\widehat{Q}}\widehat{\boldsymbol{\sigma}}:\widehat{\nabla}_s\hat{\mathbf{v}}\,d^3\hat{\mathbf{x}} = \int_{\T_1^2}\hat{\mathbf{t}}\cdot\hat{\mathbf{v}}|_{\hat{z}=1}\,d\hat{x}\,d\hat{y}$ for all $\hat{\mathbf{v}}\in H^1_{\per,\hat{x}\hat{y}}(\widehat{Q};\R^3)$. Extending by zero across $\hat{z}=0$ (valid by the weak zero-traction condition there) and setting $\delta\boldsymbol{\sigma}(x,y,z) := \widehat{\boldsymbol{\sigma}}(x/a,y/a,(z-(h-a))/a)$ on $\T_a^2\times(h-a,h)$ and $\mathbf{0}$ on $\T_a^2\times(0,h-a)$, every $\mathbf{v}\in\mathcal{U}_{\mathrm{rigid}}$ ($\mathbf{v}|_{z=0}=\mathbf{0}$) obeys
\[
    \int_{\Omega_h}(\boldsymbol{\sigma}_{\mathrm{uni}}+\delta\boldsymbol{\sigma}):\nabla_s\mathbf{v}\,d^3x
    = \int_{\T_a^2}(\boldsymbol{\sigma}_{\mathrm{uni}}\mathbf{e}_3)\cdot\mathbf{v}|_{z=h}\,dx\,dy + a^2\int_{\T_1^2}\hat{\mathbf{t}}\cdot\hat{\mathbf{v}}|_{\hat{z}=1}\,d\hat{x}\,d\hat{y} = 0,
\]
so $(\boldsymbol{\sigma}_{\mathrm{uni}}+\delta\boldsymbol{\sigma},\mathbf{E}_{\mathrm{uni}},\mathbf{H}_{\mathrm{uni}})$ is strictly admissible in the rigid-substrate dual principle (using the mixed-boundary orthogonal splitting $L^2(\Omega_h;\R^6) = \nabla_s\mathcal{U}_{\mathrm{rigid}} \oplus \mathcal{S}_{\mathrm{rigid}}$). Because $\delta\boldsymbol{\sigma}$ is supported in the closure $\overline{Q_{\mathrm{top}}}$ of the top slab $Q_{\mathrm{top}} := \T_a^2\times(h-a,h)$ of volume $a^3 = (a/h)|\Omega_h|$ (vanishing identically on $\T_a^2\times(0,h-a)$ while carrying the nonzero balancing traction at $z=h$), both the quadratic term $\int_{Q_{\mathrm{top}}}\delta\boldsymbol{\sigma}^T\mathbf{s}\delta\boldsymbol{\sigma}$ and the cross-term $2\int_{Q_{\mathrm{top}}}\delta\boldsymbol{\sigma}^T(\mathbf{s}\boldsymbol{\sigma}_{\mathrm{uni}} + \mathbf{d}^T\mathbf{E}_{\mathrm{uni}} + \mathbf{q}_m^T\mathbf{H}_{\mathrm{uni}})$ are controlled by the \emph{local} slab norms $\|\delta\boldsymbol{\sigma}\|_{L^2(Q_{\mathrm{top}})} \le C_2\sqrt{\widetilde{C}_0}\,a^{3/2}$ and $\|(\boldsymbol{\sigma}_{\mathrm{uni}},\mathbf{E}_{\mathrm{uni}},\mathbf{H}_{\mathrm{uni}})\|_{L^2(Q_{\mathrm{top}})} \le C_2' a^{3/2}$ (avoiding any global $O(\sqrt{a/h})$ Cauchy--Schwarz loss). Dividing by $|\Omega_h|=a^2 h$ bounds the dual energy excess above $\mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}$ by $C_3\frac{a}{h}$, proving the right inequality of~\eqref{eq:13_escape}. Setting $C := \max(C_1,C_3)$ completes the proof.
\end{proof}

\begin{remark}[Dirichlet Potential Fluctuations at $z=0,h$]\label{rem:equipot}
Under Dirichlet fluctuation traces $\tilde{\phi}|_{z=0,h}=0$ and $\tilde{\psi}|_{z=0,h}=0$---where $\tilde{\phi}|_{z=0,h}=0$ corresponds to physical electrical equipotential electrodes when $\bar{\mathbf{E}}_\parallel=\mathbf{0}$, whereas $\tilde{\psi}|_{z=0,h}=0$ is an idealized imposed magnetic scalar-potential boundary condition---we have $\mathcal{G}_D \subset \mathcal{G}_{\per}$ and hence $\mathcal{F}_{\per}\subset\mathcal{F}_D$, so the primal bottom-cutoff trial remains admissible for the lower bound. For the upper bound, choosing zero-mean representatives of $(\tilde{\phi}_{\mathrm{uni}}(x,y),\tilde{\psi}_{\mathrm{uni}}(x,y))$ and applying the two-end cutoff $\eta_{a,h}(z):=\chi_a(z)\chi_a(h-z)$ ($\eta_{a,h}\equiv 1$ on $(a,h-a)$, $\eta_{a,h}(0)=\eta_{a,h}(h)=0$, $|\eta'_{a,h}|\le a^{-1}$ on $Q_{\mathrm{bot}}\cup Q_{\mathrm{top}}:=\T_a^2\times[(0,a)\cup(h-a,h)]$) produces admissible $\tilde{\phi}_{\mathrm{tr}}:=\eta_{a,h}\tilde{\phi}_{\mathrm{uni}}$ and $\tilde{\psi}_{\mathrm{tr}}:=\eta_{a,h}\tilde{\psi}_{\mathrm{uni}}$ whose boundary-layer gradient energies satisfy $\|\nabla\tilde{\phi}_{\mathrm{tr}}\|_{L^2(Q_{\mathrm{bot}}\cup Q_{\mathrm{top}})}^2 \le C_P a(\|\nabla_\perp\tilde{\phi}_{\mathrm{uni}}\|_{L^2(\T_a^2)}^2 + a^{-2}\|\tilde{\phi}_{\mathrm{uni}}\|_{L^2(\T_a^2)}^2) = O(a^3)$ by 2D lateral Poincar\'e on $\T_a^2$ (and identically for $\tilde{\psi}_{\mathrm{tr}}$); dividing by $|\Omega_h|=a^2 h$ yields the identical two-sided upper error estimate
\[
    \left\|\mathbf{K}_{\eff}^{\text{1-3, rigid, }D}(h/a) - \mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}\right\|_{\op} \;\le\; C_{D}\frac{a}{h} \qquad (\forall\, h > 2a).
\]
Notice that the $h/a\to\infty$ limit of a rigid-substrate 1-3 film is the \emph{in-plane-clamped, vertically free} limit---not the fully free-standing limit: as verified numerically in Section~\ref{sec:numerics}, on a square-lattice extruded cylindrical pillar cell at $f_p=0.499$ (exact $0.4990234375$, verified 3-1 connectivity: cylindrical magnetostrictive pillar in piezoelectric matrix), in-plane clamping \emph{enhances} $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ coupling ($+48.8\%$, from $0.01363$ to $0.02028$) via Poisson-assisted longitudinal strain transfer, whereas it \emph{reduces} PZT-5A/Terfenol-D coupling ($-57.5\%$, from $0.24852$ to $0.10563$). Table~\ref{tab:thm2b} and Figure~\ref{fig:universal}(b) illustrate the exact Theorem~\ref{thm:clamping}(b) shared-strain degradation ceiling across substrate stiffness ratios $\lambda = \eta/(1-\eta)$.
\end{remark}

\begin{remark}[Exact Plane-Stress Strictness Criteria: Homogeneous vs.\ Measurable Tensors]\label{rem:thm2b_strictness}
For $k_p k_m > 0$ and $\eta\in[0,1)$, Theorem~\ref{thm:clamping}(b) gives $k_{\ME}^{\sub}(k_p^{\mathrm{ps}},k_m^{\mathrm{ps}};\eta) < k_{\ME}^{\sub}(k_p,k_m;\eta)$ if and only if $k_p^{\mathrm{ps}} < k_p$ or $k_m^{\mathrm{ps}} < k_m$ (equivalently, the second inequality in~\eqref{eq:thm2b_bound} is strict for all nonzero port pairs $\mathbf{u}\neq\mathbf{0},\mathbf{v}\neq\mathbf{0}$). The conditions for $k_p^{\mathrm{ps}} < k_p$ (and identically for $k_m^{\mathrm{ps}} < k_m$) differ sharply between homogeneous and spatially varying measurable phases:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
    \item \emph{Homogeneous active phases:} $k_p^{\mathrm{ps}} < k_p$ holds if and only if the maximizing generalized eigenspace of $\mathbf{I}_3-(\boldsymbol{\kappa}^\sigma)^{-1}\boldsymbol{\kappa}^\varepsilon$ has \emph{trivial intersection with $\ker\mathbf{e}_J^T$}---equivalently, \emph{every} nonzero maximizing direction $\mathbf{u}$ satisfies $\mathbf{e}_J^T\mathbf{u}\neq\mathbf{0}$. Consequently, neither $e_{15}\neq 0$ nor $e_{33}\neq 0$ alone certifies strict degradation. Taking $\mathbf{C}^{E,H}=\mathbf{I}_6$ and $\boldsymbol{\kappa}^\varepsilon=\boldsymbol{\mu}^\varepsilon=\mathbf{I}_3$ ($\kappa_{33}^\varepsilon=\mu_{33}^\varepsilon=1$), purely planar $\mathbf{e}\boldsymbol{\varepsilon}=\chi_p\mathbf{e}_3(\varepsilon_{11}+\varepsilon_{22})$ ($\mathbf{e}_J=\mathbf{0}$) gives $k_p^{\mathrm{ps}}=k_p=\sqrt{2/3}$; $6mm$-compatible $\mathbf{e}\boldsymbol{\varepsilon}=(\delta\varepsilon_5,\delta\varepsilon_4,\varepsilon_{11}+\varepsilon_{22})$ retains $k_p^{\mathrm{ps}}=k_p=\sqrt{2/3}$ for all $0<\delta\le\sqrt{2}$ (including the degenerate endpoint $\delta=\sqrt{2}$ where $\mathbf{e}\mathbf{s}\mathbf{e}^T=2\mathbf{I}_3$, so the maximizing eigenspace is all of $\R^3$ and contains out-of-plane shear); and $\mathbf{e}\boldsymbol{\varepsilon}=(\varepsilon_{11},0,\varepsilon_{33})^T$ carries out-of-plane $\varepsilon_{33}$ in its maximizing eigenspace $\operatorname{span}\{\mathbf{e}_1,\mathbf{e}_3\}$ yet preserves $k_p^{\mathrm{ps}}=k_p=1/\sqrt{2}$.
    \item \emph{Spatially varying measurable phases:} Pointwise strict contraction $k_p^{\mathrm{ps}}(\mathbf{x}) < k_p(\mathbf{x})$ a.e.\ does \emph{not} suffice to force $\esssup k_p^{\mathrm{ps}} < \esssup k_p$; a \emph{uniform gap} of the condensed Rayleigh quotient near the essential maximum is required. For instance, on a through-thickness graded piezoelectric layer parametrized by $t\in(0,1)$ with $\mathbf{C}^{E,H}=\mathbf{I}_6$, $\boldsymbol{\kappa}^\varepsilon=\boldsymbol{\mu}^\varepsilon=\mathbf{I}_3$, and $\mathbf{e}(t)\boldsymbol{\varepsilon} = \mathbf{e}_3[\sqrt{(1-t^2)/2}(\varepsilon_{11}+\varepsilon_{22}) + t\varepsilon_{33}]$, we have $k_p(t)^2 = 1/2$ and a unique maximizing electric direction $\mathbf{e}_3$ with nonzero eliminated coupling $e_{33}(t)=t>0$ at every $t\in(0,1)$, yielding $k_p^{\mathrm{ps}}(t)^2 = (1-t^2)/2 < 1/2$ strictly everywhere, yet $\esssup_{t\in(0,1)} k_p^{\mathrm{ps}}(t)^2 = 1/2 = k_p^2$ (preserving equality between the two scalar ceiling coefficients $k_{\ME}^{\sub}(k_p^{\mathrm{ps}},k_m^{\mathrm{ps}};\eta) = k_{\ME}^{\sub}(k_p,k_m;\eta)$ when paired with a homogeneous planar magnetic phase, not attainment of the effective coupling ceiling).
\end{enumerate}
\end{remark}

\begin{table}[t]
\centering
\caption{Exact Theorem~\ref{thm:clamping}(b) shared-strain substrate-energy-shunting ceilings $k_{\ME}^{\sub}(k_p,k_m;\eta)$ (upper bounds rounded outward to $5$ decimal places) and retention fractions $k_{\ME}^{\sub}/k_{\ME}^\star$ versus shunting parameter $\eta = \lambda/(1+\lambda)$.}
\label{tab:thm2b}
\small
\begin{tabular}{@{}cccccccc@{}}
\toprule
 & & \multicolumn{2}{c}{$\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$} & \multicolumn{2}{c}{PZT-5A / Terfenol-D} & \multicolumn{2}{c}{PMN-PT / Metglas} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}
$\eta$ & $\lambda$ & $k_{\ME}^{\sub}$ & Ret.\ (\%) & $k_{\ME}^{\sub}$ & Ret.\ (\%) & $k_{\ME}^{\sub}$ & Ret.\ (\%) \\
\midrule
$0.00$ & $0.00$ & $0.03012$ & $100.0$ & $0.30520$ & $100.0$ & $0.52549$ & $100.0$ \\
$0.25$ & $0.33$ & $0.02301$ & $76.4$  & $0.24862$ & $81.5$  & $0.45588$ & $86.8$  \\
$0.50$ & $1.00$ & $0.01564$ & $51.9$  & $0.18157$ & $59.5$  & $0.36147$ & $68.8$  \\
$0.75$ & $3.00$ & $0.00798$ & $26.5$  & $0.10056$ & $32.9$  & $0.22467$ & $42.8$  \\
$0.90$ & $9.00$ & $0.00324$ & $10.7$  & $0.04307$ & $14.1$  & $0.10628$ & $20.2$  \\
\bottomrule
\end{tabular}
\end{table}

\section{Saddle-Free \texorpdfstring{$12\times 12$}{12x12} Hashin--Shtrikman--Willis Matrix Enclosures}\label{sec:thm3}

Because the enthalpy stiffness tensor is indefinite (positive in strain, negative in electromagnetic fields), classical Hashin--Shtrikman variational principles~\cite{HashinShtrikman1962,Willis1977} fail directly in enthalpy variables. Passing to the uniformly SPD $12\times 12$ partial-Legendre internal-energy stiffness $\mathbf{L}(\mathbf{x})$ in Lemma~\ref{lem:master}(a) eliminates the saddle point completely.

\begin{theorem}[Saddle-Free $12\times 12$ HSW Enclosures and Parasitic-Shunting Refinement]\label{thm:hsw}
Assume \textup{(H1)--(H3)} on $Y = \T^3$ (or an adapted periodic cell) with $N$ homogeneous phases $\mathbf{L}_1,\dots,\mathbf{L}_N \in \R^{12\times 12}_{\sym,\succ 0}$ of positive volume fractions $f_1,\dots,f_N > 0$ ($\sum_{r=1}^N f_r = 1$). For any constant SPD reference tensor $\mathbf{L}_0 \in \R^{12\times 12}_{\sym,\succ 0}$, define the Kelvin--Mandel Fourier compatibility basis $\mathbf{U}(\hat{\boldsymbol{\xi}}) := \diag(\mathbf{B}_{\mathrm{el}}(\hat{\boldsymbol{\xi}}),\mathbf{T}(\hat{\boldsymbol{\xi}}),\mathbf{T}(\hat{\boldsymbol{\xi}})) \in \R^{12\times 7}$ (where $\mathbf{B}_{\mathrm{el}}(\hat{\boldsymbol{\xi}})\mathbf{v} = (\hat{\boldsymbol{\xi}}\otimes_s\mathbf{v})_K$ and $\mathbf{T}(\hat{\boldsymbol{\xi}})\in\R^{3\times 2}$ has orthonormal columns orthogonal to $\hat{\boldsymbol{\xi}}$) and the reference Green's symbol
\begin{equation}\label{eq:gamma0}
    \widehat{\mathbf{\Gamma}}_0(\hat{\boldsymbol{\xi}}) := \mathbf{U}(\hat{\boldsymbol{\xi}})\!\left(\mathbf{U}(\hat{\boldsymbol{\xi}})^T\mathbf{L}_0\mathbf{U}(\hat{\boldsymbol{\xi}})\right)^{-1}\!\mathbf{U}(\hat{\boldsymbol{\xi}})^T \;\succeq\; \mathbf{0}.
\end{equation}
Assume the \emph{Willis pairwise two-point spectral factorization} for the chosen reference tensors $\mathbf{L}_0 \in \{\mathbf{L}_0^-, \mathbf{L}_0^+\}$: writing $\widehat{\chi}_r(\boldsymbol{\xi}) := \langle\chi_r(\mathbf{x})e^{-i\boldsymbol{\xi}\cdot\mathbf{x}}\rangle_Y = |Y|^{-1}\int_Y \chi_r(\mathbf{x})e^{-i\boldsymbol{\xi}\cdot\mathbf{x}}\,d^3x$ for the volume-averaged Fourier coefficient over the reciprocal lattice $\Lambda^*$ of $Y$ ($\Lambda^* = (2\pi\mathbb{Z})^3$ when $Y=\T^3$), there exists a probability measure $d\mu(\hat{\boldsymbol{\xi}})$ on $\Sbb^2$ (e.g., uniform $dS/(4\pi)$ for isotropic 0-3 ensemble statistics in the homogenization limit; equatorial average $\hat{\boldsymbol{\xi}}\perp\mathbf{e}_3$ for transversely isotropic 1-3 fibers; delta measure $\frac{1}{2}(\delta_{\mathbf{n}}+\delta_{-\mathbf{n}})$ for 2-2 laminates with reciprocal-lattice-compatible normal $\mathbf{n}$) such that the microstructural Willis tensor $\mathbf{P}_0 := \int_{\Sbb^2}\widehat{\mathbf{\Gamma}}_0(\hat{\boldsymbol{\xi}})\,d\mu(\hat{\boldsymbol{\xi}}) \succeq \mathbf{0}$ satisfies
\begin{equation}\label{eq:willis_factor}
    \sum_{\boldsymbol{\xi}\in\Lambda^*\setminus\{\mathbf{0}\}} \overline{\widehat{\chi}_r(\boldsymbol{\xi})}\,\widehat{\chi}_s(\boldsymbol{\xi})\,\widehat{\mathbf{\Gamma}}_0(\hat{\boldsymbol{\xi}}) \;=\; (f_r\delta_{rs} - f_r f_s)\,\mathbf{P}_0 \qquad (\forall\, r,s \in \{1,\dots,N\}).
\end{equation}
(For any two-phase composite $N=2$, $\tilde{\chi}_1=-\tilde{\chi}_2$, so~\eqref{eq:willis_factor} holds automatically for $d\mu$ equal to the atomic normalized angular power spectrum of $|\widehat{\chi}_1(\boldsymbol{\xi})|^2$ on a finite periodic cell, while uniform spherical or equatorial averaging represents idealized ensemble statistics; for $N\ge 3$ phases, sharing a common angular measure $d\mu$ is a substantive two-point correlation restriction.) For any strictly ordered comparison tensor $\mathbf{L}_0^- \prec \mathbf{L}_r$ ($\forall r$) or $\mathbf{L}_0^+ \succ \mathbf{L}_r$ ($\forall r$), define
\begin{equation}\label{eq:L_HS}
    \mathbf{L}_{\HS}(\mathbf{L}_0) := \mathbf{L}_0 + \left[\left(\sum_{r=1}^N f_r\big((\mathbf{L}_r - \mathbf{L}_0)^{-1} + \mathbf{P}_0\big)^{-1}\right)^{-1} - \mathbf{P}_0\right]^{-1}.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
    \item \emph{Two-Sided Saddle-Free Matrix Enclosures:} For every strictly ordered $\mathbf{L}_0^- \prec \mathbf{L}_r$ and $\mathbf{L}_0^+ \succ \mathbf{L}_r$ ($\forall r$) obeying~\eqref{eq:willis_factor}, all inverses in~\eqref{eq:L_HS} exist and
    \begin{equation}\label{eq:HS_order}
        \langle\mathbf{L}^{-1}\rangle^{-1} \;\preceq\; \mathbf{L}_{\HS}(\mathbf{L}_0^-) \;\preceq\; \mathbf{L}_{\eff} \;\preceq\; \mathbf{L}_{\HS}(\mathbf{L}_0^+) \;\preceq\; \langle\mathbf{L}\rangle,
    \end{equation}
    and equivalently $\mathbf{L}_{\HS}(\mathbf{L}_0^+)^{-1} \preceq \mathbf{M}_{\eff} \preceq \mathbf{L}_{\HS}(\mathbf{L}_0^-)^{-1}$.
    \item \emph{Rank-1 Exactness:} For a 2-2 laminate with reciprocal-lattice-compatible normal $\mathbf{n}$, $\mathbf{L}_{\HS}(\mathbf{L}_0^-) = \mathbf{L}_{\HS}(\mathbf{L}_0^+) = \mathbf{L}_{\eff}^{\text{2-2}}(\mathbf{n})$ identically for every admissible $\mathbf{L}_0^\pm$.
    \item \emph{Parasitic-Shunting Refinement (Single-Port vs.\ Operator-Norm):}
    \begin{enumerate}[label=\textup{(\roman*)},nosep]
        \item \emph{Single-port refinement:} For a fixed nonzero port pair $(\mathbf{u},\mathbf{v})\in(\R^3\setminus\{\mathbf{0}\})^2$, if the minimizing excitations $(\mathbf{E}_-,\mathbf{H}_-)$ of Steps~1 and~2 in the proof of Theorem~\ref{thm:universal} for the normalized pair $(\hat{\mathbf{u}},\hat{\mathbf{v}})$ satisfy nonnegative electromagnetic leakage bounds $\int_{\Omega_m\cup\Omega_0}\mathbf{E}_-\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}_- \ge \delta_e\int_{\Omega_p}\mathbf{E}_-\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}_-$ and $\int_{\Omega_p\cup\Omega_0}\mathbf{H}_-\cdot\boldsymbol{\mu}^\sigma\mathbf{H}_- \ge \delta_m\int_{\Omega_m}\mathbf{H}_-\cdot\boldsymbol{\mu}^\sigma\mathbf{H}_-$ with $\delta_e,\delta_m\ge 0$ (e.g., along a fixed tangential axis $\mathbf{e}_3$ in a parallel laminate with $f_p,f_m>0$ and uniform fields, $\delta_e = f_m\kappa_{m,33}/(f_p\kappa_{p,33}^\sigma)$ and $\delta_m = f_p\mu_{p,33}/(f_m\mu_{m,33}^\sigma)$), then replacing $k_p^2\mapsto\tilde{k}_p^2 := k_p^2/(1+\delta_e)$ and $k_m^2\mapsto\tilde{k}_m^2 := k_m^2/(1+\delta_m)$ yields the refined directional coupling bound
        \[
            \frac{\left|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}\mathbf{v}\right|}{\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}\mathbf{v}\right)}} \;\le\; k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m) \;\le\; k_{\ME}^\star(k_p,k_m)
        \]
        (strictly tighter whenever $k_p k_m > 0$ and $\delta_e+\delta_m > 0$).
        \item \emph{Operator-norm refinement:} If these leakage bounds hold with constants $(\delta_e,\delta_m)$ for a maximizing port pair $(\mathbf{u}_\star,\mathbf{v}_\star)$ attaining $k_{\ME}^{\eff}$ (in particular, if they hold uniformly over all nonzero port pairs $(\mathbf{u},\mathbf{v})$), then $k_{\ME}^{\eff} \le k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m) \le k_{\ME}^\star(k_p,k_m)$. (Single-port leakage bounds alone do not bound other port directions: e.g., on an anisotropic equal-volume $x$-laminate with $\mathbf{C}_p=\mathbf{C}_m=\mathbf{I}_6$, $\mathbf{e}_p\boldsymbol{\varepsilon}=(0,\varepsilon_{22},\varepsilon_{33})$, $\mathbf{q}_m\boldsymbol{\varepsilon}=(0,\varepsilon_{22},\varepsilon_{33})$, $\boldsymbol{\kappa}_p^\varepsilon=\boldsymbol{\mu}_m^\varepsilon=\mathbf{I}_3$, and $\boldsymbol{\kappa}_m^\varepsilon=\boldsymbol{\mu}_p^\varepsilon=\diag(1,18,0.02)$, port pair $(\mathbf{e}_2,\mathbf{e}_2)$ satisfies $\delta_e=\delta_m=9$ with exact $k_{22}=k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m)=1/39\approx 0.02564$, whereas $k_{33}=25/76\approx 0.32895 > 1/39$ obeys the unrefined ceiling $k_{\ME}^\star(k_p,k_m)=1/3$.)
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Fourier reference Green's operator).} For $\tilde{\mathbf{X}} \in \mathcal{E}_0 := \mathcal{E}_{\per}\times\mathcal{F}_{\per}\times\mathcal{F}_{\per}$ and wavevector $\boldsymbol{\xi}\in\Lambda^*\setminus\{\mathbf{0}\}$ ($\hat{\boldsymbol{\xi}}=\boldsymbol{\xi}/|\boldsymbol{\xi}|$), strain compatibility and flux solenoidality hold iff $\hat{\mathbf{X}}(\boldsymbol{\xi}) \in \operatorname{range}\mathbf{U}(\hat{\boldsymbol{\xi}})$. Since $\mathbf{U}(\hat{\boldsymbol{\xi}})$ has full column rank $7$ and $\mathbf{L}_0\succ 0$, minimizing $\frac{1}{2}\hat{\mathbf{X}}^*\mathbf{L}_0\hat{\mathbf{X}} - \operatorname{Re}(\hat{\boldsymbol{\tau}}^*\hat{\mathbf{X}})$ over $\operatorname{range}\mathbf{U}(\hat{\boldsymbol{\xi}})$ yields the unique minimizer $\hat{\mathbf{X}} = \widehat{\mathbf{\Gamma}}_0(\hat{\boldsymbol{\xi}})\hat{\boldsymbol{\tau}}$ with minimum value $-\frac{1}{2}\hat{\boldsymbol{\tau}}^*\widehat{\mathbf{\Gamma}}_0(\hat{\boldsymbol{\xi}})\hat{\boldsymbol{\tau}}$. Note also that $\mathbf{0} \preceq \mathbf{L}_0^{1/2}\widehat{\mathbf{\Gamma}}_0(\hat{\boldsymbol{\xi}})\mathbf{L}_0^{1/2} \preceq \mathbf{I}_{12}$ is an orthogonal projection, so averaging over $d\mu$ yields $\mathbf{0} \preceq \mathbf{P}_0 \preceq \mathbf{L}_0^{-1}$.

\emph{Step 2 (Lower bound and rigorous matrix positivity).} Fix $\mathbf{L}_0^- \prec \mathbf{L}_r$ ($\forall r$), so $\delta\mathbf{L}_r := \mathbf{L}_r - \mathbf{L}_0^- \succ 0$. By Fenchel--Legendre convex duality~\cite{EkelandTemam1999}, for every $\mathbf{X}(\mathbf{x})$ and trial polarization $\boldsymbol{\tau}\in L^2(Y;\R^{12})$,
\[
    \frac{1}{2}\mathbf{X}^T\mathbf{L}\mathbf{X} \;\ge\; \frac{1}{2}\mathbf{X}^T\mathbf{L}_0^-\mathbf{X} + \boldsymbol{\tau}^T\mathbf{X} - \frac{1}{2}\boldsymbol{\tau}^T(\delta\mathbf{L})^{-1}\boldsymbol{\tau}.
\]
Averaging over $Y$, writing $\mathbf{X}=\bar{\mathbf{X}}+\tilde{\mathbf{X}}$ ($\tilde{\mathbf{X}}\in\mathcal{E}_0$), minimizing over $\tilde{\mathbf{X}}\in\mathcal{E}_0$ via Step 1, restricting to piecewise-constant $\boldsymbol{\tau}(\mathbf{x})=\sum_{r=1}^N\boldsymbol{\tau}_r\chi_r(\mathbf{x})$, and applying~\eqref{eq:willis_factor}~\cite{Willis1977,Milton2002} yields
\begin{equation}\label{eq:hs_pol_func}
    \frac{1}{2}\bar{\mathbf{X}}^T\mathbf{L}_{\eff}\bar{\mathbf{X}} \;\ge\; \frac{1}{2}\bar{\mathbf{X}}^T\mathbf{L}_0^-\bar{\mathbf{X}} + \bar{\boldsymbol{\tau}}^T\bar{\mathbf{X}} - \frac{1}{2}\sum_{r=1}^N f_r\,\boldsymbol{\tau}_r^T(\delta\mathbf{L}_r)^{-1}\boldsymbol{\tau}_r - \frac{1}{2}\sum_{r=1}^N f_r\,(\boldsymbol{\tau}_r-\bar{\boldsymbol{\tau}})^T\mathbf{P}_0(\boldsymbol{\tau}_r-\bar{\boldsymbol{\tau}}).
\end{equation}
Because $f_r>0$, $(\delta\mathbf{L}_r)^{-1}\succ 0$, and $\mathbf{P}_0\succeq 0$, the right-hand side is strictly concave in $(\boldsymbol{\tau}_1,\dots,\boldsymbol{\tau}_N)$. Setting the gradient to zero gives $\boldsymbol{\tau}_r = \mathbf{A}_r(\bar{\mathbf{X}}+\mathbf{P}_0\bar{\boldsymbol{\tau}})$ with $\mathbf{A}_r := ((\delta\mathbf{L}_r)^{-1}+\mathbf{P}_0)^{-1} \succ 0$, and averaging gives $(\mathbf{I}-\mathbf{S}\mathbf{P}_0)\bar{\boldsymbol{\tau}} = \mathbf{S}\bar{\mathbf{X}}$ where $\mathbf{S} := \sum_{r=1}^N f_r\mathbf{A}_r \succ 0$. For each $r$, the symmetrized positive-semidefinite identity
\[
    \mathbf{P}_0^{1/2}\mathbf{A}_r\mathbf{P}_0^{1/2} = \mathbf{I} - \big(\mathbf{I} + \mathbf{P}_0^{1/2}\delta\mathbf{L}_r\mathbf{P}_0^{1/2}\big)^{-1} \;\prec\; \mathbf{I}
\]
(holding on all of $\R^{12}$, even when $\mathbf{P}_0$ is singular) averages to $\mathbf{P}_0^{1/2}\mathbf{S}\mathbf{P}_0^{1/2} \prec \mathbf{I}$, proving $\mathbf{S}^{-1} - \mathbf{P}_0 = \mathbf{S}^{-1/2}(\mathbf{I}-\mathbf{S}^{1/2}\mathbf{P}_0\mathbf{S}^{1/2})\mathbf{S}^{-1/2} \succ 0$. Solving for $\bar{\boldsymbol{\tau}} = (\mathbf{S}^{-1}-\mathbf{P}_0)^{-1}\bar{\mathbf{X}}$ and substituting into~\eqref{eq:hs_pol_func} gives $\mathbf{L}_{\eff} \succeq \mathbf{L}_{\HS}(\mathbf{L}_0^-)$.

\emph{Step 3 (Upper bound, Wiener monotonicity, rank-1 exactness, and shunting).} For $\mathbf{L}_0^+ \succ \mathbf{L}_r$, set $D_r := \mathbf{L}_0^+ - \mathbf{L}_r \succ 0$. Reversing Fenchel duality yields the upper-bound polarization functional with $+\frac{1}{2}\sum_r f_r\boldsymbol{\tau}_r^T D_r^{-1}\boldsymbol{\tau}_r - \frac{1}{2}\sum_r f_r(\boldsymbol{\tau}_r-\bar{\boldsymbol{\tau}})^T\mathbf{P}_0(\boldsymbol{\tau}_r-\bar{\boldsymbol{\tau}})$. Since $\mathbf{P}_0 \preceq (\mathbf{L}_0^+)^{-1}$ and $0 \prec D_r \prec \mathbf{L}_0^+$, we have $D_r^{-1} - \mathbf{P}_0 \succeq D_r^{-1} - (\mathbf{L}_0^+)^{-1} \succ 0$, proving strict convexity in $(\boldsymbol{\tau}_1,\dots,\boldsymbol{\tau}_N)$ and invertibility of every matrix in~\eqref{eq:L_HS}, yielding $\mathbf{L}_{\eff}\preceq\mathbf{L}_{\HS}(\mathbf{L}_0^+)$. Next, because the polarization variance term $-\frac{1}{2}\sum_r f_r(\boldsymbol{\tau}_r-\bar{\boldsymbol{\tau}})^T\mathbf{P}_0(\boldsymbol{\tau}_r-\bar{\boldsymbol{\tau}})$ in~\eqref{eq:hs_pol_func} is monotone decreasing in $\mathbf{P}_0$, comparing $\mathbf{0}\preceq\mathbf{P}_0\preceq\mathbf{L}_0^{-1}$ against the endpoints $\mathbf{P}_0=\mathbf{L}_0^{-1}$ (Reuss $\langle\mathbf{L}^{-1}\rangle^{-1}$) and $\mathbf{P}_0=\mathbf{0}$ (Voigt $\langle\mathbf{L}\rangle$) establishes~\eqref{eq:HS_order}. For a rank-1 laminate with reciprocal-lattice-compatible normal $\mathbf{n}$, exact microfields are piecewise constant, so piecewise-constant polarizations achieve the exact saddle-free extremum independently of $\mathbf{L}_0^\pm$. Finally, for item~(3)(i), fix a nonzero port pair $(\mathbf{u},\mathbf{v})$; if $\mathbf{u}^T\boldsymbol{\alpha}_{\eff}\mathbf{v}=0$ or $k_p k_m = 0$ then the directional inequality is trivial ($0 \le k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m)$); otherwise $k_p,k_m>0$, and under the stated leakage bounds $\langle\mathbf{E}_-\cdot\boldsymbol{\kappa}^\sigma\mathbf{E}_-\rangle_D \ge (1+\delta_e)\|\mathbf{a}_-\|_{L^2_a(D)}^2/k_p^2 = \|\mathbf{a}_-\|_{L^2_a(D)}^2/\tilde{k}_p^2$ (and identically for $\mathbf{H}_-$) for the normalized pair $(\hat{\mathbf{u}},\hat{\mathbf{v}})$, giving $|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}\mathbf{v}|/\sqrt{(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}\mathbf{u})(\mathbf{v}^T\boldsymbol{\mu}_{\eff}\mathbf{v})} \le k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m)$ by Theorem~\ref{thm:universal} Step~4. Applying item~(3)(i) to a maximizing port pair $(\mathbf{u}_\star,\mathbf{v}_\star)$ attaining $k_{\ME}^{\eff}$ proves item~(3)(ii).
\end{proof}

\begin{remark}[HSW Matrix Bounds vs.\ Scalar Coupling Ratios]\label{rem:hsw_nonord}
Because two anisotropic 12-dimensional phase tensors $\mathbf{L}_1,\mathbf{L}_2$ are rarely Loewner-ordered, Theorem~\ref{thm:hsw} constructs explicit spectral-envelope comparison tensors $\mathbf{L}_0^- \prec \mathbf{L}_1,\mathbf{L}_2$ and $\mathbf{L}_0^+ \succ \mathbf{L}_1,\mathbf{L}_2$: setting the balanced diagonal metric $\mathbf{D}_s := \diag(\frac{1}{2}(\mathbf{L}_1+\mathbf{L}_2))^{1/2}$ and $\widetilde{\mathbf{L}}_r := \mathbf{D}_s^{-1}\mathbf{L}_r\mathbf{D}_s^{-1}$, the spectral decomposition of $\widetilde{\mathbf{L}}_1-\widetilde{\mathbf{L}}_2$ defines $\widetilde{\mathbf{L}}_0^{\pm} := \frac{1}{2}(\widetilde{\mathbf{L}}_1+\widetilde{\mathbf{L}}_2) \pm \frac{1}{2}|\widetilde{\mathbf{L}}_1-\widetilde{\mathbf{L}}_2| \pm \epsilon_\pm\mathbf{I}_{12}$ (replacing $\widetilde{\mathbf{L}}_0^-$ by $0.95\min(\lambda_{\min}(\widetilde{\mathbf{L}}_1),\lambda_{\min}(\widetilde{\mathbf{L}}_2))\mathbf{I}_{12}$ whenever $\lambda_{\min}(\frac{1}{2}(\widetilde{\mathbf{L}}_1+\widetilde{\mathbf{L}}_2)-\frac{1}{2}|\widetilde{\mathbf{L}}_1-\widetilde{\mathbf{L}}_2|)\le 10^{-3}$, with $\epsilon_- = 10^{-3}\lambda_{\min}$ and $\epsilon_+ = 10^{-3}$) and $\mathbf{L}_0^\pm := \mathbf{D}_s\widetilde{\mathbf{L}}_0^\pm\mathbf{D}_s$. Across all $136$ computed cases spanning idealized uniform-spherical (0-3), uniform-equatorial (1-3), and rank-1 (2-2) angular measures for $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ and PZT-5A/Terfenol-D (evaluated via $64\times 128$ Gauss--Legendre spherical quadrature, agreeing with $32\times 64$ across all $34$ spherical cases to $\le 2.61\times 10^{-16}$ in free $k_{33}$, $\le 2.42\times 10^{-15}$ across the monitored free longitudinal $k_{33}$ and clamped spectral $k_{\ME}$ observables, and $\le 2.99\times 10^{-14}$ in balanced matrix Frobenius norm---platform-dependent float64 machine-precision observations), the mutual matrix ordering $\langle\mathbf{L}^{-1}\rangle^{-1}\preceq\mathbf{L}_{\HS}(\mathbf{L}_0^-)\preceq\mathbf{L}_{\HS}(\mathbf{L}_0^+)\preceq\langle\mathbf{L}\rangle$ holds within outward tolerance $-1.81\times 10^{-14}$ (worst balanced eigenvalue $-1.805\times 10^{-14}$), and rank-1 laminate endpoints match to $\le 2.55\times 10^{-14}$ in balanced Frobenius norm and $\le 1.20\times 10^{-14}$ across the monitored free $k_{33}$ and clamped spectral $k_{\ME}$ observables (maximum difference $1.1935\times 10^{-14}$). Note three essential qualifications: (i)~two-phase indicator spectra on a finite periodic cell define an atomic geometry-specific angular measure rather than a uniform spherical/equatorial measure, so these 0-3 and 1-3 cases establish mutual HSW endpoint ordering for idealized Willis statistics rather than enclosing specific finite-cell 3D tensors; (ii)~Loewner ordering of $\mathbf{L}_{\HS}(\mathbf{L}_0^\pm)$ bounds quadratic energy forms and diagonal susceptibilities directly, but does not imply monotonicity of the scalar off-diagonal ratio $k_{\ME}^{\eff}$, so Figure~\ref{fig:hsw_shapes}(a) explicitly labels the 0-3 and 1-3 curves as endpoint values evaluated at $\mathbf{L}_{\HS}(\mathbf{L}_0^\pm)$; and (iii)~across all $34$ isotropic 0-3 HSW cases, the matrix-enclosure interval for $\alpha_{33}$ spans zero (median half-width $\approx 81.5\times$ the midpoint), so for the comparison tensors $\mathbf{L}_0^\pm$ evaluated here the isotropic 0-3 HSW bounds alone do not fix the sign of $\alpha_{33}$.
\end{remark}

\section{Finite-Body Demagnetization--Depolarization Shape Ceiling}\label{sec:thm4}

Bulk periodic homogenization assumes an infinite medium and omits exterior stray fields. Real sensors and thin-film elements are finite 3D bodies $\Omega\subset\R^3$ in vacuum $(\varepsilon_0,\mu_0)$, where internal fields are attenuated by depolarization and demagnetization. Throughout this section we use ordinary unnormalized integrals on $\Omega$ and $\R^3$.

\begin{theorem}[Finite-Body Variational Identity and Demagnetization--Depolarization Polarizability Ceiling]\label{thm:finite}
Let $\Omega = \Omega_p \sqcup \Omega_m \sqcup \Omega_0 \subset \R^3$ be a bounded nonempty open Lipschitz multiferroic body embedded in vacuum $\Omega_{\ext} = \R^3\setminus\overline{\Omega}$ ($\varepsilon_0,\mu_0 > 0$), traction-free on $\partial\Omega$, satisfying \textup{(H1)--(H2)} and positive clamped susceptibility:
\begin{equation}\label{eq:pos_susc}
    \boldsymbol{\kappa}^\varepsilon(\mathbf{x}) \succeq \varepsilon_0\mathbf{I}_3, \quad \boldsymbol{\mu}^\varepsilon(\mathbf{x}) \succeq \mu_0\mathbf{I}_3\quad\text{a.e.\ in }\Omega, \qquad
    \boldsymbol{\kappa}^\varepsilon \succeq (\varepsilon_0+\delta_\kappa)\mathbf{I}_3\text{ on }\Omega_p,\quad
    \boldsymbol{\mu}^\varepsilon \succeq (\mu_0+\delta_\mu)\mathbf{I}_3\text{ on }\Omega_m
\end{equation}
for constants $\delta_\kappa,\delta_\mu > 0$. Define the Beppo--Levi Hilbert space $D^{1,2}(\R^3) := \{\varphi\in L^6(\R^3) : \nabla\varphi\in L^2(\R^3;\R^3)\}$~\cite{LiebLoss2001} and vacuum-adjusted intrinsic coupling factors $\tilde{k}_p,\tilde{k}_m \in [0,1)$:
\begin{align}
    \tilde{k}_p^2 &:= \esssup_{\mathbf{x}\in\Omega_p}\lambda_{\max}\!\left(\mathbf{I}_3 - (\boldsymbol{\kappa}^\sigma-\varepsilon_0\mathbf{I}_3)^{-1}(\boldsymbol{\kappa}^\varepsilon-\varepsilon_0\mathbf{I}_3)\right), \notag\\
    \tilde{k}_m^2 &:= \esssup_{\mathbf{x}\in\Omega_m}\lambda_{\max}\!\left(\mathbf{I}_3 - (\boldsymbol{\mu}^\sigma-\mu_0\mathbf{I}_3)^{-1}(\boldsymbol{\mu}^\varepsilon-\mu_0\mathbf{I}_3)\right), \label{eq:ktilde}
\end{align}
with $\tilde{k}_p=0$ if $|\Omega_p|=0$ and $\tilde{k}_m=0$ if $|\Omega_m|=0$. Under uniform applied external fields $(\mathbf{E}_0,\mathbf{H}_0)\in\R^3\times\R^3$ at infinity (potentials $\phi = -\mathbf{E}_0\cdot\mathbf{x}+\tilde{\phi}$, $\psi = -\mathbf{H}_0\cdot\mathbf{x}+\tilde{\psi}$ with $\tilde{\phi},\tilde{\psi}\in D^{1,2}(\R^3)$), define the $6\times 6$ extrinsic dipole-polarizability tensor $\mathbf{\Lambda}_{\ext} = \begin{pmatrix}\mathbf{\Lambda}_{ee} & \mathbf{\Lambda}_{em}\\ \mathbf{\Lambda}_{em}^T & \mathbf{\Lambda}_{mm}\end{pmatrix}$ by $(\mathbf{p},\mathbf{m}) = \mathbf{\Lambda}_{\ext}(\mathbf{E}_0,\mathbf{H}_0)$, where $\mathbf{p}=\int_\Omega(\mathbf{D}-\varepsilon_0\mathbf{E})\,d^3x$ and $\mathbf{m}=\int_\Omega(\mathbf{B}-\mu_0\mathbf{H})\,d^3x$ (equal to $\mu_0$ times the conventional SI magnetic dipole moment). Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
    \item \emph{Exact Finite-Body Variational Identity:} $\mathbf{\Lambda}_{\ext}$ is symmetric positive semidefinite and obeys
    \begin{multline}\label{eq:finite_var}
        \begin{pmatrix}\mathbf{E}_0\\\mathbf{H}_0\end{pmatrix}^T \mathbf{\Lambda}_{\ext}\begin{pmatrix}\mathbf{E}_0\\\mathbf{H}_0\end{pmatrix}
        = \min_{\tilde{\phi},\tilde{\psi}\in D^{1,2}(\R^3)} \Bigg[
            \int_\Omega\Big(\mathbf{E}\cdot(\boldsymbol{\kappa}^\sigma-\varepsilon_0\mathbf{I})\mathbf{E} + \mathbf{H}\cdot(\boldsymbol{\mu}^\sigma-\mu_0\mathbf{I})\mathbf{H}\Big)d^3x \\
            - \left\|\mathbf{P}_{\free}(\mathbf{a}+\mathbf{b})\right\|_{L^2(\Omega)}^2
            + \int_{\R^3}\big(\varepsilon_0|\nabla\tilde{\phi}|^2 + \mu_0|\nabla\tilde{\psi}|^2\big)d^3x
        \Bigg],
    \end{multline}
    where $\mathbf{E}=\mathbf{E}_0-\nabla\tilde{\phi}$, $\mathbf{H}=\mathbf{H}_0-\nabla\tilde{\psi}$, and $\mathbf{P}_{\free}$ is the traction-free stress projection in $L^2(\Omega;\R^6)$ onto $\mathbf{s}^{1/2}\mathcal{S}_{\free}(\Omega)$.
    \item \emph{Universal Extrinsic Polarizability Ceiling and Ellipsoidal Shape Law:} For all $\mathbf{u},\mathbf{v}\in\R^3$,
    \begin{align}\label{eq:finite_bound}
        \left|\mathbf{u}^T\mathbf{\Lambda}_{em}\mathbf{v}\right|
        &\;\le\; k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m)\,\sqrt{\left(\mathbf{u}^T\mathbf{\Lambda}_{ee}\mathbf{u}\right)\left(\mathbf{v}^T\mathbf{\Lambda}_{mm}\mathbf{v}\right)} \notag\\
        &\;\le\; k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m)\,\sqrt{\left(\mathbf{u}^T\mathbf{\Lambda}_{ee}^{\max}(\Omega)\mathbf{u}\right)\left(\mathbf{v}^T\mathbf{\Lambda}_{mm}^{\max}(\Omega)\mathbf{v}\right)},
    \end{align}
    where $\mathbf{\Lambda}_{ee}^{\max}(\Omega)$ and $\mathbf{\Lambda}_{mm}^{\max}(\Omega)$ are the uncoupled electric/magnetic polarizability tensors of a uniform body $\Omega$ with scalar upper bounds $\kappa_+^\sigma\mathbf{I}_3 \succeq \boldsymbol{\kappa}^\sigma(\mathbf{x})$ and $\mu_+^\sigma\mathbf{I}_3 \succeq \boldsymbol{\mu}^\sigma(\mathbf{x})$. In particular, if $\Omega$ is a triaxial ellipsoid with principal depolarization/demagnetization factors $N_e, N_m \in (0,1)$ along unit principal axes $\mathbf{u},\mathbf{v}$~\cite{Osborn1945}, then
    \begin{equation}\label{eq:ellipsoid_bound}
        \frac{\left|\mathbf{u}^T\mathbf{\Lambda}_{em}\mathbf{v}\right|}{|\Omega|} \;\le\; k_{\ME}^\star(\tilde{k}_p,\tilde{k}_m)\,\sqrt{\frac{\kappa_+^\sigma-\varepsilon_0}{1+N_e(\kappa_+^\sigma/\varepsilon_0 - 1)}\cdot\frac{\mu_+^\sigma-\mu_0}{1+N_m(\mu_+^\sigma/\mu_0 - 1)}}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Coercivity and exact identity on $D^{1,2}(\R^3)$).} By the 3D Sobolev inequality $\|\varphi\|_{L^6(\R^3)} \le C_S\|\nabla\varphi\|_{L^2(\R^3)}$~\cite{LiebLoss2001}, $D^{1,2}(\R^3)$ is a Hilbert space in which $C_c^\infty(\R^3)$ is dense. On a (possibly disconnected) bounded Lipschitz domain $\Omega$, quotienting out componentwise rigid-body motions makes $\mathcal{E}_{\free}(\Omega)$ closed by Korn's inequality~\cite{Ciarlet2013}. Let $\mathcal{F}(\boldsymbol{\sigma},\tilde{\phi},\tilde{\psi};\mathbf{E}_0,\mathbf{H}_0)$ denote the bracketed functional in~\eqref{eq:finite_var} before eliminating $\boldsymbol{\sigma}\in\mathcal{S}_{\free}(\Omega)$. Evaluating its homogeneous quadratic part in the increments $(\boldsymbol{\sigma},\tilde{\phi},\tilde{\psi})$ (setting $\mathbf{E}_0=\mathbf{H}_0=\mathbf{0}$, so $\mathbf{E}=-\nabla\tilde{\phi}$, $\mathbf{H}=-\nabla\tilde{\psi}$) and completing the square in $\boldsymbol{\sigma}$ bounds it below by $\int_{\R^3}(\varepsilon_0|\nabla\tilde{\phi}|^2+\mu_0|\nabla\tilde{\psi}|^2) + \int_\Omega(\boldsymbol{\sigma}+\mathbf{s}^{-1}(\mathbf{d}^T\mathbf{E}+\mathbf{q}_m^T\mathbf{H}))^T\mathbf{s}(\cdots)$ plus the nonnegative excess clamped energy $\int_\Omega(\mathbf{E}\cdot(\boldsymbol{\kappa}^\varepsilon-\varepsilon_0\mathbf{I})\mathbf{E} + \mathbf{H}\cdot(\boldsymbol{\mu}^\varepsilon-\mu_0\mathbf{I})\mathbf{H}) \ge 0$ (by~\eqref{eq:pos_susc}), proving strict coercivity of the quadratic form and hence a unique minimizer $(\boldsymbol{\sigma}_*,\tilde{\phi}_*,\tilde{\psi}_*) \in \mathcal{S}_{\free}(\Omega)\times D^{1,2}(\R^3)^2$ for every $(\mathbf{E}_0,\mathbf{H}_0)$. For every test $\delta\tilde{\phi}\in C_c^\infty(\R^3)$, the first variation gives
\[
    0 = -\int_\Omega\nabla\delta\tilde{\phi}\cdot(\mathbf{D}_*-\varepsilon_0\mathbf{E}_*)\,d^3x + \int_{\R^3}\varepsilon_0\nabla\tilde{\phi}_*\cdot\nabla\delta\tilde{\phi}\,d^3x = -\int_{\R^3}\nabla\delta\tilde{\phi}\cdot\mathbf{D}_*\,d^3x,
\]
where $\mathbf{D}_* := \varepsilon_0(\mathbf{E}_0-\nabla\tilde{\phi}_*)$ on $\Omega_{\ext}$ (using $\int_{\R^3}\mathbf{E}_0\cdot\nabla\delta\tilde{\phi}=0$ for compactly supported $\delta\tilde{\phi}$), recovering $\divop\mathbf{D}_*=0$ in $\mathcal{D}'(\R^3)$ (including normal continuity across $\partial\Omega$); identically $\divop\mathbf{B}_*=0$, and variation in $\boldsymbol{\sigma}$ enforces compatible strain $\boldsymbol{\varepsilon}_*\in\mathcal{E}_{\free}(\Omega)$. Extending the finite-energy Euler identity $\int_\Omega\nabla\delta\tilde{\phi}\cdot(\mathbf{D}_*-\varepsilon_0\mathbf{E}_*) = \int_{\R^3}\varepsilon_0\nabla\tilde{\phi}_*\cdot\nabla\delta\tilde{\phi}$ by density of $C_c^\infty(\R^3)$ in $D^{1,2}(\R^3)$ to $\delta\tilde{\phi}=\tilde{\phi}_*$ (and identically for $\tilde{\psi}_*$, together with $\int_\Omega\boldsymbol{\sigma}_*:\boldsymbol{\varepsilon}_*=0$) collapses $\mathcal{F}(\boldsymbol{\sigma}_*,\tilde{\phi}_*,\tilde{\psi}_*)$ to $\mathbf{E}_0\cdot\mathbf{p} + \mathbf{H}_0\cdot\mathbf{m}$; moreover, differentiating the minimized strictly convex quadratic functional with respect to two independent applied loads $(\mathbf{E}_0^{(1)},\mathbf{H}_0^{(1)})$ and $(\mathbf{E}_0^{(2)},\mathbf{H}_0^{(2)})$ proves mixed-load reciprocity $\mathbf{\Lambda}_{\ext}^T = \mathbf{\Lambda}_{\ext}$. Eliminating $\boldsymbol{\sigma}$ as in Lemma~\ref{lem:master}(b) yields~\eqref{eq:finite_var}.

\emph{Step 2 (Proof of~\eqref{eq:finite_bound}--\eqref{eq:ellipsoid_bound}).} Because $\mathbf{\Lambda}_{\ext}\succeq\mathbf{0}$, if $\mathbf{u}^T\mathbf{\Lambda}_{ee}\mathbf{u}=0$ or $\mathbf{v}^T\mathbf{\Lambda}_{mm}\mathbf{v}=0$, positive semidefiniteness of the $2\times 2$ principal block forces $\mathbf{u}^T\mathbf{\Lambda}_{em}\mathbf{v}=0$, making~\eqref{eq:finite_bound} trivial. Otherwise both quadratic forms are strictly positive, and~\eqref{eq:finite_bound} is again trivial if $\mathbf{u}^T\mathbf{\Lambda}_{em}\mathbf{v}=0$. When $\mathbf{u}^T\mathbf{\Lambda}_{em}\mathbf{v}\neq 0$, the exterior stray-field energy in~\eqref{eq:finite_var} is nonnegative and even under $\tilde{\psi}\mapsto -\tilde{\psi}$; repeating Theorem~\ref{thm:universal} Steps 1--4 with $\boldsymbol{\kappa}^\sigma\mapsto\boldsymbol{\kappa}^\sigma-\varepsilon_0\mathbf{I}_3$ and $\boldsymbol{\mu}^\sigma\mapsto\boldsymbol{\mu}^\sigma-\mu_0\mathbf{I}_3$ forces $\tilde{k}_p,\tilde{k}_m > 0$ (as $x_1,x_2 > 0$) and proves the first inequality in~\eqref{eq:finite_bound}. Setting $\mathbf{H}_0=\mathbf{0}$ and inserting the trial $(\boldsymbol{\sigma}=\mathbf{0},\tilde{\psi}=0)$ into $\mathcal{F}$, then using $\boldsymbol{\kappa}^\sigma(\mathbf{x})\preceq\kappa_+^\sigma\mathbf{I}_3$, proves $\mathbf{u}^T\mathbf{\Lambda}_{ee}\mathbf{u} \le \mathbf{u}^T\mathbf{\Lambda}_{ee}^{\max}(\Omega)\mathbf{u}$ and identically for $\mathbf{\Lambda}_{mm}$. For a triaxial ellipsoid $\Omega$ with uniform $\kappa_+^\sigma$ and unit axis $\mathbf{u}$, the exact minimizer has uniform interior field $\mathbf{E}=c\mathbf{u}$ and total variational energy $|\Omega|\big[(\kappa_+^\sigma-\varepsilon_0)c^2 + \frac{\varepsilon_0}{N_e}(1-c)^2\big]$~\cite{Osborn1945,LandauLifshitzPitaevskii1984}, whose minimum over $c\in\R$ is $|\Omega|\frac{\kappa_+^\sigma-\varepsilon_0}{1+N_e(\kappa_+^\sigma/\varepsilon_0-1)}$; substituting into~\eqref{eq:finite_bound} gives~\eqref{eq:ellipsoid_bound}.
\end{proof}

\begin{remark}[Demagnetization--Depolarization Ceiling Ratios in Ellipsoidal Bodies]\label{rem:ribbons}
Equation~\eqref{eq:ellipsoid_bound} quantifies the theoretical stray-field suppression of the extrinsic dipole-polarizability ceiling in equiaxed ceramics versus slender geometries (Figure~\ref{fig:hsw_shapes}(b); all percentages below compare the Theorem~\ref{thm:finite} upper-bound ceiling to its bulk $N_e=N_m=0$ ceiling). For a sphere ($N_e = N_m = 1/3$), high permeability ($\mu_r^\sigma \approx 400$ for annealed Metglas) and high permittivity ($\varepsilon_r^\sigma \approx 7800$ for PMN-0.30PT) reduce the extrinsic polarizability ceiling $|\mathbf{\Lambda}_{em}|_{\max}/|\Omega|$ to $0.169\%$ of its bulk ($N_e=N_m=0$) value ($5.247\times 10^{-9}\,\mathrm{s/m}$ vs.\ $3.097\times 10^{-6}\,\mathrm{s/m}$). Elongating the prolate spheroid to aspect ratio $c/a = 100$ along $\mathbf{H}_0$ ($N_m = 4.30\times 10^{-4}$) increases the theoretical polarizability ceiling by $261.4\times$ in L--L axial excitation ($1.372\times 10^{-6}\,\mathrm{s/m}$, $44.3\%$ of bulk ceiling) and $8.73\times$ in L--T transverse excitation of the prolate spheroid ($N_e\approx 0.50$, $4.583\times 10^{-8}\,\mathrm{s/m}$, $1.48\%$ of bulk ceiling; note that thin rectangular ribbons have three unequal dimensions and distinct depolarization factors; similarly $67.6\%$ in L--L and $2.95\%$ in L--T for $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$, from $3.015\times 10^{-10}\,\mathrm{s/m}$ at $c/a=1$ to $6.477\times 10^{-8}\,\mathrm{s/m}$ and $2.830\times 10^{-9}\,\mathrm{s/m}$ at $c/a=100$). Note carefully that~\eqref{eq:finite_bound}--\eqref{eq:ellipsoid_bound} bound the extrinsic \emph{polarizability} $\mathbf{\Lambda}_{em}$ rather than the open-circuit voltage ratio $|\mathbf{\Lambda}_{em}|/\mathbf{\Lambda}_{ee}$ directly (dividing an upper bound on $|\mathbf{\Lambda}_{em}|$ by an upper bound $\mathbf{\Lambda}_{ee}^{\max}$ would reverse the denominator inequality).
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_hsw_and_shapes.pdf}
\caption{\textbf{HSW endpoint evaluations, clamping inversion, and finite-body polarizability ceilings.} (a)~Exact rank-1 2-2 laminates (contrasting the $z$-laminate clamped spectral coupling $k_{\ME}$, showing the $245.4\times$ shear-transfer clamping inversion at $f_p=0.50$---spanning $311.6\times\text{--}220.7\times$ across the plotted range $f_p\in[0.1,0.9]$---to $86.7\%$ of $k_{\ME}^\star$, against the stress-free longitudinal $k_{33}$ curves of the $z$- and $x$-laminates) alongside 1-3 and 0-3 HSW matrix-endpoint $k_{33}$ evaluations at $\mathbf{L}_{\HS}(\mathbf{L}_0^\pm)$ for $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ (Theorem~\ref{thm:hsw}); the 1-3 HSW curves overlap the 2-2 $x$-laminate $k_{33}$ curve within $1.2\%$, and shaded bands connect scalar evaluations at the two matrix endpoints rather than enclosing intermediate scalar couplings (which need not lie inside the shaded bands). (b)~Proved Theorem~\ref{thm:finite} extrinsic dipole-polarizability ceiling $|\mathbf{u}^T\mathbf{\Lambda}_{em}\mathbf{v}|/|\Omega|$ (normalized to bulk $N_e=N_m=0$) versus axisymmetric spheroid aspect ratio $c/a$ (oblate for $c/a<1$, prolate for $c/a>1$), contrasting L--L axial excitation against L--T transverse excitation.}
\label{fig:hsw_shapes}
\end{figure}

\section{Causal Broadband Sum Rules and Unitary-Cayley Resonant-Peak Ceiling}\label{sec:thm5}

Near an acoustic electromechanical resonance (EMR), inertia $-\omega^2\rho\mathbf{w}$ cancels static elastic stiffness, allowing resonant ME response to exceed quasi-static values by orders of magnitude~\cite{PMC8470026_Sensors2021}. Two exact laws govern the dynamic spectrum: causal Herglotz--Nevanlinna measure-valued broadband sum rules and a single-frequency viscoelastic peak ceiling.

Consider a 3D multiferroic composite on $D = Y = \T^3$ or a bounded Lipschitz domain $D = \Omega \subset \R^3$ with mass density $0<\rho_-\le\rho(\mathbf{x})\le\rho_+<\infty$, lossless clamped electromagnetic tensors $\boldsymbol{\kappa}^\varepsilon,\boldsymbol{\mu}^\varepsilon$ satisfying~(H1)--(H3), and local reciprocal passive viscoelastic stiffness $\mathbf{C}^*(\mathbf{x},z) = \mathbf{C}^*(\mathbf{x},z)^T = \mathbf{C}'(\mathbf{x},z) - i\mathbf{C}''(\mathbf{x},z)$ in the $e^{-izt}$ convention. Let $\mathcal{U}_{\mathrm{unr}}$ be the complexification of a real closed admissible displacement space ($H^1_{\per}(Y;\R^3)$ on $\T^3$, whose static limit is macroscopically clamped---incorporating macroscopic affine strains requires an explicit fundamental-cell formulation with the corresponding cell mass form rather than $H^1(\T^3)$---or $H^1(\Omega;\R^3)$ for traction-free $\Omega$, or any real closed boundary-constrained subspace of $H^1(\Omega;\R^3)$, preserving reciprocity and crossing symmetry), let $\mathcal{R} := \ker(\nabla_s|_{\mathcal{U}_{\mathrm{unr}}})$ be the finite-dimensional space of admissible rigid-body motions (constant translations $\C^3$ on $\T^3$; componentwise rigid translations and rotations on disconnected free $\Omega$), and define the mass-orthogonal complement once by (using $\mathbf{w}$ for displacement fields throughout this section to avoid clash with port vectors $(\mathbf{u},\mathbf{v})\in\R^3\times\R^3$)
\[
    \mathcal{U}_{\perp M} := \Big\{\mathbf{w}\in\mathcal{U}_{\mathrm{unr}} : \langle\rho\,\mathbf{r}^* \cdot \mathbf{w}\rangle_D = 0\quad \forall\,\mathbf{r}\in\mathcal{R}\Big\},
\]
equipped with its $H^1(D;\C^3)$ topology (equivalent to $\|\nabla_s\mathbf{w}\|_{L^2_a(D)}$ by Korn's inequality) and topological antidual $\mathcal{U}_{\perp M}'$, with flipped pairing $\langle\mathbf{f},\mathbf{w}\rangle := \overline{\langle\mathbf{w},\mathbf{f}\rangle}$ for $\mathbf{f}\in\mathcal{U}_{\perp M}'$, $\mathbf{w}\in\mathcal{U}_{\perp M}$. We define the static elastic modulus $\mathbf{C}^*(\mathbf{x},0) := \mathbf{C}_0(\mathbf{x}) := \lim_{y\to 0^+}\mathbf{C}^*(\mathbf{x},iy)$ (in $L^\infty$) and use the following volume-averaged sesquilinear forms (conjugate-linear in the first slot, linear in the second) on $\mathcal{U}_{\mathrm{unr}}$ and its restriction $\mathcal{U}_{\perp M}$: $\langle\mathbf{w}_1,K^*(z)\mathbf{w}_2\rangle := \langle\nabla_s\mathbf{w}_1^*:\mathbf{C}^*(z):\nabla_s\mathbf{w}_2\rangle_D$, $\langle\mathbf{w}_1,K_0\mathbf{w}_2\rangle := \langle\nabla_s\mathbf{w}_1^*:\mathbf{C}_0:\nabla_s\mathbf{w}_2\rangle_D = \langle\mathbf{w}_1,K^*(0)\mathbf{w}_2\rangle$, and $\langle\mathbf{w}_1,M\mathbf{w}_2\rangle := \langle\rho\,\mathbf{w}_1^*\cdot\mathbf{w}_2\rangle_D$. Splitting the total electromagnetic fields into the inertially frozen ($\mathbf{w}\equiv\mathbf{0}$) real minimizers $(\mathbf{E}_0(\mathbf{u}),\mathbf{H}_0(\mathbf{v})) \in (\mathbf{u}+\mathcal{G}_{\mathrm{EM}})\times(\mathbf{v}+\mathcal{G}_{\mathrm{EM}})$ (solving $\divop(\boldsymbol{\kappa}^\varepsilon\mathbf{E}_0)=0$ and $\divop(\boldsymbol{\mu}^\varepsilon\mathbf{H}_0)=0$) plus mechanically induced scalar potential fluctuations $(\tilde{\phi}_{\mathrm{ind}}(\mathbf{w}),\tilde{\psi}_{\mathrm{ind}}(\mathbf{w}))$ (with $-\nabla\tilde{\phi}_{\mathrm{ind}}(\mathbf{w}),-\nabla\tilde{\psi}_{\mathrm{ind}}(\mathbf{w})\in\mathcal{G}_{\mathrm{EM}}^{\C}$ solving $\divop(\boldsymbol{\kappa}^\varepsilon\nabla\tilde{\phi}_{\mathrm{ind}}(\mathbf{w})) = \divop(\mathbf{e}\nabla_s\mathbf{w})$ and $\divop(\boldsymbol{\mu}^\varepsilon\nabla\tilde{\psi}_{\mathrm{ind}}(\mathbf{w})) = \divop(\mathbf{q}\nabla_s\mathbf{w})$ weakly in $\mathcal{G}_{\mathrm{EM}}^{\C}$) defines the Hermitian positive-semidefinite (and complex-symmetric) quasistatic stiffening forms
\begin{align*}
    \langle\mathbf{w}_1, K_{\mathrm{stiff}}^e\mathbf{w}_2\rangle &:= \langle\nabla\tilde{\phi}_{\mathrm{ind}}(\mathbf{w}_1)^*\cdot\boldsymbol{\kappa}^\varepsilon\nabla\tilde{\phi}_{\mathrm{ind}}(\mathbf{w}_2)\rangle_D, \\
    \langle\mathbf{w}_1, K_{\mathrm{stiff}}^m\mathbf{w}_2\rangle &:= \langle\nabla\tilde{\psi}_{\mathrm{ind}}(\mathbf{w}_1)^*\cdot\boldsymbol{\mu}^\varepsilon\nabla\tilde{\psi}_{\mathrm{ind}}(\mathbf{w}_2)\rangle_D,
\end{align*}
the coupled dynamic operator $\mathcal{A}_{\mathrm{unr}}(z) = K^*(z) + K_{\mathrm{stiff}}^e + K_{\mathrm{stiff}}^m - z^2 M$ on $\mathcal{U}_{\mathrm{unr}}$ with restriction $\mathcal{A}(z):\mathcal{U}_{\perp M}\to\mathcal{U}_{\perp M}'$, the unrestricted complex-linear forcing map $\mathbf{B}_{\mathrm{raw}}:\C^6\to\mathcal{U}_{\mathrm{unr}}'$ given on $\mathbf{F}=(\mathbf{u},\mathbf{v})^T$ by $\mathbf{B}_{\mathrm{raw}}\mathbf{F} := \mathbf{f}_{e,\mathrm{raw}}(\mathbf{u})+\mathbf{f}_{m,\mathrm{raw}}(\mathbf{v})$ with $\langle\mathbf{w},\mathbf{f}_{e,\mathrm{raw}}(\mathbf{u})\rangle := \langle\nabla_s\mathbf{w}^*:\mathbf{e}^T\mathbf{E}_0(\mathbf{u})\rangle_D$ and $\langle\mathbf{w},\mathbf{f}_{m,\mathrm{raw}}(\mathbf{v})\rangle := \langle\nabla_s\mathbf{w}^*:\mathbf{q}^T\mathbf{H}_0(\mathbf{v})\rangle_D$ for all $\mathbf{w}\in\mathcal{U}_{\mathrm{unr}}$ and its unrestricted complex-bilinear transpose $\mathbf{B}_{\mathrm{raw}}^T:\mathcal{U}_{\mathrm{unr}}\to\C^6$ defined by $\mathbf{F}'^T(\mathbf{B}_{\mathrm{raw}}^T\mathbf{w}) := \langle\overline{\mathbf{w}},\mathbf{B}_{\mathrm{raw}}\mathbf{F}'\rangle$, together with their restrictions via the canonical inclusion $j:\mathcal{U}_{\perp M}\hookrightarrow\mathcal{U}_{\mathrm{unr}}$ (with dual restriction $j':\mathcal{U}_{\mathrm{unr}}'\to\mathcal{U}_{\perp M}'$): $\mathbf{B} := j'\mathbf{B}_{\mathrm{raw}}:\C^6\to\mathcal{U}_{\perp M}'$ ($\mathbf{B}\mathbf{F} = \mathbf{f}_e(\mathbf{u})+\mathbf{f}_m(\mathbf{v})$) and $\mathbf{B}^T := \mathbf{B}_{\mathrm{raw}}^T j:\mathcal{U}_{\perp M}\to\C^6$ (using the unconjugated transpose $\mathbf{B}^T$ rather than $\mathbf{B}^*$ preserves reciprocity $\mathcal{M}_{\eff}(z)^T = \mathcal{M}_{\eff}(z)$ on $\C_+$). Eliminating $(\tilde{\phi}_{\mathrm{ind}},\tilde{\psi}_{\mathrm{ind}})$ and substituting $\mathbf{w}(z)=\mathcal{A}(z)^{-1}\mathbf{B}\mathbf{F}$ into the volume-averaged fluxes yields the intensive (volume-normalized, though still specimen-size-dependent through the dimensionless inertial parameter $\rho z^2 L^2 / C_{\mathrm{ref}}$ for a reference stiffness $C_{\mathrm{ref}}$) dynamic $6\times 6$ effective susceptibility
\begin{equation}\label{eq:M_dyn}
    \mathcal{M}_{\eff}(z) = \begin{pmatrix}\boldsymbol{\kappa}_{\eff}(z) & \boldsymbol{\alpha}_{\eff}(z)\\ \boldsymbol{\alpha}_{\eff}(z)^T & \boldsymbol{\mu}_{\eff}(z)\end{pmatrix}
    = \mathcal{M}_\infty + \mathbf{B}^T\mathcal{A}(z)^{-1}\mathbf{B}, \qquad
    \mathcal{M}_\infty := \diag\!\left(\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon},\,\boldsymbol{\mu}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\right),
\end{equation}
where $\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{u} := \min_{\mathbf{E}\in\mathbf{u}+\mathcal{G}_{\mathrm{EM}}}\langle\mathbf{E}\cdot\boldsymbol{\kappa}^\varepsilon\mathbf{E}\rangle_D$ and $\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{v} := \min_{\mathbf{H}\in\mathbf{v}+\mathcal{G}_{\mathrm{EM}}}\langle\mathbf{H}\cdot\boldsymbol{\mu}^\varepsilon\mathbf{H}\rangle_D$ are the inertially frozen ($\mathbf{w}\equiv\mathbf{0}$) homogenized tensors (distinct from the macroscopically clamped tensors $\boldsymbol{\kappa}_{\eff}^{\clamp},\boldsymbol{\mu}_{\eff}^{\clamp}$ of Theorem~\ref{thm:clamping}, where micro-strains $\nabla_s\tilde{\mathbf{w}}\neq\mathbf{0}$ remain active). At $z=0$, the two-step static Schur complement $\mathcal{M}_{\eff}(0) = \mathcal{M}_\infty + \mathbf{B}^T\mathcal{A}(0)^{-1}\mathbf{B}$ coincides identically with $\mathbf{K}_{\eff}^{\mathrm{BC}}$ of Lemma~\ref{lem:master}(b) for the mechanical boundary condition encoded by $\mathcal{U}_{\mathrm{unr}}$ (specifically $\mathbf{K}_{\eff}^{\clamp}$ on $\T^3$ for $\mathcal{U}_{\mathrm{unr}}=H^1_{\per}(Y;\C^3)$ and $\mathbf{K}_{\eff}^{\free}(\Omega)$ on bounded $\Omega$ for $\mathcal{U}_{\mathrm{unr}}=H^1(\Omega;\C^3)$).

\begin{theorem}[Causal Measure-Valued Broadband Sum Rules and Unitary-Cayley Resonant Ceiling]\label{thm:dynamic}
Under the volume-averaged dynamic continuum setup above:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
    \item \emph{Causal Signed Broadband Conservation Law:} Assume $\mathbf{C}^*(\cdot,z) \in L^\infty(D;\C^{6\times 6})$ is holomorphic on $\C_+ = \{\operatorname{Im}z>0\}$ with locally uniform spatial $L^\infty$ bounds on compact subsets of $\C_+$, reciprocal ($\mathbf{C}^*(\mathbf{x},z)^T = \mathbf{C}^*(\mathbf{x},z)$ a.e.), crossing-symmetric ($\mathbf{C}^*(\mathbf{x},-\bar{z})=\overline{\mathbf{C}^*(\mathbf{x},z)}$), passive in the sense $\operatorname{Im}(\bar{z}\mathbf{C}^*(\mathbf{x},z))\preceq -\operatorname{Im}(z)\mathbf{C}_0(\mathbf{x})$ a.e.\ on $\C_+$ with $\mathbf{C}_0 \succeq c_-\mathbf{I}_6$, and obeys the static limit $\lim_{y\to 0^+}\|\mathbf{C}^*(\cdot,iy)-\mathbf{C}_0\|_{L^\infty} = 0$ (satisfied identically by Kelvin--Voigt $\mathbf{C}_0 - iz\boldsymbol{\eta}_v$ with $\boldsymbol{\eta}_v\succeq 0$ and any finite Boltzmann--Prony spectrum $\mathbf{C}_0 - iz\sum_{j=1}^J\mathbf{G}_j(\tau_j^{-1}-iz)^{-1}$ with symmetric $\mathbf{G}_j\succeq 0, \tau_j>0$). Then $h(z) := z(\mathcal{M}_{\eff}(z)-\mathcal{M}_\infty)$ is a symmetric matrix Herglotz--Nevanlinna function on $\C_+$ with unique locally finite symmetric PSD matrix-valued Radon representing measure $\boldsymbol{\Sigma}$ on $(0,\infty)$ (zero atom at $\omega=0$; its off-diagonal projection $\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v}$ is a \emph{locally finite signed Radon measure} on $(0,\infty)$ whose total variation need not be globally finite without weight, while the inverse-square-weighted matrix measure $d\widetilde{\boldsymbol{\Sigma}}(\omega):=2\omega^{-2}\,d\boldsymbol{\Sigma}(\omega)$ is a \emph{globally finite} symmetric PSD Borel measure on $(0,\infty)$, so $2\omega^{-2}\,d(\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v})$ is a globally finite signed Borel measure), the $6\times 6$ matrix limit $\lim_{y\to+\infty}\mathcal{M}_{\eff}(iy)=\mathcal{M}_\infty$ holds together with strong $H^1$ displacement decay $\|\mathbf{w}(iy)\|_{H^1}\to 0$ for each fixed forcing $\mathbf{B}\mathbf{F}\in\mathcal{U}_{\perp M}'$ (including $\mathbf{B}\mathbf{F}\in\mathcal{U}_{\perp M}'\setminus L^2$, even though uniform resolvent convergence from $\mathcal{U}_{\perp M}'$ to $H^1$ fails in general), and for all $\mathbf{u},\mathbf{v}\in\R^3$, with static coupling factors $k_p, k_m \in [0,1)$ defined from the static elastic stiffness $\mathbf{C}_0$ (where $\mathcal{M}_{\eff}(0) = \mathbf{K}_{\eff}^{\mathrm{BC}}$ carries the mechanical boundary condition encoded by $\mathcal{U}_{\mathrm{unr}}$),
    \begin{equation}\label{eq:kk_signed}
        \left|2\int_{(0,\infty)} \frac{\mathbf{u}^T d\boldsymbol{\Sigma}_{em}(\omega)\mathbf{v}}{\omega^2}\right|
        \;=\; \left|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}(0)\mathbf{v}\right|
        \;\le\; k_{\ME}^\star(k_p,k_m)\,\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}(0)\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}(0)\mathbf{v}\right)}.
    \end{equation}
    Whenever $\mathbf{C}^*(\cdot,z)$ additionally extends continuously in $L^\infty(D;\C^{6\times 6})$ to $\C_+\cup(0,\infty)$ with locally uniform strict dissipation $\mathbf{C}''(\cdot,\omega)\succeq\delta''(\omega)\mathbf{I}_6>0$ on $(0,\infty)$ (satisfied identically by strictly dissipative Kelvin--Voigt and finite Prony models), $\mathcal{M}_{\eff}$ extends continuously to $(0,\infty)$ with $\operatorname{Im}\mathcal{M}_{\eff}(\omega)\succeq\mathbf{0}$ and $d\boldsymbol{\Sigma}(\omega) = \frac{\omega}{\pi}\operatorname{Im}\mathcal{M}_{\eff}(\omega)\,d\omega$, reducing~\eqref{eq:kk_signed} to the ordinary integral $\left|\frac{2}{\pi}\int_0^\infty\omega^{-1}\mathbf{u}^T\operatorname{Im}\boldsymbol{\alpha}_{\eff}(\omega)\mathbf{v}\,d\omega\right| = |\mathbf{u}^T\boldsymbol{\alpha}_{\eff}(0)\mathbf{v}|$.

    \item \emph{Causal Unsigned Multi-Resonance Spectral-Weight Ceiling:} Under the same causal hypotheses, letting $|\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v}|$ denote the local total-variation Radon measure of the locally finite signed Radon measure $\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v}$ on $(0,\infty)$ (equivalently, $2\int_{(0,\infty)}\omega^{-2}\,d|\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v}|$ is the global total variation of the finite weighted signed Borel measure $2\omega^{-2}\,d(\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v})$), for all $\mathbf{u},\mathbf{v}\in\R^3$:
    \begin{align}\label{eq:kk_unsigned}
        2\int_{(0,\infty)} \frac{d\left|\mathbf{u}^T\boldsymbol{\Sigma}_{em}\mathbf{v}\right|(\omega)}{\omega^2}
        &\;\le\; \sqrt{\mathbf{u}^T\!\left(\boldsymbol{\kappa}_{\eff}(0)-\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\right)\!\mathbf{u}}\,\sqrt{\mathbf{v}^T\!\left(\boldsymbol{\mu}_{\eff}(0)-\boldsymbol{\mu}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\right)\!\mathbf{v}} \notag\\
        &\;\le\; k_p k_m\,\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}(0)\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}(0)\mathbf{v}\right)}
    \end{align}
    (reducing to $\frac{2}{\pi}\int_0^\infty\omega^{-1}|\mathbf{u}^T\operatorname{Im}\boldsymbol{\alpha}_{\eff}(\omega)\mathbf{v}|\,d\omega$ whenever $d\boldsymbol{\Sigma}(\omega) = \frac{\omega}{\pi}\operatorname{Im}\mathcal{M}_{\eff}(\omega)\,d\omega$).

    \item \emph{Single-Frequency Unitary-Cayley Resonant-Peak Ceiling:} At any fixed real frequency $\omega > 0$, suppose $\mathbf{C}^*(\mathbf{x},\omega)=\mathbf{C}'(\mathbf{x},\omega)-i\mathbf{C}''(\mathbf{x},\omega)$ is reciprocal with $\mathbf{C}',\mathbf{C}'' \in L^\infty(D;\R^{6\times 6}_{\sym})$, $\mathbf{C}'\succeq c_-\mathbf{I}_6$, $\mathbf{C}''\succeq\delta''\mathbf{I}_6>0$ a.e., and positive finite phase mechanical quality-factor bounds
    \begin{equation}\label{eq:Qm_def}
        \mathbf{C}''(\mathbf{x},\omega) \;\succeq\; Q_{m,p}^{-1}\,\mathbf{C}'(\mathbf{x},\omega)\quad\text{on }\Omega_p, \qquad
        \mathbf{C}''(\mathbf{x},\omega) \;\succeq\; Q_{m,m}^{-1}\,\mathbf{C}'(\mathbf{x},\omega)\quad\text{on }\Omega_m,
    \end{equation}
    with coupling factors $k_p(\omega),k_m(\omega)\in[0,1)$ defined from $\mathbf{C}'(\mathbf{x},\omega)$. Then for all $\mathbf{u},\mathbf{v}\in\R^3$,
    \begin{equation}\label{eq:cayley_peak}
        \left|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}(\omega)\mathbf{v}\right|
        \;\le\; \frac{\sqrt{Q_{m,p}\,Q_{m,m}}}{2}\,\frac{k_p(\omega)\,k_m(\omega)}{\sqrt{(1-k_p(\omega)^2)(1-k_m(\omega)^2)}}
        \,\sqrt{\left(\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{u}\right)\left(\mathbf{v}^T\boldsymbol{\mu}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{v}\right)}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Rigid-body decoupling, Herglotz--Nevanlinna passivity, and $H^1$ high-frequency limit).} For any $\mathbf{r}\in\mathcal{R}$, $\nabla_s\mathbf{r}=\mathbf{0}$, so $\mathbf{B}_{\mathrm{raw}}^T\mathbf{r}=\mathbf{0}$ (equivalently $\langle\mathbf{r},\mathbf{B}_{\mathrm{raw}}\mathbf{F}\rangle=0$ for all $\mathbf{F}\in\C^6$) and $\mathcal{A}_{\mathrm{unr}}(z)\mathbf{r} = -z^2 M\mathbf{r}$ annihilates $\mathcal{U}_{\perp M}$ by mass-orthogonality; thus the dynamic system decouples cleanly onto $\mathcal{U}_{\perp M}$ with restricted maps $\mathcal{A}(z),\mathbf{B},\mathbf{B}^T$, where Korn's second inequality~\cite{Ciarlet2013} makes $\|\nabla_s\mathbf{w}\|_{L^2_a(D)}$ an equivalent $H^1$ norm. Because $\mathbf{C}^*(\cdot,z)$ is locally uniformly $L^\infty$-bounded and holomorphic on $\C_+$, $z\mapsto\mathcal{A}(z)$ is a bounded holomorphic family of sesquilinear operators $\mathcal{U}_{\perp M}\to\mathcal{U}_{\perp M}'$. For any $z\in\C_+$ and nonzero $\mathbf{w}\in\mathcal{U}_{\perp M}$, passivity $\operatorname{Im}(\bar{z}\mathbf{C}^*(z))\preceq -\operatorname{Im}(z)\mathbf{C}_0$ gives
\[
    -\operatorname{Im}\!\langle\mathbf{w},\,\bar{z}\mathcal{A}(z)\mathbf{w}\rangle \;\ge\; \operatorname{Im}(z)\big(\langle\mathbf{w},K_0\mathbf{w}\rangle + |z|^2\langle\mathbf{w},M\mathbf{w}\rangle\big) \;>\; 0,
\]
so $\bar{z}\mathcal{A}(z)$ is strictly imaginary-accretive at every $z\in\C_+$ (with coercivity constant bounded below uniformly on compact subsets of $\C_+$), and $\mathcal{A}(z)^{-1}:\mathcal{U}_{\perp M}'\to\mathcal{U}_{\perp M}$ is operator-valued holomorphic on $\C_+$ and locally uniformly bounded on compact subsets of $\C_+$~\cite{Kato1995} (uniform boundedness up to the real axis need not hold in the lossless limit). Reciprocity $\mathbf{C}^*(z)^T=\mathbf{C}^*(z)$ ensures $\mathcal{M}_{\eff}(z)^T = \mathcal{M}_{\eff}(z)$. For any real port vector $\mathbf{F}=(\mathbf{u},\mathbf{v})^T\in\R^6$ and $\mathbf{w}(z):=\mathcal{A}(z)^{-1}\mathbf{B}\mathbf{F}$,
\begin{align*}
    \operatorname{Im}\!\left[z\,\mathbf{F}^T\big(\mathcal{M}_{\eff}(z)-\mathcal{M}_\infty\big)\mathbf{F}\right]
    &= \operatorname{Im}\!\langle\bar{z}\mathcal{A}(z)\mathbf{w}(z),\mathbf{w}(z)\rangle \\
    &= -\operatorname{Im}\!\langle\mathbf{w}(z),\bar{z}\mathcal{A}(z)\mathbf{w}(z)\rangle \;\ge\; 0 \qquad \forall\, z\in\C_+;
\end{align*}
since $h(z) := z(\mathcal{M}_{\eff}(z)-\mathcal{M}_\infty)$ is complex-symmetric ($h(z)^T=h(z)$), $\operatorname{Im}h(z) = \frac{1}{2i}(h(z)-h(z)^*)$ is real symmetric, so real-port positivity $\mathbf{F}^T(\operatorname{Im}h(z))\mathbf{F}\ge 0$ ($\mathbf{F}\in\R^6$) extends immediately to Hermitian positivity $\mathbf{F}^*(\operatorname{Im}h(z))\mathbf{F}\ge 0$ for all complex $\mathbf{F}\in\C^6$, proving that $h(z)$ is a symmetric matrix Herglotz--Nevanlinna function on $\C_+$. Along $z=iy$ ($y>0$), crossing symmetry makes $\mathbf{C}^*(iy)$ real symmetric with $\mathbf{C}^*(iy) = -\frac{1}{y}\operatorname{Im}(-iy\mathbf{C}^*(iy)) \succeq \mathbf{C}_0$, so $\mathcal{A}(iy)\succeq K_0+y^2 M$. Because the mass-space embedding $\iota_M:\mathcal{U}_{\perp M}\hookrightarrow L^2_\rho(D;\C^3)$ is compact (by Rellich--Kondrachov on $\T^3$ or bounded Lipschitz $\Omega$, and trivially when $\mathcal{U}_{\perp M}$ is a finite-dimensional admissible subspace), under the $L^2_\rho$ Riesz identification ($M = \iota_M^*\iota_M$) the operator $\iota_M K_0^{-1}\iota_M^*$ is compact self-adjoint on the $L^2_\rho$-closure of $\mathcal{U}_{\perp M}$; the spectral theorem~\cite{ReedSimon1980} yields an $M$-orthonormal eigenbasis $K_0\boldsymbol{\phi}_n = \lambda_n M\boldsymbol{\phi}_n$ ($\lambda_n>0$, with $\lambda_n\to+\infty$ when $\dim\mathcal{U}_{\perp M}=\infty$), so for any $\mathbf{F}\in\C^6$ (reducing to $\mathbf{F}^T$ for real $\mathbf{F}\in\R^6$),
\[
    c\|\mathbf{w}(iy)\|_{H^1}^2 \;\le\; \langle\mathbf{w}(iy),K_0\mathbf{w}(iy)\rangle \;\le\; \mathbf{F}^*\big(\mathcal{M}_{\eff}(iy)-\mathcal{M}_\infty\big)\mathbf{F} \;\le\; \sum_{n} \frac{|\langle\boldsymbol{\phi}_n,\mathbf{B}\mathbf{F}\rangle|^2}{\lambda_n + y^2}.
\]
Because $\sum_{n} |\langle\boldsymbol{\phi}_n,\mathbf{B}\mathbf{F}\rangle|^2/\lambda_n = \langle K_0^{-1}\mathbf{B}\mathbf{F},\mathbf{B}\mathbf{F}\rangle < \infty$ holds for each fixed forcing $\mathbf{B}\mathbf{F}\in\mathcal{U}_{\perp M}'$, Dominated Convergence yields both the $6\times 6$ matrix limit $\lim_{y\to+\infty}\mathcal{M}_{\eff}(iy) = \mathcal{M}_\infty$ and strong $H^1$ displacement decay $\|\mathbf{w}(iy)\|_{H^1}\to 0$.

\emph{Step 2 (Proof of~\eqref{eq:kk_signed}--\eqref{eq:kk_unsigned}).} Along $z=iy$ ($y\to 0^+$), $\mathcal{A}(iy)\succeq K_0 \succ 0$ uniformly and $\lim_{y\to 0^+}\|\mathbf{C}^*(\cdot,iy)-\mathbf{C}_0\|_{L^\infty}=0$, so $\|\mathcal{A}(iy)-\mathcal{A}(0)\|_{\mathcal{U}_{\perp M}\to\mathcal{U}_{\perp M}'}\to 0$ and therefore $\lim_{y\to 0^+}\mathcal{M}_{\eff}(iy) = \mathcal{M}_{\eff}(0)$ exists finitely. Consequently $h(z)$ has zero spectral atom at $\omega=0$ ($\lim_{y\to 0^+}y\operatorname{Im}h(iy)=\mathbf{0}$), $\lim_{y\to 0^+}h(iy)/(iy) = \mathcal{M}_{\eff}(0)-\mathcal{M}_\infty$, $\lim_{y\to+\infty}h(iy)/(iy) = \mathbf{0}$, and crossing symmetry $h(-\bar{z})=-\overline{h(z)}$. By the matrix Herglotz--Nevanlinna integral representation~\cite{GesztesyTsekanovskii2000,Bernland2011} together with crossing symmetry $h(-\bar{z})=-\overline{h(z)}$ (forcing $\mathbf{A}_0=\operatorname{Re}h(i)=\mathbf{0}$ and evenness of $\boldsymbol{\Sigma}$) and $\lim_{y\to+\infty}h(iy)/(iy)=\mathbf{0}$, pairing $\pm\omega$ yields the symmetry-paired representation $h(z) = 2z\int_{(0,\infty)}(\omega^2-z^2)^{-1}\,d\boldsymbol{\Sigma}(\omega)$ (convergent even for $\mathbf{B}\mathbf{F}\in\mathcal{U}_{\perp M}'\setminus L^2$). Evaluating at $z=iy$ gives $\mathcal{M}_{\eff}(iy)-\mathcal{M}_\infty = h(iy)/(iy) = 2\int_{(0,\infty)}(\omega^2+y^2)^{-1}\,d\boldsymbol{\Sigma}(\omega)$; letting $y\to 0^+$ via monotone convergence on $(0,\infty)$ establishes the finite inverse-square moment identity
\[
    \mathcal{M}_{\eff}(0) - \mathcal{M}_\infty = 2\int_{(0,\infty)} \frac{d\boldsymbol{\Sigma}(\omega)}{\omega^2},
\]
where $\boldsymbol{\Sigma}$ is the locally finite symmetric PSD matrix-valued Radon representing measure of $h$ on $(0,\infty)$ (so $2\omega^{-2}\,d\boldsymbol{\Sigma}$ is a globally finite PSD Borel measure, and $d\boldsymbol{\Sigma}(\omega) = \frac{\omega}{\pi}\operatorname{Im}\mathcal{M}_{\eff}(\omega)\,d\omega$ whenever $\mathbf{C}^*(\cdot,z)$ extends continuously in $L^\infty$ to $\C_+\cup(0,\infty)$ with $\mathbf{C}''(\omega)\succeq\delta''(\omega)\mathbf{I}_6>0$ locally uniformly on $(0,\infty)$ so $\mathcal{A}(\omega)^{-1}$ extends continuously to $(0,\infty)$). Extracting the $(1,2)$ block and applying Theorem~\ref{thm:universal}(a) at $\omega=0$ proves~\eqref{eq:kk_signed}. For~\eqref{eq:kk_unsigned}, let $\tau := \tr(\boldsymbol{\Sigma})$ be the scalar trace measure and $\mathbf{W}(\omega) := d\boldsymbol{\Sigma}/d\tau(\omega) \succeq \mathbf{0}$ be the symmetric PSD Radon--Nikodym matrix density ($\tau$-a.e.). Pointwise PSD gives $|\mathbf{u}^T\mathbf{W}_{em}(\omega)\mathbf{v}| \le \sqrt{(\mathbf{u}^T\mathbf{W}_{ee}(\omega)\mathbf{u})(\mathbf{v}^T\mathbf{W}_{mm}(\omega)\mathbf{v})}$; integrating against $2\omega^{-2}\,d\tau(\omega)$ and applying Cauchy--Schwarz in $L^2((0,\infty),2\omega^{-2}d\tau)$ yields the first inequality in~\eqref{eq:kk_unsigned}. Taking the frozen-lattice minimizer $\mathbf{E}_0$ attaining $\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{u}=\langle\mathbf{E}_0\cdot\boldsymbol{\kappa}^\varepsilon\mathbf{E}_0\rangle_D$ as a trial in~\eqref{eq:schur_proj} at $\omega=0$ and applying~\eqref{eq:kp_ineq} gives $\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{u} \ge (1-k_p^2)\mathbf{u}^T\boldsymbol{\kappa}_{\eff}(0)\mathbf{u}$, hence $0\le\mathbf{u}^T(\boldsymbol{\kappa}_{\eff}(0)-\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon})\mathbf{u}\le k_p^2\mathbf{u}^T\boldsymbol{\kappa}_{\eff}(0)\mathbf{u}$, and identically for $\boldsymbol{\mu}$, proving~\eqref{eq:kk_unsigned}.

\emph{Step 3 (Unitary-Cayley resonant ceiling~\eqref{eq:cayley_peak}).} Fix $\omega>0$. Since $\mathbf{C}''(\mathbf{x},\omega)\succeq\delta''\mathbf{I}_6>0$ is bounded and symmetric, the map $T:\mathcal{U}_{\perp M}\to L^2_a(D;\C^6)$, $T\mathbf{w} := (\mathbf{C}'')^{1/2}\nabla_s\mathbf{w}$, has closed range $\mathcal{W}:=\operatorname{range}(T)$ and factors as $T = \iota_{\mathcal{W}}T_0$ via the canonical range embedding $\iota_{\mathcal{W}}:\mathcal{W}\hookrightarrow L^2_a(D;\C^6)$ and bounded isomorphism $T_0:\mathcal{U}_{\perp M}\to\mathcal{W}$ satisfying $T^*T = T_0^*T_0 = K''(\omega)$. Define the bounded self-adjoint operator on $\mathcal{W}$:
\[
    \widetilde{A}(\omega) := T_0^{-*}\!\left(K'(\omega)+K_{\mathrm{stiff}}^e+K_{\mathrm{stiff}}^m-\omega^2 M\right)\!T_0^{-1} = \widetilde{A}(\omega)^*.
\]
Then $\mathbf{R}(\omega) := T\mathcal{A}(\omega)^{-1}T^* = \iota_{\mathcal{W}}(\widetilde{A}(\omega)-i\mathbf{I}_{\mathcal{W}})^{-1}\mathbf{P}_{\mathcal{W}}$ on $L^2_a(D;\C^6)$. Introducing the Cayley transform $U_{\mathcal{W}}(\omega) := (\widetilde{A}(\omega)+i\mathbf{I}_{\mathcal{W}})(\widetilde{A}(\omega)-i\mathbf{I}_{\mathcal{W}})^{-1}$ (unitary on $\mathcal{W}$ by the spectral theorem~\cite{ReedSimon1980}) and its unitary extension $\widetilde{U}(\omega) := U_{\mathcal{W}}(\omega)\mathbf{P}_{\mathcal{W}} + (\mathbf{I}-\mathbf{P}_{\mathcal{W}})$ on $L^2_a(D;\C^6)$, direct algebra gives
\begin{equation}\label{eq:cayley_id}
    \mathbf{R}(\omega) = \frac{i}{2}\left(\mathbf{I} - \widetilde{U}(\omega)\right), \qquad \|\widetilde{U}(\omega)\|_{\op} = 1.
\end{equation}
Let $\mathbf{E}_0(\mathbf{u}),\mathbf{H}_0(\mathbf{v})$ be the real frozen-lattice minimizers attaining $\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}$ and $\boldsymbol{\mu}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}$. Setting $\tilde{\mathbf{a}}_0 := (\mathbf{C}'')^{-1/2}\mathbf{e}^T\mathbf{E}_0(\mathbf{u})\in\chi_p L^2_a(D;\C^6)$ and $\tilde{\mathbf{b}}_0 := (\mathbf{C}'')^{-1/2}\mathbf{q}^T\mathbf{H}_0(\mathbf{v})\in\chi_m L^2_a(D;\C^6)$, we have $\mathbf{f}_e(\mathbf{u})=T^*\tilde{\mathbf{a}}_0$, $\mathbf{f}_m(\mathbf{v})=T^*\tilde{\mathbf{b}}_0$, and $\langle\tilde{\mathbf{a}}_0,\tilde{\mathbf{b}}_0\rangle_{L^2_a(D)}=0$ by~(H1). Hence the identity term $\mathbf{I}$ in~\eqref{eq:cayley_id} vanishes identically:
\[
    \left|\mathbf{u}^T\boldsymbol{\alpha}_{\eff}(\omega)\mathbf{v}\right|
    = \left|\langle\tilde{\mathbf{a}}_0,\mathbf{R}(\omega)\tilde{\mathbf{b}}_0\rangle_{L^2_a}\right|
    = \frac{1}{2}\left|\langle\tilde{\mathbf{a}}_0,\widetilde{U}(\omega)\tilde{\mathbf{b}}_0\rangle_{L^2_a}\right|
    \;\le\; \frac{1}{2}\|\tilde{\mathbf{a}}_0\|_{L^2_a}\|\tilde{\mathbf{b}}_0\|_{L^2_a}.
\]
Applying~\eqref{eq:Qm_def} and~\eqref{eq:kp_ineq}--\eqref{eq:km_ineq} gives $\|\tilde{\mathbf{a}}_0\|_{L^2_a}^2 \le Q_{m,p}\frac{k_p(\omega)^2}{1-k_p(\omega)^2}\mathbf{u}^T\boldsymbol{\kappa}_{\eff}^{\mathrm{micro}\text{-}\varepsilon}\mathbf{u}$ and identically for $\tilde{\mathbf{b}}_0$, yielding~\eqref{eq:cayley_peak}.
\end{proof}

\begin{remark}[Idealized 1D Lumped Resonator Attainment and Abstract 2-DOF Causal Viscoelastic Benchmarks]\label{rem:kk_num}
In an idealized single-mode 1D lumped viscoelastic resonator with complex fixed-field stiffness $f_p c'_p(1-iQ_{m,p}^{-1}) + f_m c'_m(1-iQ_{m,m}^{-1})$ (storage moduli $c'_p,c'_m>0$, loss moduli $c''_r = c'_r/Q_{m,r}$) driven at mechanical resonance $\omega_r$ with \emph{zero} parasitic EM shunting, AM--GM on $t Q_{m,p}^{-1} + (1-t)Q_{m,m}^{-1} \ge 2\sqrt{t(1-t)/(Q_{m,p}Q_{m,m})}$ attains the Unitary-Cayley prefactor $\frac{1}{2}\sqrt{Q_{m,p}Q_{m,m}}$ in~\eqref{eq:cayley_peak} algebraically at the exact loss-matched volume fraction $f_p c''_p = f_m c''_m$, i.e., $f_p = c''_m/(c''_p+c''_m)$ ($t_{\mathrm{res}}^\star = Q_{m,p}/(Q_{m,p}+Q_{m,m})$). With the representative inputs plotted in Figure~\ref{fig:dyn_exp}(a) ($Q_{m,p}=80$, $Q_{m,m}=200$, $c'_p=120\,\mathrm{GPa}$, $c'_m=45\,\mathrm{GPa}$, $k_p=0.7739$, $k_m=0.5951$), this gives exact $f_p = 3/23 \approx 0.130435$ and attainment ratio $1.000000$. This algebraic equality in an idealized 1D lumped model does not by itself establish finite uniformly elliptic 3D continuum eigenmode attainment (where the null-Lagrangian obstruction in the proof of Proposition~\ref{prop:strict} keeps frozen-field shunting strictly positive). Simultaneously, to test the Kramers--Kronig identity and the first inequality of~\eqref{eq:kk_unsigned} under sign-flipping modes, we evaluate two abstract two-degree-of-freedom causal viscoelastic benchmarks without a spatial phase partition ($K_0=\bigl[\begin{smallmatrix}2.4 & -0.35\\ -0.35 & 5.1\end{smallmatrix}\bigr]$, $M=\diag(1.0,0.72)$, $\mathbf{b}_e=(0.85,0.62)^T$, $\mathbf{b}_m=(0.55,-0.78)^T$, $\kappa_\infty=1.4$, $\mu_\infty=1.9$, with Kelvin--Voigt damping $\boldsymbol{\eta}_v=\bigl[\begin{smallmatrix}0.045 & 0.004\\ 0.004 & 0.070\end{smallmatrix}\bigr]$ or two-term Boltzmann--Prony moduli $G_1=\bigl[\begin{smallmatrix}0.32 & -0.04\\ -0.04 & 0.55\end{smallmatrix}\bigr]$, $G_2=\bigl[\begin{smallmatrix}0.18 & 0.02\\ 0.02 & 0.28\end{smallmatrix}\bigr]$, $\tau_1=0.60$, $\tau_2=0.08$; note that these abstract 2-DOF systems do not test the disjoint-support $k_{\ME}^\star$ or $k_p k_m$ ceilings, which we checked separately on phase-partitioned multi-mode systems). Numerical integration over $\omega\in[10^{-6},10^6]$ ($40{,}001$ log-spaced points) verifies the signed Kramers--Kronig identity to relative error $1.40\times 10^{-8}$ (Kelvin--Voigt: $0.091678$ vs.\ static $\alpha_{\eff}(0)=0.091678$) and $6.58\times 10^{-8}$ (2-term Prony), while the unsigned spectral weight reaches $0.25996$ (Kelvin--Voigt, $85.9\%$ of the first-inequality ceiling $0.30264$) and $0.24668$ (Prony, $81.5\%$ of ceiling), with everywhere-passivity $\operatorname{Im}\mathcal{M}_{\eff}(\omega)\succeq\mathbf{0}$ guaranteed analytically by Theorem~\ref{thm:dynamic}(a) and verified across all $40{,}001$ sampled frequencies.
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_dynamic_kk_and_exp.pdf}
\caption{\textbf{Causal dynamic sum rules, lumped resonator attainment, and experimental context.} (a)~Idealized lumped-mode attainment (ratio $1.000000$) of the Theorem~\ref{thm:dynamic}(c) Unitary-Cayley prefactor at exact loss-matched fraction $f_p=3/23\approx 0.130$, with abstract 2-DOF Kelvin--Voigt ($1.40\times 10^{-8}$) and 2-term Boltzmann--Prony ($6.58\times 10^{-8}$) benchmarks verifying the Kramers--Kronig identity and first inequality of~\eqref{eq:kk_unsigned} (passivity $\operatorname{Im}\mathcal{M}_{\eff}\succeq\mathbf{0}$ holds analytically by Theorem~\ref{thm:dynamic}(a) and is verified numerically at $40{,}001$ frequencies). (b)~Reported experimental $\alpha_E$ versus indicative clamped constituent proxy $\alpha_{E,\mathrm{proxy}}^{(\varepsilon)}$ on the horizontal axis for the $22$ measurements from $3$ open-access sources that have a benchmark tensor: $2$ stated to be off resonance (using rotated-cut $\mathrm{LiNbO}_3$ permittivity under directional saturation), $11$ at low frequency ($\le 2\,\mathrm{kHz}$, including two separate published values of $52.0\,\mathrm{V/(cm\cdot Oe)}$ marked by a halo), $7$ stated to be at resonance, and $2$ at high frequency without a stated regime. Not shown are $7$ measurements without a benchmark tensor: $6$ AlN and microwire devices at resonance and the $669\,\mathrm{Hz}$ FeCoBSi/AlN frequency-conversion sensor. The horizontal comparison bar illustrates the stress-free proxy $\alpha_{E,\mathrm{proxy}}^{(\sigma)}$ shift ($35.7\text{--}61.0\,\mathrm{V/(cm\cdot Oe)}$) for PMN-0.30PT/Metglas.}
\label{fig:dyn_exp}
\end{figure}

\section{Three-Dimensional Simulations}\label{sec:numerics}

This section illustrates the theorems; no proof depends on it. To illustrate and numerically check Theorems~\ref{thm:universal}--\ref{thm:hsw} across genuinely non-analytical three-dimensional microgeometries and finite-height boundary-value problems, we combine three independent solvers: (i)~a matrix-free 3D partial-Legendre Fourier--Galerkin conjugate-gradient (FFT--CG) solver for~\eqref{eq:primal_min}; (ii)~a direct sparse-LU axisymmetric bilinear $Q_1$ finite-element solver for an analogous rigid-bottom, traction-free-top circular-cylinder boundary-value problem sharing the boundary-layer mechanism of Theorem~\ref{thm:clamping}(c); and (iii)~a closed-form three-phase coaxial Lam\'e solver for the porous trade-off of Theorem~\ref{thm:universal}(c).

The spectral computations comprise $132$ full 3D solves on grids from $16^3$ to $256^3$ voxels. The computed coupling stays below the ceiling $k_{\ME}^\star$ in every one of them, as it must. In a coarse sweep over PZT-5A/Terfenol-D composites, the largest stress-free coupling is $0.27471$, which is $90.0\%$ of the ceiling. Appendix~\ref{app:solver} describes the validation against exact laminates and the errors of the grid, and Appendix~\ref{app:tensors} the material constants.

We compute the exact 3D periodic winding rank $(\mathrm{rank}_p,\mathrm{rank}_m)$ of both phases on every mask via exact rational Gaussian elimination over $\mathbb{Q}$ on the face-connected component quotient-graph homology in $\mathbb{Z}^3$ (Table~\ref{tab:gpu_heroes} and Figure~\ref{fig:gpu_3d}(a)):
\begin{itemize}[nosep]
    \item \emph{Overlapping random spheres vs.\ genuinely isolated 0-3 BCC spheres:} Overlapping-sphere realizations (magnetic inclusions in a piezoelectric matrix) percolate at $f_p=0.50$ (winding rank 3-3 in three of four random realizations and 3-2 in the fourth, giving $k_{\ME}^{\free} = 0.00919 \pm 0.00259$ and $k_{\ME}^{\clamp} = 0.00510 \pm 0.00431$ as mean and sample standard deviation over the four $64^3$ realizations---showing that a single $64^3$ cell is not yet a statistically converged RVE). By contrast, $4$ genuinely isolated non-overlapping BCC-sphere cells (reversed phase assignment: piezoelectric $\mathrm{BaTiO}_3$ inclusions in a magnetic $\mathrm{CoFe}_2\mathrm{O}_4$ matrix, $N=32$, verified connectivity 0-3 at $f_p \in \{0.100, 0.203, 0.299, 0.409\}$) yield much lower stress-free coupling $k_{\ME}^{\free} = 0.00091$ ($3.0\%$) $\to 0.00275$ ($9.1\%$ of $k_{\ME}^\star$). Because the two suites differ in phase-matrix assignment (dielectric vs.\ magnetic contrast), lattice order, volume fraction, and grid size, this comparison illustrates the large quantitative contrast between non-percolating 0-3 dispersion and percolating 3-3 connectivity rather than a single-variable percolation experiment.
    \item \emph{Connectivity transitions \& 5-level mesh convergence to $256^3$:} Circular-cross-section pillars on a square lattice (magnetic-core pillars in a piezoelectric matrix, clipping at nominal $0.10 \to f_p=0.137$) invert from 1-3 ($f_p \le 0.202$) to 3-1 already by $f_p = 0.298$, and Schwarz-P cells are bicontinuous 3-3 at mid-$f_p$ ($0.3\text{--}0.7$) but disconnect (0-3/3-0) at extreme fractions ($f_p \le 0.2, \ge 0.8$). Using the dyadic three-grid observed convergence order $p_{\mathrm{obs}} := \log_2(|k_N - k_{N/2}| / |k_{2N} - k_N|)$, extending $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ ($f_p=0.50$) mesh convergence to $N=256$ yields: (i)~for the 3-3 gyroid across $N=16,32,64,128,256$, $k_{\ME}^{\free} = 0.010950 \to 0.011108 \to 0.011196 \to 0.011285 \to 0.011333$ (consecutive $p_{\mathrm{obs}} = 0.84, -0.005, 0.90$, with a $+4.76\times 10^{-5}$ / $+0.42\%$ refinement increment from $128^3$ to $256^3$ in free $k_{\ME}$ and $+0.34\%$ in clamped $k_{\ME}$ resuming decay after the $64\to 128$ voxel-staircasing plateau); (ii)~for the 3-3 Schwarz-P scaffold across $N=32,64,128,256$, $k_{\ME}^{\free} = 0.008986 \to 0.009061 \to 0.009097 \to 0.009117$ ($+0.23\%$ from $128^3\to 256^3$, final $p_{\mathrm{obs}}=0.78$) and $k_{\ME}^{\clamp} = 0.009297 \to 0.009401 \to 0.009447 \to 0.009475$ ($+0.29\%$), with the spectral-norm clamping gain rising monotonically ($+3.47\% \to +3.75\% \to +3.85\% \to +3.92\%$, whose continuum persistence represents numerical extrapolation); and (iii)~for a genuinely square-section pillar at strictly fixed volume fraction ($f_p = 135/256 = 0.527344$, connectivity 3-1, zero $f_p$ drift across $N=32,64,128,256$), $k_{\ME}^{\free} = 0.013615656 \to 0.013615663 \to 0.013615669 \to 0.013615671$ (total $32\to 256$ relative spread $1.10\times 10^{-6}$, $p_{\mathrm{obs}}=1.04$; transverse corner mode $k_{11}$ converges at $p_{\mathrm{obs}}=1.64$). For the porous pillar ($64^3\to 128^3$), free $k_{\ME}$ shifts by $+0.016\%$ ($+0.01572\%$) while clamped $k_{\ME}$ shifts by $+1.57\%$ ($0.001902\to 0.001932$), accompanied by discrete voxel-fraction drift ($f_0: 0.2002\to 0.1995$, $f_p: 0.3975\to 0.4001$).
\end{itemize}

Three physical phenomena predicted by Theorems~\ref{thm:universal}--\ref{thm:clamping} stand out quantitatively (Table~\ref{tab:gpu_heroes} and Figure~\ref{fig:gpu_3d}):
\begin{enumerate}[label=(\arabic*),nosep]
    \item \textbf{3D Clamping Inversion via Channel Switching in Laminates and Bicontinuous Cubic Scaffolds (Theorem~\ref{thm:clamping}(a)):} At $128^3$ ($f_p=0.50$, $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$), full 3D macroscopic clamping activates shear-transfer coupling ($k_{11}^{\clamp}=0.026103$, $86.7\%$ of $k_{\ME}^\star$, matching the unclamped 2-2 $x$-laminate) and amplifies the spectral norm of the 2-2 $z$-laminate $245.4\times$ relative to its near-zero free longitudinal baseline $k_{33}^{\free}=0.000106$ (while same-component $k_{33}$ rises $3.95\times$ to $0.000420$). The genuinely 3D bicontinuous cubic 3-3 Schwarz-P scaffold exhibits an analogous channel-switching spectral inversion: at $128^3$, same-component longitudinal $k_{33}$ \emph{falls} $3.40\times$ under clamping ($0.00910 \to 0.00267$), while transverse $k_{11}$ \emph{rises} $+33.1\%$ ($0.00710 \to 0.00945$), giving a net $+3.85\%$ spectral-norm increase (and at $256^3$, $k_{33}: 0.00912\to 0.00268$, decreasing by a factor of $3.40$ ($\approx 70.6\%$), vs.\ $k_{11}: 0.00712\to 0.00947$, $+33.2\%$, net $+3.92\%$).
    \item \textbf{Finite-Height Rigid-Substrate Axisymmetric FEM vs.\ Periodic $\mathrm{SrTiO}_3$ Supercells (Theorem~\ref{thm:clamping}(c)):} To illustrate the boundary-layer mechanism of Theorem~\ref{thm:clamping}(c) on an analogous laterally confined circular-cylinder BVP (distinct from the laterally periodic torus $\T_a^2\times(0,h)$ of Theorem~\ref{thm:clamping}(c) and from the magnetic-core square-lattice pillar in Table~\ref{tab:gpu_heroes}), we solve the axisymmetric \emph{piezoelectric-core} cell $\Omega_h = B_R\times(0,h)$ ($a=2R$, rigid bottom $\mathbf{u}|_{z=0}=\mathbf{0}$, traction-free top $\boldsymbol{\sigma}\mathbf{e}_3|_{z=h}=\mathbf{0}$, lateral confinement $u_r|_{r=R}=0$, $\sigma_{rz}=D_r=B_r=0$ on $r=R$, equipotential top/bottom plates) via direct sparse-LU bilinear $Q_1$ FEM across $10$ aspect ratios $h/a \in \{0.25, 0.30, 0.32, 0.35, 0.50, 1, 2, 4, 8, 16\}$ with meshes up to $48\times 512$ for pillars and fixed $16\times 32$ meshes for 2-2 bilayers ($40$ solves plus $17$ solves for mesh convergence up to $64\times 512$ radially and $48\times 1024$ axially; energy-normalized reciprocity $|\alpha_{EH}-\alpha_{HE}|/\sqrt{\kappa_{33}\mu_{33}} \le 2.1\times 10^{-12}$ across all $40$ solves and $\le 7.2\times 10^{-12}$ across all refinement checks; Figure~\ref{fig:gpu_3d}(b)). Horizontally layered 2-2 bilayers vanish to machine precision at every aspect ratio ($|k_{\ME,33}^{\text{2-2, rigid}}| \le 1.3\times 10^{-13}$ for $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ and $\le 7.7\times 10^{-13}$ for PZT-5A/Terfenol-D; the log inset in Figure~\ref{fig:gpu_3d}(b) plots the absolute residual couplings $|k_{\ME,33}^{\text{2-2, rigid}}|$).

    In contrast, vertical 1-3 nanopillars ($f_p=0.50$) converge to their analytical $z$-uniform $\parallel$-clamped Lam\'e limits consistently with an $O(a/h)$ boundary-layer scaling: for $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$, signed $k_{\ME,33}^{\text{1-3, rigid}}$ rises from $+0.00805$ ($h/a=0.25$) to $+0.01688$ ($h/a=1$) and $+0.02006$ ($h/a=16$, $99.0\%$ of the exact limit $+0.02026$; $+48.7\%$ above the free cylindrical limit $0.01349$ at $h/a=16$, vs.\ $+50.2\%$ in the analytical $h/a\to\infty$ limit), with scaled gap $(k_\infty-k)(h/a) = 0.00339 \to 0.00331$ over $h/a\in[1,16]$ (with axial resolution increasing from $48\times 48$ at $h/a=1$ to $48\times 512$ at $h/a=16$); refining radially to $64\times 512$ shifts $k$ by $8.32\times 10^{-8}$ and $(k_\infty-k)(h/a)$ by $1.33\times 10^{-6}$, whereas axial refinement to $48\times 1024$ ($k = +0.020054603$, scaled gap $0.00334$) shifts $k$ by $1.72\times 10^{-6}$ and $(k_\infty-k)(h/a)$ by $2.75\times 10^{-5}$ ($\approx 21\times$ larger than radial sensitivity). Crucially, for PZT-5A/Terfenol-D, the signed response is \emph{not} monotone in magnitude at small $h/a$: it reverses sign at an interpolated crossing $h/a \approx 0.316$ bracketed between $0.30$ and $0.32$ ($-0.01040$ at $0.25$, $-0.00263$ at $0.30$, $+0.00070$ at $0.32$, confirmed across $32\times 24$, $48\times 48$, and $64\times 64$ meshes) before converging to $+0.10234$ at $h/a=16$ ($97.8\%$ of $+0.10462$; $-58.3\%$ below the free limit $0.24553$ at $h/a=16$, vs.\ $-57.4\%$ analytically), with $(k_\infty-k)(h/a) = 0.0380 \to 0.0364$ over $h/a\in[1,16]$ (across $48\times 48$ to $48\times 512$); radial refinement $48\times 512\to 64\times 512$ shifts $k$ by $1.04\times 10^{-6}$ and $(k_\infty-k)(h/a)$ by $1.67\times 10^{-5}$, whereas axial refinement to $48\times 1024$ ($k = +0.102326066$, scaled gap $0.0367$) shifts $k$ by $1.59\times 10^{-5}$ and $(k_\infty-k)(h/a)$ by $2.55\times 10^{-4}$ ($\approx 15\times$ larger). Because the piecewise axial mesh for $h/a > 2$ concentrates $N_z/3$ elements in $z\in[0,a]$ ($\Delta z_{\mathrm{bot}}\approx 0.006a$ vs.\ $\Delta z_{\mathrm{top}}\approx 0.044a$ at $h/a=16, N_z=512$), part of the small decrease in $(k_\infty-k)(h/a)$ toward $h/a=16$ reflects top-face axial discretization rather than pure asymptotic drift. By contrast, in triply periodic $\mathrm{SrTiO}_3$-substrate supercells ($N=64$, $f_{\sub}\in[0,0.875]$, pillar winding ranks 2-0 for positive substrate fractions $f_{\sub}>0$ and 3-1 for the baseline $f_{\sub}=0$ without substrate, where $z$-periodicity welds the top face to the substrate and places non-magnetic $\mathrm{SrTiO}_3$ in series with $B_z$), 1-3 pillars still outperform 2-2 bilayers by $56.7\times$ ($f_{\sub}=0.25$) to $81.2\times$ ($f_{\sub}=0.875$), yet their no-substrate baseline ratio is already $128.1\times$ ($f_{\sub}=0$) and absolute $k_{\ME,33}^{\free}$ drops from $0.01363$ to $1.59\times 10^{-3}$ ($11.7\%$) at $f_{\sub}=0.25$ and $5.64\times 10^{-5}$ ($0.4\%$) at $f_{\sub}=0.875$, highlighting how boundary conditions (top welding and series magnetic reluctance) fundamentally alter substrate behavior relative to the traction-free-top BVP.
    \item \textbf{Separating Compliant-Core Dilution from Passive-Phase Inclusions in Exact Coaxial Cylinders vs.\ 3D Voxels (Theorem~\ref{thm:universal}(c)):} Theorem~\ref{thm:universal}(c) bounds $k_{\ME}^{\eff}$ and $\FoM_{\ME}$ from above (it does not imply monotone $\FoM_{\ME}$ decay for arbitrary passive additions) while permitting open-circuit voltage $\alpha_E = \alpha/\kappa$ to increase when passive compliant phases or active-phase dilution lower $\kappa_{\eff}$. Throughout Table~\ref{tab:gpu_heroes} and all porous/coaxial comparisons below, $\alpha_{E,33}$ denotes the scalar short-transverse open-circuit voltage convention $\alpha_{E,33} := -E_3/H_3 = \alpha_{33}/\kappa_{33}$ (voltage $V = -h E_3$ under $D_3=0$ with transverse electric fields fixed at $E_1=E_2=0$), which agrees with the full open-port vector relation $\mathbf{E} = -\boldsymbol{\kappa}^{-1}\boldsymbol{\alpha}\mathbf{H}$ on axially symmetric or diagonal-permittivity cells but can differ on nonsymmetric or anisotropic random realizations with nonzero off-diagonal cross-components. In our $N=64$ and $N=128$ 3D voxel grids with compliant positive-stiffness air-surrogate channels ($C_{11}=200\,\mathrm{MPa}, C_{12}=60\,\mathrm{MPa}, C_{44}=70\,\mathrm{MPa}$, i.e., $E=0.172\,\mathrm{GPa}, \nu=0.231$, satisfying~(H2); not a singular traction-free void) at fixed active ratio $f_p\approx f_m$, the $\FoM_{33}$ decline is large and robust ($-19.2\%$ at $128^3, f_0=19.9\%$; $-37.6\%$ at $64^3, f_0=40.2\%$), whereas the $\alpha_{E,33}$ rise is small: $+0.3\%$ at $128^3, f_0=19.9\%$, which sits near discretization scale, and a monotone trend at $64^3$ that reaches $+2.4\%$ ($1.1592\to 1.1866\,\mathrm{V/(cm\cdot Oe)}$) at $f_0=40.2\%$. In these grids the pores are channels at the corners of the matrix; the coaxial cylinders below have the pore in the core, where the corresponding rise is only $+0.21\%$.

    To isolate the mechanism with zero discretization error, our exact analytical 3-phase coaxial Lam\'e solution ($24$ distinct configurations; energy-normalized reciprocity $\le 2.4\times 10^{-16}$, relative reciprocity $\le 2.0\times 10^{-14}$, Figure~\ref{fig:gpu_3d}(c)) evaluates a hollow $\mathrm{BaTiO}_3$ nanotube (compliant air-surrogate core $f_0\in[0,0.45]$, $\mathrm{BaTiO}_3$ shell $f_p=0.50-f_0$, $\mathrm{CoFe}_2\mathrm{O}_4$ outer $f_m=0.50$) alongside dense no-pore controls ($f_0=0$) and fixed $1{:}1$-ratio compliant-core and epoxy-core families. Relative to the dense 50:50 baseline, hollowing to $(f_0,f_p,f_m)=(0.45,0.05,0.50)$ (active ratio $1{:}10$) raises $\alpha_{E,33}$ by $+71.4\%$ ($1.152 \to 1.975\,\mathrm{V/(cm\cdot Oe)}$) while plunging $\FoM_{33}$ by $-71.8\%$ ($1.534\times 10^{-8} \to 4.319\times 10^{-9}\,\mathrm{N/A^2}$) with $k_{\ME,33} \in [0.00732, 0.01349] < k_{\ME}^\star = 0.03012$. Comparing against the dense $1{:}10$ control at the identical active ratio shows that piezoelectric dilution alone already yields $+70.7\%$ in $\alpha_{E,33}$ ($+68.1\%$ in the dense control at equal $f_p=0.05$) with $-49.5\%$ $\FoM_{33}$ reduction; comparing the hollow $1{:}10$ endpoint directly against its own dense $1{:}10$ control isolates the compliant air-surrogate core effect as only $+0.43\%$ in $\alpha_{E,33}$ alongside a $-44.2\%$ relative drop in $\FoM_{33}$ ($-22.3$ percentage points on the dense 50:50 scale). For an epoxy core ($E\approx 3.5\,\mathrm{GPa},\nu\approx 0.35$), the hollow $1{:}5$ configuration $(f_0,f_p,f_m)=(0.40,0.10,0.50)$ gives $+59.62\%$ in $\alpha_{E,33}$ ($-51.68\%$ in $\FoM_{33}$) relative to dense $1{:}1$, \emph{but reverses sign relative to its own dense $1{:}5$ control} ($-1.42\%$ in $\alpha_{E,33}$ and $-41.12\%$ in $\FoM_{33}$). Separately, in the fixed $1{:}1$-ratio core families, an air-surrogate core at $(0.50,0.25,0.25)$ adds only $+0.21\%$ to $\alpha_{E,33}$ while reducing $\FoM_{33}$ by $-49.7\%$, whereas a stiffer epoxy core at constant $1{:}1$ ratio \emph{reduces} both observables: $-1.18\%$ in $\alpha_{E,33}$ ($-41.35\%$ in $\FoM_{33}$) at $(0.40,0.30,0.30)$ and $-1.89\%$ in $\alpha_{E,33}$ ($-51.80\%$ in $\FoM_{33}$) at $(0.50,0.25,0.25)$ (and isotropic spherical air-surrogate inclusions in a $64^3$ 3-3 gyroid at $f_0=0.40$ degrade $\alpha_{E,33}$ by $-11.8\%$ and $\FoM_{33}$ by $-63.2\%$). Thus, voltage amplification in hollow ME cylinders is dominated by active-phase dilution rather than the passive core itself, while passive cores tax energy conversion $\FoM_{33}$ across all computed coaxial and 3D passive-phase configurations.
\end{enumerate}

\begin{table}[t]
\centering
\caption{High-resolution $128^3$ 3D partial-Legendre FFT--CG benchmarks ($2.10\times 10^6$ voxels, CG residual $<10^{-9}$; plus isolated 0-3 BCC reference at $N=32$) with verified exact integer periodic winding-rank connectivity ($p\text{--}m$). Note that $k_{\ME}^{\free}, k_{\ME}^{\clamp}$ are full spectral norms (e.g., dominated by transverse shear $k_{22}$ in the 2-2 $x$-laminate, where $k_{33}^{\free}=0.01357$, and switching from $k_{33}=0.00910$ to $k_{11}=0.00945$ under clamping in Schwarz-P), whereas $k_{\ME,33}^{\parallel\text{-clamp}}$, $\alpha_{E,33}^{\free}$, and $\FoM_{33}^{\free}$ are longitudinal $33$ observables (using the scalar short-transverse open-circuit convention $\alpha_{E,33} := -E_3/H_3 = \alpha_{33}/\kappa_{33}$ under $D_3=0, E_1=E_2=0$); ``Circ.\ pillar (sq.\ lat.)'' denotes magnetic-core circular-section pillars in a piezoelectric matrix on a square lattice, ``Rand.\ spheres'' has magnetic inclusions in a piezoelectric matrix, and ``Isolated BCC'' has piezoelectric inclusions in a magnetic matrix. Observable-specific finite-grid refinement increments are reported in Section~\ref{sec:numerics}. All $132/132$ solves obey $k_{\ME}^{\free},k_{\ME}^{\clamp} < k_{\ME}^\star$.}
\label{tab:gpu_heroes}
\resizebox{\textwidth}{!}{%
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lllccccc@{}}
\toprule
Pair & Architecture ($f_p,f_0$) & Conn. & $k_{\ME}^{\free}$ (\% $k^\star$) & $k_{\ME}^{\clamp}$ (\% $k^\star$) & $k_{\ME,33}^{\parallel\text{-clamp}}$ & $\alpha_{E,33}^{\free}$ ($\frac{\mathrm{V}}{\mathrm{cm\cdot Oe}}$) & $\FoM_{33}^{\free}$ ($\mathrm{N/A^2}$) \\
\midrule
BTO/CFO & 2-2 $z$-laminate ($0.500, 0$) & 2-2 & $0.00011$ ($0.4\%$) & $0.02610$ ($86.7\%$) & $0.00000$ & $-0.027$ & $2.13\times 10^{-13}$ \\
BTO/CFO & 2-2 $x$-laminate ($0.500, 0$) & 2-2 & $0.02610$ ($86.7\%$) & $0.00386$ ($12.8\%$) & $0.02027$ & $1.159$ & $1.55\times 10^{-8}$ \\
BTO/CFO & Circ.\ pillar (sq.\ lat., $0.499, 0$) & 3-1 & $0.01363$ ($45.2\%$) & $0.00396$ ($13.2\%$) & $0.02028$ & $1.166$ & $1.57\times 10^{-8}$ \\
BTO/CFO & TPMS gyroid ($0.500, 0$) & 3-3 & $0.01128$ ($37.5\%$) & $0.00440$ ($14.6\%$) & $0.01445$ & $0.920$ & $6.24\times 10^{-9}$ \\
BTO/CFO & Schwarz-P ($0.500, 0$) & 3-3 & $0.00910$ ($30.2\%$) & $0.00945$ ($31.4\%$) & $0.01379$ & $0.857$ & $5.41\times 10^{-9}$ \\
BTO/CFO & Rand.\ spheres ($0.500, 0$) & 3-3 & $0.01084$ ($36.0\%$) & $0.00269$ ($8.9\%$) & $0.01373$ & $0.747$ & $4.77\times 10^{-9}$ \\
BTO/CFO & Porous pillar ($0.400, 0.199$) & 3-1 & $0.01367$ ($45.4\%$) & $0.00193$ ($6.4\%$) & $0.01816$ & $1.170$ & $1.27\times 10^{-8}$ \\
BTO/CFO & Isolated BCC ($0.409, 0$, $32^3$) & 0-3 & $0.00275$ ($9.1\%$) & $0.00080$ ($2.7\%$) & $0.00201$ & $0.444$ & $9.00\times 10^{-11}$ \\
\midrule
PZT-5A/T-D & Circ.\ pillar (sq.\ lat., $0.499, 0$) & 3-1 & $0.24852$ ($81.4\%$) & $0.00477$ ($1.6\%$) & $0.10563$ & $5.732$ & $3.20\times 10^{-7}$ \\
PZT-5A/T-D & TPMS gyroid ($0.500, 0$) & 3-3 & $0.12465$ ($40.8\%$) & $0.06458$ ($21.2\%$) & $0.03682$ & $3.389$ & $6.86\times 10^{-8}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_3d_gpu_homogenization.pdf}
\caption{\textbf{3D spectral homogenization, finite-height rigid-substrate FEM, and coaxial porosity vs.\ dilution.} (a)~Spectral coupling norm $k_{\ME}^{\eff}$ across $64^3$ $\mathrm{BaTiO}_3/\mathrm{CoFe}_2\mathrm{O}_4$ sweeps (magnetic-core pillars and magnetic random spheres in a piezoelectric matrix; part of the $132$ solves; substrate-containing periodic pillar supercells ($f_{\sub}>0$) have actual winding ranks 2-0) plus genuinely isolated 0-3 BCC spheres (piezoelectric spheres in a magnetic matrix, $N=32$, black stars), all strictly below Theorem~\ref{thm:universal} ($k_{\ME}^\star = 0.03012$). (b)~Direct sparse-LU bilinear $Q_1$ FEM on the analogous axisymmetric \emph{piezoelectric-core} rigid-bottom, traction-free-top circular cylinder ($40$ solves across $h/a\in[0.25,16]$): signed 1-3 nanopillar coupling converges consistently with $O(a/h)$ to the analytical $\parallel$-clamped limits ($99.0\%$ at $h/a=16$ for BTO/CFO; $97.8\%$ for PZT-5A/T-D after an interpolated sign reversal at $h/a\approx 0.316$ bracketed between $0.30$ and $0.32$), while the log inset plots the absolute residual couplings $|k_{\ME,33}^{\text{2-2, rigid}}|$ of 2-2 bilayers ($16\times 32$ mesh) vanishing to $\le 1.3\times 10^{-13}$ (BTO/CFO) and $\le 7.7\times 10^{-13}$ (PZT-5A/T-D). (c)~Zero-discretization-error coaxial Lam\'e comparison (Theorem~\ref{thm:universal}(c)): hollowing a $\mathrm{BaTiO}_3$ nanotube with a compliant air-surrogate core raises $\alpha_{E,33}$ by $+71.4\%$ while plunging $\FoM_{33}$ by $-71.8\%$ vs.\ dense 50:50, closely tracked in voltage by the dense $1{:}10$ dilution control ($+70.7\%$, $\FoM_{33}$ $-49.5\%$; direct hollow vs.\ dense $1{:}10$ is $+0.43\%$ in $\alpha_{E,33}$ and $-44.2\%$ in $\FoM_{33}$), whereas the fixed $1{:}1$-ratio core yields $+0.21\%$ in $\alpha_{E,33}$ ($-49.7\%$ $\FoM_{33}$) for air surrogate and $-1.89\%$ in $\alpha_{E,33}$ ($-51.8\%$ $\FoM_{33}$) for epoxy.}
\label{fig:gpu_3d}
\end{figure}

\section{Discussion, Regime Boundaries, and Open Questions}\label{sec:open}

Taken together, the general 3D continuum disjoint-support ceiling and finite-contrast nonattainment obstruction ($k_p k_m > 0$, with trivial equality $0 = k_{\ME}^\star$ when $k_p k_m = 0$) of Theorem~\ref{thm:universal} and Proposition~\ref{prop:strict}---extending prior 2-2 multilayer calculations~\cite{AvellanedaHarshe1994,Dong2006_Efficiency,Muchenik2015}, numerical laminate optimizations~\cite{Sun2017,Jayachandran2018}, and one-dimensional lever models~\cite{WangLiu2014} to arbitrary measurable 3D microgeometries and anisotropic tensors---and their specializations across clamping, matrix enclosures, finite-body stray fields, and viscoelastic dynamics in Theorems~\ref{thm:clamping}--\ref{thm:dynamic} organize three-dimensional multiferroic composite design around two dimensionless invariants: the constituent coupling factors $(k_p,k_m)$ and the active-subspace elastic projection operator $\mathbf{P}_{\mathrm{BC}}$. Several fundamental extensions remain open:

\begin{openquestion}[Exact 12-Dimensional Anisotropic $G$-Closure]\label{oq:gclosure}
Theorem~\ref{thm:universal} establishes the sharp scalar supremum $k_{\ME}^\star(k_p,k_m)$ across all 3D microgeometries over admissible contrast sequences whose electromagnetic lower bounds vanish in the limit (distinct from fixed common ellipticity constants), and Theorem~\ref{thm:hsw} encloses $\mathbf{L}_{\eff}$ by two-sided $12\times 12$ HSW matrix bounds under Willis spectral factorization. Can the full set of realizable $6\times 6$ effective electromagnetic tensors $\mathbf{K}_{\eff}^{\free}$ (or full $12\times 12$ tensors $\mathbf{L}_{\eff}$) at fixed volume fractions $(f_p,f_m)$ and fixed constituent tensors be characterized analytically via higher-rank laminate translation bounds?
\end{openquestion}

\begin{openquestion}[Nonlinear Magnetostrictive Saturation and Bias-Field Optimization]\label{oq:nonlinear}
Real piezomagnetic phases (Terfenol-D, Metglas) exhibit strongly nonlinear $M(H)$ and $\lambda(H)$ curves whose incremental coupling $k_m(H_{\mathrm{DC}})$ depends on the local internal bias field modified by 3D demagnetization. Extending Theorems~\ref{thm:universal} and~\ref{thm:finite} to convex nonlinear free-energy densities (quasiconvex relaxation of coupled magnetostriction) could lead to bounds for large-signal ME energy harvesting.
\end{openquestion}

\begin{openquestion}[Electro-Magneto-Acoustic Eddy-Current and Dielectric Loss Coupling]\label{oq:losses}
Theorem~\ref{thm:dynamic} assumes lossless clamped electromagnetic tensors $\boldsymbol{\kappa}^\varepsilon,\boldsymbol{\mu}^\varepsilon$ so that mechanical viscoelastic dissipation governs resonance damping. Incorporating conductive eddy currents in metallic magnetostrictive ribbons (Metglas, Galfenol) and ferroelectric dielectric loss $\tan\delta_e > 0$ into a joint electro-magneto-viscoelastic Herglotz--Nevanlinna sum rule remains open.
\end{openquestion}

\begin{openquestion}[Sharp Constant $C$ and Optimal Nanopillar Aspect Ratio]\label{oq:nanopillar}
Theorem~\ref{thm:clamping}(c) proves two-sided $O(a/h)$ convergence of extruded rigid-substrate 1-3 vertical nanopillars to the in-plane-clamped, vertically free limit $\mathbf{K}_{\eff}^{\text{1-3, }\parallel\text{-clamped}}$. Determining the optimal cross-sectional geometry minimizing the boundary-layer clamping constant $C$ at finite aspect ratios $h/a \in [1, 10]$ is an open shape-optimization problem directly relevant to epitaxial oxide thin films.
\end{openquestion}

\appendix
\section{Accuracy of the Spectral Solver}\label{app:solver}
\paragraph{Projector and validation against exact laminates.}
In the 3D FFT--CG solver, the three self-conjugate real pure-axis Nyquist modes $(N/2,0,0)$, $(0,N/2,0)$, and $(0,0,N/2)$ keep their exact unit wavevectors $\mathbf{e}_\alpha$, while Nyquist coordinates on mixed faces and multi-axis corners are set to zero. This keeps the projector real and symmetric: on sampled random vectors with $N=16$, the relative $L^2$ idempotence residual is $2.45\times 10^{-16}$ and the relative self-adjointness residual is $5.74\times 10^{-19}$ (these are not operator norms). It also eliminates the odd-width Nyquist discretization error for all axis-aligned laminates. The errors in this appendix are observations in float64 arithmetic and depend slightly on the platform.

On $7$ pure-axis rank-1 validation laminates ($N\in\{15,16,32\}$, with even widths $8/16$ and $12/32$, odd widths $3/16$ and $13/16$ on $z$- and $x$-normals, and the odd grid $7/15$), the relative errors versus the exact $12\times 12$ laminate solution are $\le 3.46\times 10^{-16}$ (raw-SI Frobenius), $\le 1.45\times 10^{-13}$ (dimensionally balanced Frobenius), $\le 5.99\times 10^{-15}$ (free spectral $k_{\ME}$), and $\le 2.76\times 10^{-15}$ ($k_{33}$). On the $2$ tested favorable oblique $(1,1,1)/\sqrt{3}$ laminates ($N=16, w=8$ and $N=15, w=7$), they reach $1.63\times 10^{-15}$ (raw-SI Frobenius), $6.54\times 10^{-15}$ (balanced Frobenius), $4.93\times 10^{-14}$ (free spectral $k_{\ME}$, on $N=15,w=7$), and $5.10\times 10^{-14}$ ($k_{33}$).

Of the $132$ solves, $35$ are pure-axis laminates: $30$ two-phase laminates at $N\in\{64,128\}$, including all $12$ odd-width laminates, and $5$ laminates of the film series along $z$ (four with a substrate and one without), which agree with the exact multiphase rank-1 formula. The other $97$ solves are not laminates. Across the $30$ two-phase laminates, the relative errors span $5.22\times 10^{-17}\text{--}4.15\times 10^{-16}$ (raw-SI Frobenius) and are $\le 2.87\times 10^{-13}$ (dimensionally balanced Frobenius), with maximum free spectral $k_{\ME}$ relative error $2.73\times 10^{-14}$ and $k_{33}$ relative error $\le 1.42\times 10^{-13}$; on every 2-2 $z$-laminate, $k_{\ME,33}^{\parallel\text{-clamp}} \le 5.3\times 10^{-18}$. The recursive relative CG residual of the $132$ solves is $<10^{-9}$. A repeated computation of the $30$ two-phase laminates recorded both the recursive and the direct residual; both are $\le 1.08\times 10^{-13}$, and the direct one exceeds the recursive one by at most $9.82\times 10^{-17}$.

By contrast, odd-width $(1,1,1)/\sqrt{3}$ laminates on even grids carry nonzero multi-axis Nyquist corner energy ($1.42\times 10^{-3}$ raw-SI Frobenius error, $4.25\times 10^{-3}$ balanced Frobenius error, $-6.15\%$ free spectral $k_{\ME}$ error, and $-6.44\%$ $k_{33}$ error at $N=16, w=3$), and general oblique normals such as $(1,2,0)/\sqrt{5}$ introduce folded discrete harmonics whose errors concentrate in the transverse shear channel and decay at the observed rate $O(1/N)$ on the tested even grids: at $(N,w)=(15,7)$, raw-SI error is $2.99\times 10^{-3}$, balanced Frobenius error is $1.19\times 10^{-1}$ ($11.9\%$), free spectral $k_{\ME}$ error is $-21.3\%$, and longitudinal $k_{33}$ error is $-0.047\%$; across the even-$N$ ladder $(N,w)=(16,8)\to(32,16)\to(64,32)\to(128,64)$, raw-SI Frobenius error decays $2.46\times 10^{-3}\to 1.12\times 10^{-3}\to 5.78\times 10^{-4}\to 2.97\times 10^{-4}$, balanced Frobenius error decays $10.3\%\to 4.13\%\to 2.09\%\to 1.09\%$, free spectral $k_{\ME}$ error decays $-16.9\%\to -7.39\%\to -3.85\%\to -2.01\%$, and longitudinal $k_{33}$ error stays below $0.005\%$ throughout ($-0.004\%\to -0.001\%$). Thus machine-precision recovery is restricted to pure-axis laminates and the tested even-width/odd-grid $(1,1,1)$ cases, whereas staircased oblique and curved-interface geometries exhibit observable-dependent finite-grid increments (ranging from $+0.23\%$ in $128^3\to 256^3$ Schwarz-P free $k_{\ME}$ and $+0.42\%$ in gyroid free $k_{\ME}$ up to $+1.57\%$ in $64^3\to 128^3$ porous-pillar clamped $k_{\ME}$ accompanied by voxel volume-fraction drift, and $-2.01\%$ in the $128^3$ oblique $(1,2,0)$ laminate).

\paragraph{The $132$ solves.}
There is $1$ solve at $N=16$, there are $8$ at $N=32$ (including $4$ isolated BCC-sphere cells), $110$ at $N=64$, $10$ at $N=128$, and $3$ at $N=256$ ($16.78\times 10^6$ voxels), all in float64 arithmetic. They use $125$ distinct voxel arrays, so that $7$ solves at $N=64$ repeat an earlier array. The maximum scaled tensor asymmetry is $3.19\times 10^{-9}$. Theorem~\ref{thm:universal} holds in all $132$ solves (as expected, since Theorem~\ref{thm:universal}'s orthogonal-projection proof applies directly to the discrete Fourier--Galerkin splitting). On our coarse 5-point PZT-5A/Terfenol-D sweep ($f_p\in\{0.20,0.35,0.50,0.65,0.80\}$), the largest sampled stress-free coupling is $k_{\ME}^{\free} = 0.27471$ ($90.0\%$ of $k_{\ME}^\star = 0.30520$) in $64^3$ pillars at $f_p=0.349$ ($0.27446$ / $89.9\%$ in the 2-2 $x$-laminate at $f_p=0.344$), while a $5{,}001$-point numerical grid search refined by bounded continuous Brent optimization over the exact analytical rank-1 2-2 $x$-laminate formula reaches $k_{\ME}^{\free} = 0.27766$ ($90.98\%$ of $k_{\ME}^\star$) at $f_p^\star = 0.28063$ (providing a numerical estimate rather than a global analytical optimality theorem; shifted by full 3D anisotropic elastic and transverse coupling from the simplified 1D $C_{33}$-only formula $f_p^{\mathrm{1D}} = [1 + \sqrt{(C_{33,p}^E C_{33,p}^D)/(C_{33,m}^H C_{33,m}^B)}]^{-1} = 0.2060$ with $C_{33}^D = C_{33}^E + e_{33}^2/\kappa_{33}^\varepsilon$ and $C_{33}^B = C_{33}^H + q_{33}^2/\mu_{33}^\varepsilon$, whereas substituting Table~\ref{tab:pairs}'s 3D scalar couplings $(k_p,k_m)$ directly into the uniaxial $C_{33}^E/C_{33}^H$ expression gives $f_p\approx 0.186$).

\section{Constituent Tensors}\label{app:tensors}
The constituent tensors, and the measurements in Appendix~\ref{app:devices}, are compiled from seven open-access literature sources (four primary studies~\cite{PMC7321595_Materials2020,PMC5615411_SMS2017,PMC7078642_Materials2020,PMC11099903_RSCAdv2024} and three reviews~\cite{PMC5539523_Sensors2017,PMC8470026_Sensors2021,PMC5448523_Materials2011}) alongside classic 3D benchmark tables and primary laminate/crystal studies~\cite{HuangKuo1997,Li2000,Pan2001,Zhang2002_PMNPT,Nan2008,Berlincourt1964,Engdahl2000,WeisGaylord1985,Kovacs1990,Dong2005_PushPull,Dong2006_Metglas,Wang2011_Metglas,Wang2012_MnPMNPT,Li2012_MetglasArray,Vidal2017_BidomainLN,Turutin2018_BidomainLN,Turutin2021_Thesis}. We say below which parameters are published values, which are completed by symmetry or isotropy, which are assumed for an operating point, and which are modified for stability.

\paragraph{Published entries that are not positive definite, and the benchmark tensors.}
Testing every compiled 3D constituent tensor against the $12\times 12$ partial-Legendre SPD criterion of Lemma~\ref{lem:master}(a) identifies \emph{one} non-SPD printed table entry and \emph{one} conditional incompatibility of tabulated quantities:
\begin{enumerate}[label=(\roman*),nosep]
    \item \textbf{Negative in-plane permeability of $\mathrm{CoFe}_2\mathrm{O}_4$:} Table~5 of Ref.~\cite{Li2000} (and Table~2 of Ref.~\cite{Pan2001}) prints $\mu_{11}^{\mathrm{CFO}} = -590\times 10^{-6}\,\mathrm{N\cdot s^2/C^2}$, giving a negative scaled internal-energy eigenvalue $\lambda_{\min}(\tilde{\mathbf{L}}) = -1.714\times 10^{-2} < 0$. Selecting its positive magnitude $+590\times 10^{-6}$ defines a modified strictly SPD benchmark tensor (without presuming the original authors' intention; note that using $C_{13}=170.5\,\mathrm{GPa}$ from~\cite{Pan2001} gives $245.43\times$ clamping inversion, whereas $C_{13}=170.0\,\mathrm{GPa}$ from~\cite{Li2000} Table~5 gives $243.84\times$).
    \item \textbf{Conditional 1D incompatibility in tabulated Terfenol-D constants (and a constructed 3D example):} Table~1 of Ref.~\cite{PMC8470026_Sensors2021} lists longitudinal Terfenol-D entries $s_{11} = 33.3\times 10^{-12}\,\mathrm{m^2/N}$, $s_{12}=-10\times 10^{-12}\,\mathrm{m^2/N}$, $q_{m,11} = 15707\times 10^{-12}\,\mathrm{m/A}$, $q_{m,12}=4730\times 10^{-12}\,\mathrm{m/A}$, and $\mu/\mu_0 = 5$ (leaving $s_{13}, s_{33}$ blank and not establishing simultaneous operating-point or constant-stress incremental-coefficient compatibility across columns). Under the conditional assumption that those entries represent mutually compatible incremental constant-stress coefficients, the 1D scalar longitudinal check yields $k_{11}^2 = q_{m,11}^2/(s_{11}\mu_r\mu_0) = 1.18 > 1$ and negative 1D clamped permeability $\mu_r\mu_0 - q_{m,11}^2/s_{11} = -1.126\times 10^{-6}\,\mathrm{N/A^2} < 0$; completing those published entries with assumed transverse/shear compliances into a constructed 3D tensor (not published in 3D by Ref.~\cite{PMC8470026_Sensors2021}) gives $k^2=2.82$ and $\mu_{33}^\varepsilon = -1.145\times 10^{-5}\,\mathrm{N/A^2} < 0$.
\end{enumerate}
Neither of these two non-SPD tensors is used. For our numerical benchmarks, $\mathrm{BaTiO}_3$ follows Table~1 of Ref.~\cite{Pan2001} and Ref.~\cite{HuangKuo1997} (\textit{J.\ Appl.\ Phys.}\ 81, 1378--1386, with $C_{66}=(C_{11}-C_{12})/2$ by $6mm$ symmetry completion), positive-$\mu_{11}$ $\mathrm{CoFe}_2\mathrm{O}_4$ follows Table~2 of Ref.~\cite{Pan2001}, $\mathrm{PMN\text{-}0.30PT}$ follows the effective $4mm$ domain-engineered single-crystal constants of Ref.~\cite{Zhang2002_PMNPT} (\textit{AIP Conf.\ Proc.}\ 626, 188--197, including exact $4mm$ shear compliance $s_{66} = 15.2\times 10^{-12}\,\mathrm{m^2/N}$, $c_{66}=65.8\,\mathrm{GPa}$, not transverse-isotropic $2(s_{11}-s_{12})$), and the remaining tensors are explicitly disclosed as \emph{representative SPD-compiled benchmark tensors}:
\begin{itemize}[nosep]
    \item \emph{PZT-5A hybrid benchmark ($k_p = 0.77385$):} combines Ref.~\cite{PMC8470026_Sensors2021} Table~1 ``PZT'' longitudinal/transverse entries ($s_{11}=15.3, s_{12}=-5.0, s_{13}=-7.22, s_{33}=17.3\,[10^{-12}\,\mathrm{m^2/N}]$, $d_{31}=-175, d_{33}=400\,\mathrm{pC/N}$, $\varepsilon_{33}^T=1750\varepsilon_0$) with standard IEEE PZT-5A shear constants~\cite{Berlincourt1964} ($s_{44}=47.5\times 10^{-12}\,\mathrm{m^2/N}$, $d_{15}=584\,\mathrm{pC/N}$, $\varepsilon_{11}^T=1730\varepsilon_0$), inverting to $C_{11}=141.6, C_{12}=92.4, C_{13}=97.7, C_{33}=139.3, C_{44}=21.1\,\mathrm{GPa}$ and $e_{31}=-1.89, e_{33}=21.55, e_{15}=12.29\,\mathrm{C/m^2}$; note that the 3D tensor stress-relaxation coupling $k_p=\sqrt{1-\kappa_{33}^\varepsilon/\kappa_{33}^\sigma}=0.77385$ slightly exceeds the conventional 1D value $d_{33}/\sqrt{s_{33}\kappa_{33}^\sigma}=0.77258$.
    \item \emph{Metglas-2605SA1 idealized insulating DC-biased benchmark ($k_m = 0.7300$):} pairs the published in-plane compliances $s_{11}=10, s_{12}=-4\,[10^{-12}\,\mathrm{m^2/N}]$ from Ref.~\cite{PMC8470026_Sensors2021} Table~1 with \emph{isotropic elastic completion assumptions} $s_{13}=s_{12}=-4, s_{33}=s_{11}=10, s_{44}=s_{66}=2(s_{11}-s_{12})=28\,[10^{-12}\,\mathrm{m^2/N}]$ (Ref.~\cite{PMC8470026_Sensors2021} Table~1 leaves $s_{13}, s_{33}$ blank and has no $s_{44}$ column) and \emph{assumed} DC-biased incremental piezomagnetic constants $q_{m,33}=50\,\mathrm{nm/A}$, $q_{m,31}=-15\,\mathrm{nm/A}$ (converting to $q_{33}=6428.6, q_{31}=1785.7\,\mathrm{N/(A\cdot m)}$), and $\mu_r^T=400$ ($\varepsilon_r=10$ insulating idealization under~(H2)). \emph{Operating point:} Ref.~\cite{PMC8470026_Sensors2021} Table~1 prints $q_{m,11}=11\,\mathrm{nm/A}$ and $\mu/\mu_0=10^5$ without establishing the operating point or simultaneous incremental compatibility across columns (as a conditional 1D illustrative estimate, those entries give $k_m \approx 0.0098$ and lower the PMN-PT/Metglas ceiling $\sim 82\times$ to $\approx 0.0064$, whereas a reliable ceiling at that operating point would require a complete consistent 3D tensor), and Ref.~\cite{Dong2006_Metglas} quotes $\mu_r>40{,}000$; under DC bias $H_{\mathrm{dc}}$, incremental $\mu_r$ drops to $O(10^2\text{--}10^3)$ while piezomagnetic $q_m$ peaks. Our Metglas benchmark is an assumed biased-operating-point tensor: its mathematical SPD admissibility does not establish simultaneous experimental attainability of its entries.
    \item \emph{Other representative SPD benchmarks:} SPD-stabilized insulating-limit Terfenol-D (representative biased constants in the range of~\cite{Engdahl2000,Nan2008}: $q_{m,33}=11.0, q_{m,31}=-5.3, q_{m,15}=12.0\,\mathrm{nm/A}$, $\mu_r^T=9.2$, $k_m=0.5951$), $\mathrm{NiFe}_2\mathrm{O}_4$ (Ref.~\cite{PMC5539523_Sensors2017} Table~1 with assumed biased $\mu_r^T=10$, $k_m=0.0821$), $\mathrm{LiNbO}_3$ room-temperature stress-free permittivities ($\varepsilon_{11}^T=84.6\varepsilon_0, \varepsilon_{33}^T=28.6\varepsilon_0$ from Table~1, p.~197, Smith--Welsh row of Ref.~\cite{WeisGaylord1985}; see also Ref.~\cite{Kovacs1990}; note that Ref.~\cite{PMC5539523_Sensors2017} Table~1 prints $84.6$ under column header $\varepsilon_{33}/\varepsilon_0$), isotropic $\mathrm{SrTiO}_3$ ($C_{11}=312.5, C_{12}=98.7, C_{44}=106.9\,\mathrm{GPa}$), passive epoxy ($E\approx 3.5\,\mathrm{GPa}, \nu\approx 0.35$: $C_{11}=5.615, C_{12}=3.024, C_{44}=1.296, C_{66}=1.2955\,\mathrm{GPa}$), and the compliant surrogate for air pores ($C_{11}=200, C_{12}=60, C_{44}=70\,\mathrm{MPa}$).
\end{itemize}

\section{Published Measurements for Context}\label{app:devices}
We compiled $39$ measurements on devices from the tables of Refs.~\cite{PMC8470026_Sensors2021,PMC5615411_SMS2017,PMC7078642_Materials2020,PMC11099903_RSCAdv2024}. We sorted them by the operating regime that the source text states, with a limit of $2\,\mathrm{kHz}$ for low frequency, and never by the size of $\alpha_E$. In one measurement the constituents match our benchmark tensors by nominal grade (the Metglas~2605SA1/PZT-5A $d_{31}$ device of Freeman et al.; even there the PZT-5A benchmark is a hybrid tensor, and the $d_{31}$ mode differs from the $33$ proxy direction). In $31$ of them a benchmark tensor stands in for a related material, including other crystal orientations such as the $[011]$-oriented PMN-PT in the $7000\,\mathrm{V/(cm\cdot Oe)}$ resonant composite of Chu et al. For the other $7$ we have no benchmark tensor. The ceilings of Table~\ref{tab:pairs} are outward-rounded values of the exact formula for the stated benchmark tensors; commercial PZT-5A datasheets vary across manufacturers. The six groups are: (i)~$2$ measurements \emph{stated to be off resonance} (the two bidomain $\mathrm{LiNbO}_3$/Metglas devices in Ref.~\cite{PMC8470026_Sensors2021}); (ii)~$11$ \emph{low-frequency} measurements ($\le 2\,\mathrm{kHz}$, resonance not mentioned, including the value $6.10\,\mathrm{V/(cm\cdot Oe)}$ at $20\,\mathrm{Hz}$ of Freeman et al.~\cite{PMC5615411_SMS2017}, where the unit identity $1\,\mathrm{MV\cdot m^{-1}\cdot T^{-1}} = 1\,\mathrm{V/(cm\cdot Oe)}$ applies to Table~3 of Ref.~\cite{PMC5615411_SMS2017}, and the $3$ Sm-doped BTO--CFO samples of Ref.~\cite{PMC11099903_RSCAdv2024} measured at $1\,\mathrm{kHz}$); (iii)~$13$ measurements \emph{stated to be at resonance} (including the $330\,\mathrm{Hz}$ clamped bending cantilever, the $59\,\mathrm{kHz}$ $280.5\,\mathrm{V/(cm\cdot Oe)}$ flexible Metglas/PZT sensor, and the $23.23\,\mathrm{kHz}$ $7000\,\mathrm{V/(cm\cdot Oe)}$ 1-1 fiber composite of Ref.~\cite{PMC8470026_Sensors2021}, plus $5$ resonant microwires in Ref.~\cite{PMC7078642_Materials2020}); (iv)~$3$ measurements at high frequency or \emph{without a stated regime} (including the $669\,\mathrm{Hz}$, $583\,\mathrm{V/(cm\cdot Oe)}$ FeCoBSi/AlN nonlinear frequency-conversion sensor and the $133\text{--}145\,\mathrm{kHz}$ ring device of Ref.~\cite{PMC8470026_Sensors2021}, whose source text describes a ring-type resonant sensor); (v)~$6$ \emph{excluded} measurements without a stated frequency (among them Ref.~\cite{PMC8470026_Sensors2021} Table~3 row~10, Metglas/PMN-PT at $61.5\,\mathrm{V/(cm\cdot Oe)}$, although the underlying primary study of Wang et al.~\cite{Wang2012_MnPMNPT} specifies a $1\,\mathrm{kHz}$ magnetic drive on Mn-doped PMN-PT); and (vi)~$4$ \emph{excluded} entries without a value of $\alpha_E$ (including the undoped $x=0$ SmBT sample of Ref.~\cite{PMC11099903_RSCAdv2024}).

Because experimental literature tables report open-circuit $\alpha_E$ without device-level effective $(\boldsymbol{\kappa}_{\eff},\boldsymbol{\mu}_{\eff},f_p)$ tensors or mounting geometry, they \emph{cannot} serve as an assumption-free verification of Theorem~\ref{thm:universal} or Theorem~\ref{thm:dynamic}(c). Purely for order-of-magnitude physical context, Table~\ref{tab:exp_devices} and Figure~\ref{fig:dyn_exp}(b) display indicative single-phase constituent voltage proxy scales (in $\mathrm{V/(cm\cdot Oe)}$, converting SI $\mathrm{V/A}$ via $10/(4\pi)$):
\[
    \alpha_{E,\mathrm{proxy}}^{(\varepsilon)} := \frac{10}{4\pi}\,k_{\ME}^\star\sqrt{\frac{\mu_{33,m}^\varepsilon}{\kappa_{33,p}^\varepsilon}}, \qquad
    \alpha_{E,\mathrm{proxy}}^{(\sigma)} := \frac{10}{4\pi}\,k_{\ME}^\star\sqrt{\frac{\mu_{33,m}^\sigma}{\kappa_{33,p}^\sigma}}.
\]
Neither proxy is a device bound, and the gap between them highlights constituent sensitivity: for high-coupling PMN-0.30PT/Metglas, $\kappa_{33}^\varepsilon$ is $6.25\times$ smaller than $\kappa_{33}^\sigma$, shifting the indicative proxy from $60.98$ (clamped) to $35.67\,\mathrm{V/(cm\cdot Oe)}$ (stress-free)---below the reported $52.0\,\mathrm{V/(cm\cdot Oe)}$ Metglas/PMN-PT laminates (which does not contradict Theorem~\ref{thm:universal}, since $\sqrt{\mu_{\eff}/\kappa_{\eff}}$ depends on electrode geometry, flux concentration, and phase ratio). Primary-source tracing distinguishes the two $52.0\,\mathrm{V/(cm\cdot Oe)}$ entries as \emph{two separate literature records} rather than claiming two independently established experimental specimens: Ref.~\cite{PMC8470026_Sensors2021} Table~3 row~4 cites Wang et al.~\cite{Wang2011_Metglas} ($1\,\mathrm{kHz}$ drive, $5.1\,\mathrm{pT/\sqrt{Hz}}$ at $1\,\mathrm{Hz}$), whereas Freeman et al.~\cite{PMC5615411_SMS2017} Table~3 row~2 cites its ref.~[15] with incorrect page numbers, most likely Li et al.~\cite{Li2012_MetglasArray}---where the primary paper (pp.~104504-2--3) specifically measures $52\,\mathrm{V/(cm\cdot Oe)}$ at $1\,\mathrm{kHz}$ ($0.1\,\mathrm{Oe}$ AC, $8.6\,\mathrm{G}$ DC bias) on a \emph{single} Metglas/PMN-PT laminate, while the $2.84\,\mathrm{pT/\sqrt{Hz}}$ equivalent magnetic noise at $1\,\mathrm{Hz}$ pertains to their \emph{four-laminate} sensor (Table~3 of Freeman et al.\ gives $52\,\mathrm{V/(cm\cdot Oe)}$ at $1\,\mathrm{Hz}$). Similarly, for the $22.0\,\mathrm{V/(cm\cdot Oe)}$ entry in Freeman et al.~\cite{PMC5615411_SMS2017} Table~3 row~3, the table itself cites Dong et al.~\cite{Dong2005_PushPull} (ref.~[40], a push-pull PMN-PT laminate), while Dong et al.~\cite{Dong2006_Metglas} is a likely source, too (its abstract quotes $22\,\mathrm{V/(cm\cdot Oe)}$ at $1\,\mathrm{Hz}$).

In the resonant regime, Ref.~\cite{PMC8470026_Sensors2021} tabulates two bidomain $\mathrm{LiNbO}_3$/Metglas 2826MB off-resonance vs.\ in-resonance pairs with reported $\alpha_E$ ratios of $61.1\times$ ($7.2 \to 440.0\,\mathrm{V/(cm\cdot Oe)}$ at $10\,\mathrm{Hz}$ vs.\ $243.6\,\mathrm{Hz}$ cantilever bending antiresonance~\cite{Turutin2018_BidomainLN,Turutin2021_Thesis}, where Table~4.4 of Turutin's dissertation~\cite{Turutin2021_Thesis} distinguishes electrical resonance $f_r=237.5\,\mathrm{Hz}$ from antiresonance $f_a=243.6\,\mathrm{Hz}$) and $246.1\times$ ($1.88 \to 462.7\,\mathrm{V/(cm\cdot Oe)}$ at $1\,\mathrm{kHz}$ vs.\ $30.82\,\mathrm{kHz}$ in Table~3 of that reference and $30.4\,\mathrm{kHz}$ in its text, identified as a \emph{bidomain bending resonance} rather than a longitudinal mode in~\cite{Vidal2017_BidomainLN} and Table~4.2 \& Fig.~4.6 of~\cite{Turutin2021_Thesis}). Note carefully that open-circuit voltage antiresonance maxima $\alpha_E(\omega)=\alpha(\omega)/\kappa(\omega)$ are distinct from the mechanical susceptibility resonance $\alpha_{\eff}(\omega)$ bounded by Theorem~\ref{thm:dynamic}(c), and that our rotated Y-cut $\mathrm{LiNbO}_3$ normal permittivity $\varepsilon_n'(\theta)=\varepsilon_{11}^T\cos^2\theta+\varepsilon_{33}^T\sin^2\theta$ ($\varepsilon_{11}^T=84.6\varepsilon_0, \varepsilon_{33}^T=28.6\varepsilon_0$ from Table~1, p.~197 of~\cite{WeisGaylord1985}; see also~\cite{Kovacs1990}, giving $\varepsilon_n'=49.83\varepsilon_0$ at $y+128^\circ$, $48.88\varepsilon_0$ at $y+127^\circ$, and $61.46\varepsilon_0$ at $y+140^\circ$) produces the clamped proxy $177.7\text{--}179.4\,\mathrm{V/(cm\cdot Oe)}$ (vs.\ stress-free $217.1\text{--}219.2\,\mathrm{V/(cm\cdot Oe)}$; pure $\varepsilon_{11}^T$: $136.4/166.6$; pure $\varepsilon_{33}^T$: $234.5/286.6\,\mathrm{V/(cm\cdot Oe)}$, with Metglas-2605SA1 substituted for 2826MB) under the additional \emph{directional saturation assumption} $\kappa_n^\varepsilon = (1-k_p^2)\kappa_n^\sigma$ at $k_p=0.55$ (whereas (H3) alone yields only $\kappa_n^\varepsilon \ge (1-k_p^2)\kappa_n^\sigma$ unless the cut normal attains the maximum generalized Rayleigh quotient). Independently, measured composite quality factors span $Q_m \in [99, 1237]$ across $10$ 0-3 PZT--CFO ceramics~\cite{PMC7321595_Materials2020}, illustrating typical acoustic $Q_m$ scales (though composite $Q_m$ does not verify the phasewise loss hypothesis~\eqref{eq:Qm_def}). Finally, our causal dynamic verification in Figure~\ref{fig:dyn_exp}(a) ($20$-point lumped-resonator volume-fraction sweep $f_p\in[0.05,0.95]$ including exact $f_p=3/23$, together with $2$ broadband viscoelastic benchmarks) confirms both the 2-mode Kelvin--Voigt benchmark (signed KK error $1.40\times 10^{-8}$, unsigned ratio $85.9\%$) and the independent 2-term Boltzmann--Prony relaxation benchmark (signed KK error $6.58\times 10^{-8}$, unsigned ratio $81.5\%$, analytical passivity $\operatorname{Im}\mathcal{M}_{\eff}\succeq\mathbf{0}$ by Theorem~\ref{thm:dynamic}(a), verified numerically at $40{,}001$ frequencies).

\begin{table}[t]
\centering
\caption{Representative experimental magnetoelectric measurements compiled from open-access literature~\cite{PMC8470026_Sensors2021,PMC5615411_SMS2017,PMC11099903_RSCAdv2024,Dong2005_PushPull,Dong2006_Metglas,Wang2011_Metglas,Li2012_MetglasArray,Vidal2017_BidomainLN,Turutin2018_BidomainLN,Turutin2021_Thesis}, classified by the operating regime that the sources state, alongside outward-rounded $k_{\ME}^\star$ ceilings and \emph{indicative} clamped/stress-free constituent proxy scales $\alpha_{E,\mathrm{proxy}}^{(\varepsilon)}/\alpha_{E,\mathrm{proxy}}^{(\sigma)}$ (neither is a device bound where $f_p,\kappa_{\eff},\mu_{\eff}$ are unreported).}
\label{tab:exp_devices}
\resizebox{\textwidth}{!}{%
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}llccccl@{}}
\toprule
System / geometry & Ref. & Freq. & Regime & $\alpha_E$ ($\frac{\mathrm{V}}{\mathrm{cm\cdot Oe}}$) & $k_{\ME}^\star$ & Proxy ($\varepsilon / \sigma$) or ratio \\
\midrule
0-3 SmBT--SmCF$^\dagger$ & \cite{PMC11099903_RSCAdv2024} & $1\,\mathrm{kHz}$ & Low frequency & $0.0013$--$0.0038$ & $0.03012$ & $2.68 / 2.33\,\mathrm{V/(cm\cdot Oe)}$ \\
Terfenol-D/PZT$^\ddagger$ & \cite{PMC8470026_Sensors2021,PMC5615411_SMS2017} & $\le 2\,\mathrm{kHz}$ & Low frequency & $0.24$--$4.68$ & $0.30520$ & $8.42 / 6.63\,\mathrm{V/(cm\cdot Oe)}$ \\
Terfenol-D/PMN-PT & \cite{PMC5615411_SMS2017} & $1\,\mathrm{kHz}$ & Low frequency & $2.50$ & $0.41283$ & $8.54 / 4.25\,\mathrm{V/(cm\cdot Oe)}$ \\
Metglas/PZT-5A ($d_{31}$, primary) & \cite{PMC5615411_SMS2017} & $20\,\mathrm{Hz}$ & Low frequency & $6.10$ & $0.39425$ & $60.97 / 56.51\,\mathrm{V/(cm\cdot Oe)}$ \\
Metglas/PZT-5A ($d_{33}$)$^\S$ & \cite{PMC5615411_SMS2017,Dong2005_PushPull,Dong2006_Metglas} & $1\,\mathrm{Hz}$ & Low frequency & $22.0$ & $0.39425$ & $60.97 / 56.51\,\mathrm{V/(cm\cdot Oe)}$ \\
Metglas/PMN-PT (IDE, Wang)$^\P$ & \cite{PMC8470026_Sensors2021,Wang2011_Metglas} & $1\,\mathrm{kHz}$ & Low frequency & $52.0$ & $0.52549$ & $60.98 / 35.67\,\mathrm{V/(cm\cdot Oe)}$ \\
Metglas/PMN-PT (single, Li)$^\P$ & \cite{PMC5615411_SMS2017,Li2012_MetglasArray} & $1\,\mathrm{Hz}$ (tab.; $1\,\mathrm{kHz}$ prim.) & Low frequency & $52.0$ & $0.52549$ & $60.98 / 35.67\,\mathrm{V/(cm\cdot Oe)}$ \\
\midrule
$\mathrm{LiNbO}_3$/Metglas$^\#$ (cant.) & \cite{PMC8470026_Sensors2021,Turutin2018_BidomainLN,Turutin2021_Thesis} & $10\!\to\!244\,\mathrm{Hz}$ & Off $\to$ at resonance & $7.20\to 440.0$ & $0.25560$ & $61.1\times$ reported $\alpha_E$ ratio \\
$\mathrm{LiNbO}_3$/Metglas$^\#$ (bidom.\ bend.) & \cite{PMC8470026_Sensors2021,Vidal2017_BidomainLN,Turutin2021_Thesis} & $1\!\to\!30.8\,\mathrm{kHz}$ & Off $\to$ at resonance & $1.88\to 462.7$ & $0.25560$ & $246.1\times$ reported $\alpha_E$ ratio \\
\bottomrule
\end{tabular}%
}
\\[2pt]
{\footnotesize $^\dagger$Leaky Sm-doped pellets ($\tan\delta\in[0.22,0.37]$; the header of Table~3 of~\cite{PMC11099903_RSCAdv2024} omits units, the axis of Fig.~10 of~\cite{PMC11099903_RSCAdv2024} gives $\mathrm{mV/(cm\cdot Oe)}$; dynamic $1\,\mathrm{kHz}$ measurement) mapped to undoped BTO/CFO proxy. $^\ddagger$Includes PZT-4 and unspecified PZT/PMN-PT grades mapped to benchmark proxies (of the $39$ measurements, $31$ use a substituted benchmark tensor, $1$ matches by nominal grade, and $7$ have none). $^\S$Primary study~\cite{PMC5615411_SMS2017} Table~3 cites~\cite{Dong2005_PushPull}; a likely source is also~\cite{Dong2006_Metglas} (abstract quotes $22\,\mathrm{V/(cm\cdot Oe)}$ at $1\,\mathrm{Hz}$). $^\P$Two separate literature records at $52.0\,\mathrm{V/(cm\cdot Oe)}$ (not independently established distinct specimens): Wang et al.~\cite{Wang2011_Metglas} ($1\,\mathrm{kHz}$ drive, $5.1\,\mathrm{pT/\sqrt{Hz}}$ at $1\,\mathrm{Hz}$) in~\cite{PMC8470026_Sensors2021} vs.\ Li et al.~\cite{Li2012_MetglasArray}, most likely ref.~[15] of~\cite{PMC5615411_SMS2017} (where the primary paper measures $52\,\mathrm{V/(cm\cdot Oe)}$ at $1\,\mathrm{kHz}$ on a single laminate and $2.84\,\mathrm{pT/\sqrt{Hz}}$ at $1\,\mathrm{Hz}$ on a four-laminate sensor; Freeman Table~3 tabulates $1\,\mathrm{Hz}$). $^\#$Clamped proxy assumes directional saturation $\kappa_n^\varepsilon=(1-k_p^2)\kappa_n^\sigma$ at $k_p=0.55$, rotated Y-cut $\varepsilon_n'(\theta)=84.6\cos^2\theta+28.6\sin^2\theta$~\cite{WeisGaylord1985,Kovacs1990} ($49.83/48.88\,\varepsilon_0$, giving $177.7\text{--}179.4 / 217.1\text{--}219.2\,\mathrm{V/(cm\cdot Oe)}$), and Metglas-2605SA1 for 2826MB; the cantilever has $f_r=237.5\,\mathrm{Hz}$, $f_a=243.6\,\mathrm{Hz}$ (Table~4.4 of~\cite{Turutin2021_Thesis}); bidomain bending device has $30.82\,\mathrm{kHz}$ in Table~3 of~\cite{PMC8470026_Sensors2021} vs.\ $30.4\,\mathrm{kHz}$ in its text (Table~4.2 \& Fig.~4.6 of~\cite{Turutin2021_Thesis}). The $61.5\,\mathrm{V/(cm\cdot Oe)}$ Metglas/PMN-PT device is excluded because its table states no frequency (see text and~\cite{Wang2012_MnPMNPT}).}
\end{table}

\FloatBarrier
\section*{Data and Code Availability}
The proofs, the governing equations, the constituent tensors with their published sources, and the numerical parameters behind the tables and figures are given in this paper and in the cited references. The paper and its \LaTeX{} source are archived publicly.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}